\documentclass[11pt]{amsart}
\usepackage{amssymb, amsfonts, amsmath, amsthm, mathtools}
\usepackage{mathrsfs}            % \mathscr (see note on eucal in section 2)
\usepackage{tensor}
\usepackage{enumitem}            % more control than enumerate
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\usepackage{wrapfig}
\usepackage[small,bf]{caption}
\usepackage[most]{tcolorbox}
\usepackage{mdframed}
\usepackage[]{natbib}
\usepackage{mathdots}

\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}          % Palatino with small caps
\usepackage[mathscr]{eucal}        % NB: overrides the \mathscr of mathrsfs
\IfFileExists{berasans.sty}%
  {\usepackage[scaled=0.86]{berasans}}%
  {\usepackage[scaled=0.9]{helvet}}
\IfFileExists{inconsolata.sty}%
  {\usepackage[scaled=1]{inconsolata}}%
  {\usepackage{courier}}

\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,backgrounds,fit,calc,
                decorations.pathreplacing,decorations.markings,
                shapes.geometric,patterns}

\definecolor{isofill}{HTML}{2E8B8B}   % isotropic node  (V <= Phi V)
\definecolor{conefill}{HTML}{DCEFEF}  % isotropic cone shading
\definecolor{heavy}{HTML}{C24B2B}     % weight >= 2 cover (isotropic skip)
\definecolor{light}{HTML}{9AA0A6}     % weight 1 cover
\definecolor{mirror}{HTML}{B0B0B0}    % duality mirror  y = n/2
\definecolor{lag}{HTML}{6A3D9A}       % self-dual (Lagrangian) node
\definecolor{sq}{HTML}{EAD9F2}
\definecolor{acc}{RGB}{30,90,170}

\tikzset{
  iso/.style   ={circle,fill=isofill,draw=isofill,inner sep=2.4pt},               % V subseteq Phi V
  coiso/.style ={circle,fill=white,draw=isofill,line width=.9pt,inner sep=2.2pt},  % V supseteq Phi V
  triv/.style  ={circle,fill=black!70,draw=black!70,inner sep=2pt},               % 0 and whole space
  lagn/.style  ={diamond,fill=lag,draw=lag,inner sep=2.6pt},                      % Phi V = V
  lab/.style   ={font=\footnotesize},
  dimlab/.style={font=\scriptsize\itshape,gray!60!black},
  e1/.style    ={light,line width=1pt},
  ek/.style    ={heavy,line width=2.4pt},
  core/.style  ={isofill,line width=1.6pt},
  phi/.style   ={mirror,dashed,line width=.7pt,-{Stealth[length=4pt]}},
}

\usepackage{titlesec}
\usepackage{titletoc}

\titleformat{\section}
  {\normalfont\Large\bfseries}{\S\thesection}{1em}{}
\titleformat{\subsection}
  {\normalfont\large\bfseries}{\S\thesubsection}{1em}{}
\titleformat{\subsubsection}
  {\normalfont\normalsize\bfseries}{\S\thesubsubsection}{1em}{}

\newcounter{partctr}

\usepackage{hyperref}   % keep last among packages

\definecolor{moved}{RGB}{0,100,180}
\definecolor{note}{RGB}{80,120,60}

\renewcommand{\emph}{\textbf}

\newcommand{\bC}{\mathbb{C}}   \let\C\bC

\newcommand{\bR}{\mathbb{R}}   

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}

\newcommand{\cM}{\mathcal M}

\newcommand{\cO}{\mathcal O}

\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}

\renewcommand{\AA}{\mathcal A}

\newcommand{\KK}{\mathcal{K}}  % rescaled kernel
\newcommand{\calS}{\mathcal{S}}

\newcommand{\fg}{\mathfrak g}
\newcommand{\fh}{\mathfrak h}
\newcommand{\fk}{\mathfrak k}
\newcommand{\fp}{\mathfrak p}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Capa}{Cap}      % capacity

\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\gr}{\operatorname{gr}}
\newcommand{\val}{\operatorname{val}}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Herm}{\mathrm{Herm}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\Id}{I}
\renewcommand{\Re}{\mathrm{Re}\,}
\renewcommand{\Im}{\mathrm{Im}\,}
\renewcommand{\phi}{\varphi}
\renewcommand{\bar}[1]{\overline{#1}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\Gch}{W}          % accretive (right-half-plane) solution

\newcommand{\Sympp}{\Sym_{++}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Tang}{\mathscr T}   % tangent space of the orbit at the minimal tuple

\theoremstyle{plain}
\newtheorem{theo}{Theorem}[section]

\newtheorem*{theo*}{Theorem}      % unnumbered version
\newtheorem{lemma}[theo]{Lemma}
\newtheorem{propo}[theo]{Proposition}

\newtheorem{coro}[theo]{Corollary}
\newtheorem{corollary}[theo]{Corollary}

\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{defi}[theo]{Definition}
\newtheorem{definition}[theo]{Definition}

\newtheorem{example}[theo]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theo]{Remark}

\newtheorem*{solu*}{Solution}

\title[The singularity exponent of a matrix semicircle]{
A lattice formula for the singularity exponent of a matrix semicircle
}
\bigskip
\author{
Vladislav Kargin
}
\date{December 2026}

\thanks{email:
vkargin@binghamton.edu; current address: 4400 Vestal Pkwy East, Department of Mathematics, Binghamton University, Binghamton, 13902-6000, USA}


\begin{document}

\begin{abstract}
For Hermitian $n\times n$ matrices $A_1,\ldots,A_r$ and a semicircular
family $(s_1,\ldots,s_r)$ with positive definite covariance, we study
the spectral density of the matrix semicircle
$S=\sum_iA_i\otimes s_i$ near zero. Let $\mathcal K$ be the real span
of the $A_i$, and assume that it is full: $\dim\mathcal KV\ge\dim V$
for every subspace $V\subseteq\mathbb C^n$. We prove that the density
is asymptotic to $c|x|^{-\ell/(\ell+2)}$, where the integer
$\ell\in\{0,\ldots,n-1\}$ depends only on $\mathcal K$ and not on the
covariance. It is determined by the lattice of tight subspaces, those
with $\dim\mathcal KV=\dim V$: $\ell+1$ is the smallest number of
layers in a filtration by tight subspaces whose successive intervals
are complemented. Equivalently, $\ell+1$ is the Loewy length of a
module associated with the pencil.
In the singular case $\ell\ge1$, the same integer gives the sharp
power $2/\ell$ in a \L{}ojasiewicz-type inequality at infinity for
the congruence orbit of the pencil.
\end{abstract}

\maketitle

\contentsmargin{2.55em}
\dottedcontents{section}[3.8em]{}{2.3em}{1pc}
\dottedcontents{subsection}[6.1em]{}{3.2em}{1pc}
\tableofcontents  % Generates the table of contents

%=========================
\section{Introduction and main results}%S1
%=========================

How many eigenvalues of a large random matrix lie close to zero?
Let $X_N$ and $Y_N$ be independent $N\times N$ matrices from the
Gaussian unitary ensemble, normalized to have the standard semicircle
law in the limit. Consider the block matrix
\[
   H_N(t)=\begin{pmatrix}0&X_N\\ X_N&tY_N\end{pmatrix},
   \qquad t\geq 0.
\]
Interchanging the two block columns gives
$\det H_N(t)=(-1)^N(\det X_N)^2$ for every $t$. Yet adding the block
$tY_N$ changes the distribution of eigenvalues near zero. At $t=0$ the
eigenvalues are those of $X_N$ together with their negatives, so the
limiting density is the standard semicircle density. For every fixed
$t>0$, however small, the limiting density satisfies
\[
   f_t(x)\sim c_t|x|^{-1/3}\qquad(x\to0),\qquad c_t>0.
\]
The limiting fraction of eigenvalues in $[-a,a]$ is therefore of order
$a^{2/3}$ as $a\downarrow0$, compared with order $a$ at $t=0$.
Where does the exponent $1/3$ come from, and why is it independent of $t$?

Consider the two coefficient matrices
\[
   F=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
   P=\begin{pmatrix}0&0\\0&1\end{pmatrix},\qquad
   H_N(t)=F\otimes X_N+tP\otimes Y_N.
\]
For a line $V\subset\mathbb C^2$, its images under the coefficients
span $FV+tPV$. This is a line precisely when $tPV\subseteq FV$, or
equivalently when $V$ is invariant under $tF^{-1}P$. At $t=0$ every
line has this property. For $t>0$ the matrix $tF^{-1}P$ sends $e_2$
to $te_1$ and $e_1$ to zero, so $\mathbb C e_1$ is the only such line.
At $t=0$ any other line provides a complement with the same property.
At $t>0$ the unique invariant line has no invariant complement. Our main result shows how to
read the density exponent from precisely this information about
subspaces and their complements.

\medskip
\noindent\textbf{The lattice formula.}
Fix Hermitian $n\times n$ matrices $A_1,\ldots,A_r$. The block model
$\sum_i A_i\otimes X_{i,N}$, with independent normalized Gaussian unitary
ensemble matrices $X_{i,N}$, has a limiting eigenvalue distribution.
In free probability this is the scalar spectral measure of the
\emph{matrix semicircle} $\sum_i A_i\otimes s_i$, where the $s_i$ are
freely independent standard semicircular variables \citep{mingo_speicher2017}.
Real linear combinations of the Gaussian inputs give the corresponding
model with correlated inputs. Its limiting operator is
\[
   S_{\mathcal A,Q}=\sum_{i=1}^r A_i\otimes s_i,
\]
where $\mathcal A=(A_1,\ldots,A_r)$ and $(s_1,\ldots,s_r)$ is a centered
semicircular family with real positive definite covariance matrix $Q$.
We write $\mu_S$ for the scalar spectral measure and $f_S$ for its density
when it exists.

We call $\mathcal A$ a Hermitian pencil and its real span
$\mathcal K$ the \emph{coefficient space} (or Kraus space). For a
complex subspace $V\subseteq\mathbb C^n$ put
\[
   \mathcal K V=\operatorname{span}_{\mathbb C}
      \{Av:A\in\mathcal K,\ v\in V\}.
\]
The space $\mathcal K$ is \emph{full} if
$\dim\mathcal K V\geq\dim V$ for every $V$. This condition has a
spectral meaning. A centered matrix semicircle can have an atom only
at zero, and it has one there precisely when fullness fails
\citep[Theorem~4.3]{hoffmann_mai_speicher2026}. For a full space the
question is how strongly its density can concentrate at zero.

Call $V$ \emph{tight} if $\dim\mathcal K V=\dim V$. For a full space the
tight subspaces form a lattice under sum and intersection. In the block
example this is the entire subspace lattice of $\mathbb C^2$ at $t=0$
and the three-element chain $0\subsetneq\mathbb C e_1\subsetneq\mathbb C^2$
at $t>0$. The first lattice is complemented. The second becomes
complemented on each of its two successive intervals. This suggests
counting the fewest layers needed to obtain complemented intervals.

More precisely, an interval $[U,V]$ of the tight lattice is
\emph{complemented} if for every tight $X$ in the interval there is a
tight $Y$ in the same interval with $X\cap Y=U$ and $X+Y=V$.
Let $m(\mathcal K)$ be the smallest number of layers in a filtration
\[
    0=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_m=\mathbb C^n
\]
by tight subspaces for which every $[F_{j-1},F_j]$ is complemented.
A maximal chain has this property, so $1\leq m(\mathcal K)\leq n$.
Put $\ell(\mathcal K)=m(\mathcal K)-1$.

\begin{introtheorem}[Singularity classification]\label{intro:thm-classification}
Let $\mathcal K\subseteq\operatorname{Herm}_n(\mathbb C)$ be full.
For every real basis $\mathcal A$ of $\mathcal K$ and every positive
definite covariance matrix $Q$, there is a constant $c_{\mathcal A,Q}>0$
such that
\[
   f_{S_{\mathcal A,Q}}(x)\sim c_{\mathcal A,Q}|x|^{-\gamma(\mathcal K)},
   \qquad \gamma(\mathcal K)=\frac{\ell(\mathcal K)}{\ell(\mathcal K)+2}
   \qquad(x\to0,\ x\ne0).
\]
The density has a finite positive limit at zero precisely when the
lattice of tight subspaces is complemented.
\end{introtheorem}

In the opening example $m=1$ at $t=0$ and $m=2$ for every $t>0$.
This gives the exponents $0$ and $1/3$. For $t>0$ the coefficient
space is always $\operatorname{span}_{\mathbb R}\{F,P\}$, and varying
$t$ amounts to varying the covariance on this fixed space. The theorem
also applies to a spanning tuple with redundant coefficients. Indeed,
writing $C_i=\sum_k M_{ik}A_k$ in a basis replaces the covariance $Q'$
on the original family by the positive definite matrix $M^TQ'M$.

\begin{coro}\label{intro:cor-lattice}
Let $\mathcal K$ be a full coefficient space.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Any full coefficient space $\mathcal K'$ whose tight lattice is
order-isomorphic to that of $\mathcal K$ has the same exponent, even if
the matrix sizes differ. In particular,
$\gamma(P\mathcal K P^*)=\gamma(\mathcal K)$ for every invertible $P$.
\item If the tight subspaces are linearly ordered by inclusion, then
$\ell(\mathcal K)$ is the number of nonzero proper tight subspaces.
In particular, a unique nonzero proper tight subspace gives exponent
$1/3$, whatever its dimension.
\end{enumerate}
\end{coro}

As the matrix size varies, pencils with at most two coefficients realize
the whole sequence of exponents. To see this,
replace $F,P$ by the two $n\times n$ matrices
\[
  (F_n)_{ij}=\delta_{i+j,n+1},\qquad (H_n)_{ij}=\delta_{i+j,n+2}.
\]
Here $F_n$ is invertible, so the pencil is full, and $V$ is tight
exactly when it is invariant under $F_n^{-1}H_n$. This is a single
nilpotent Jordan block. Its invariant subspaces form a chain with one
member of each dimension from $0$ to $n$. Thus $m=n$ and
$\gamma=(n-1)/(n+1)$ for every positive definite covariance on the
coefficient space (Example~\ref{ex:intro-pencil}).

\medskip
\noindent\textbf{The exponent as a Loewy length.}
The Jordan block also suggests a way to compute the exponent. Suppose
first that the complex span of $\mathcal K$ contains an invertible
matrix $B$. Since $BV\subseteq\mathcal K V$ has the same dimension as
$V$, tightness is equivalent to $B^{-1}A_iV\subseteq V$ for all $i$.
The tight subspaces are therefore the submodules of $\mathbb C^n$
over the algebra generated by the $B^{-1}A_i$. An interval $[U,V]$ of
submodules is complemented precisely when $V/U$ is semisimple, that
is, a direct sum of simple modules. Thus $m(\mathcal K)$ is the least
length of a filtration with semisimple quotients, the \emph{Loewy
length} of the module. For the pencil $(F_n,H_n)$ the algebra is
$\mathbb C[F_n^{-1}H_n]$, and its radical is generated by the Jordan
block itself. Its $n$th power is the first to vanish.

For a general full pencil one obtains an invertible matrix by allowing
matrix coefficients in the linear combination. Fullness guarantees an
invertible \emph{matrix evaluation}
$B=\sum_i T_i\otimes A_i$ with $T_i\in M_d(\mathbb C)$ for some $d$
(Lemma~\ref{lem:invertible-evaluation}). For any such $B$ put
\[
   E_B=\operatorname{alg}_{\mathbb C}
        \{I,\ B^{-1}(X\otimes A_i):X\in M_d(\mathbb C),\ 1\le i\le r\}
        \subseteq\operatorname{End}_{\mathbb C}(\mathbb C^{dn}).
\]
\begin{introtheorem}[Loewy length]\label{intro:thm-loewy}
Let $\mathcal K$ be the full coefficient space of a Hermitian pencil.
For every invertible matrix evaluation $B$ of any size $d$,
\[
   \ell(\mathcal K)+1
      =\ell\ell_{E_B}(\mathbb C^{dn})
      =\min\{q\geq1:J^q\mathbb C^{dn}=0\},
      \qquad J=\operatorname{rad} E_B.
\]
\end{introtheorem}
Here $J$ is the Jacobson radical. For coefficients in $\mathbb Q(i)$
this description gives a deterministic algorithm to compute the
exponent in time polynomial in the total bit length of the input
(Theorem~\ref{theo:polynomial-time-exponent}).

\medskip
\noindent\textbf{The rate of approach to the orbit infimum.}
Let $G=\operatorname{SL}_n(\mathbb C)$ act on a Hermitian pencil by
$g\cdot\mathcal A=(gA_1g^*,\ldots,gA_rg^*)$. For a positive definite
covariance matrix $Q$, write
\[
   N_Q(v)=\sum_{i,j}Q_{ij}\operatorname{Tr}(V_iV_j),\qquad
   \nu_Q=\inf_{g\in G}N_Q(g\cdot\mathcal A),
   \qquad v=(V_1,\ldots,V_r).
\]
For a full pencil, $\nu_Q>0$. The infimum is attained exactly when
$\ell(\mathcal K)=0$. These are the \emph{LR-semisimple} pencils, which
decompose under invertible left and right changes of coordinates into
full square pencils having no nonzero proper tight subspaces
\citep{kargin2026algebraic}.

Suppose now that $\ell(\mathcal K)>0$. Every minimizing sequence then
escapes to infinity, since a bounded subsequence would have a limit
point in $G$ attaining $\nu_Q$. How close can $N_Q(g\cdot\mathcal A)$ come
to $\nu_Q$ if we allow $g$ a squared Hilbert--Schmidt norm of at most
$T$? The same integer that determines the spectral singularity gives
the sharp power of $T$ in a lower bound for the excess.

\begin{introtheorem}[\L{}ojasiewicz-type inequality at infinity]\label{intro:thm-lojasiewicz}
Let $\mathcal A$ be a full Hermitian pencil with $\ell(\mathcal K)>0$,
and let $Q$ be positive definite. There is a constant
$C_{\mathcal A,Q}>0$ such that
\[
    N_Q(g\cdot\mathcal A)-\nu_Q
      \geq C_{\mathcal A,Q}\bigl(\operatorname{Tr}(gg^*)\bigr)^{-2/\ell(\mathcal K)}
      \qquad(g\in G).
\]
The power $2/\ell(\mathcal K)$ is the smallest exponent for which such
a uniform lower bound holds.
\end{introtheorem}

Consider the opening example $\mathcal A=(F,tP)$ with $t>0$ and
$Q=I$. Here $N_I$ is the sum of the squared Hilbert--Schmidt norms of
the two coefficients. For every $g\in\operatorname{SL}_2(\mathbb C)$,
the Hermitian matrix $gFg^*$ has determinant $-1$, so its eigenvalues
are $a$ and $-a^{-1}$ for some $a>0$. Since $F$ has eigenvalues $1$
and $-1$,
\[
   \|gFg^*\|_{\mathrm{HS}}^2-\|F\|_{\mathrm{HS}}^2
      =(a-a^{-1})^2\geq0.
\]
Thus $\|F\|_{\mathrm{HS}}^2$ is a lower bound for $N_I$. To approach
it, take
\[
   g_R=\operatorname{diag}(\sqrt R,1/\sqrt R),\qquad R\ge1.
\]
This congruence fixes $F$ and sends $tP$ to $tP/R$. The second
coefficient tends to zero as $R\to\infty$ and is nonzero under every
invertible congruence. Hence $\nu_I=\|F\|_{\mathrm{HS}}^2$ and the
infimum is unattained.

Along this family the excess and the size of the congruence are
\[
   N_I(g_R\cdot\mathcal A)-\nu_I=\frac{t^2}{R^2},
   \qquad \operatorname{Tr}(g_Rg_R^*)=R+R^{-1}\sim R.
\]
Writing $T=\operatorname{Tr}(g_Rg_R^*)$, we see that the excess is
asymptotic to $t^2T^{-2}$. Since this pencil has $\ell=1$,
Theorem~\ref{intro:thm-lojasiewicz} gives a matching lower bound of
order $T^{-2}$ for every congruence of size at most $T$. For the next
pencil $(F_3,H_3)$ in the Jordan block family, $\ell=2$ and the sharp
lower bound is of order $T^{-1}$.

\medskip
\noindent\textbf{Idea of the proof.}
The Dyson equation relates the spectrum to a minimization over positive
definite matrices. With $\eta_Q(W)=\sum_{i,j}Q_{ij}A_iWA_j$, its action is
\begin{equation}\label{eq:functional_0}
   F_u^Q(W)=-\log\det W+\tfrac12\operatorname{Tr}(W\eta_Q(W))
                    +u\operatorname{Tr}W,\qquad W\succ0.
\end{equation}
Write $\mathcal E_Q(u)=\inf_{W\succ0}F_u^Q(W)$ and $L_Q=\mathcal E_Q(0)$.
If $P_Q(v)$ denotes the density at zero smoothed with the Poisson
kernel of width $v$, the Dyson equation gives the identity
\begin{equation}\label{equ:energy_excess}
   \mathcal E_Q(u)-L_Q=n\pi\int_0^u P_Q(v)\,dv.
\end{equation}
Separating the scalar factor of $W$ from its determinant-one part
shows that this excess is comparable, as $u\downarrow0$, to
\[
   J_Q(u)=\inf_{g\in G}\{N_Q(g\cdot\mathcal A)-\nu_Q
                                    +u\operatorname{Tr}(gg^*)\}.
\]
In the opening example the two costs along $g_R$ are of orders $R^{-2}$
and $uR$. Balancing them at $R=u^{-1/3}$ gives an upper bound of order
$u^{2/3}$. For a general pencil the sharp estimate is
$J_Q(u)\asymp u^{2/(\ell(\mathcal K)+2)}$, where $\asymp$ denotes
bounds in both directions up to positive constants.

To prove the upper bound we choose coordinates adapted to a flag of
tight subspaces and rescale its successive layers by different powers.
The nonzero blocks of the pencil determine which rates are possible.
Optimizing these rates gives a linear program whose value can be read
from the longest paths in a directed graph. The difficulty in proving the
reverse inequality is that a competing family may change its coordinates
as $u$ tends to zero. We take a slice through a minimum-norm pencil in
the orbit closure. In slice coordinates, moving this representative incurs a quadratic
cost, and the norm excess still bounds the squared norm of the
residual part on which its stabilizer acts. The same coordinates compare
$\operatorname{Tr}(gg^*)$ with the cost of the stabilizer element,
uniformly over the compact factors. The optimizing stabilizer weights
give a flag of the original pencil,
so the same optimization bounds every competing family. Finally,
grouping layers according to longest paths produces a filtration with
complemented intervals. Conversely, every such filtration gives a trial
family of congruences. These two steps identify the optimal path length
with $m(\mathcal K)-1$ (Theorem~\ref{thm:tight-lattice-exponent}).

The energy estimate now gives both exponents. Balancing the norm excess
against $u\operatorname{Tr}(gg^*)$ yields the sharp power in
Theorem~\ref{intro:thm-lojasiewicz}. On the spectral side,
algebraicity of the Cauchy transform gives a leading power for the
density. A density of order $|x|^{-\gamma}$ contributes order
$u^{1-\gamma}$ to \eqref{equ:energy_excess}. Thus
$1-\gamma=2/(\ell(\mathcal K)+2)$, as in Theorem~\ref{intro:thm-classification}.

\medskip
\noindent\textbf{Related work.}
For variance profiles a combinatorial exponent was already known.
\citet{kolupaiev2021} obtained $(n-1)/(n+1)$ for staircase profiles.
For profiles whose support contains a permutation, \citet{kruger_renfrew2025}
obtained $\ell/(\ell+2)$ and computed $\ell$ from the zero pattern.
When $\mathcal K$ consists of all Hermitian matrices with a prescribed
support, our lattice gives their integer (Proposition~\ref{prop:support-pattern}).
Theorem~\ref{intro:thm-classification} also allows arbitrary positive
definite covariances on that space. For full binary pencils the exponent
can be computed from the canonical blocks \citep{kargin2026binary}.
In the binary case the poles of the inverse pencil determine the leading
constant as well \citep{kargin2026binary}.

Under flatness and the regularity hypotheses of
\citet{aek2017,aek2020}, the density associated with the matrix Dyson
equation stays bounded, with square-root edges and cubic-root cusps
(see also \citealp{erdos2019}). The lower flatness bound forces
$\mathcal K V=\mathbb C^n$ for every nonzero $V$, so the lattice in this
case has just two elements. More generally, the bounded case was
characterized in \citet{kargin2026algebraic}. Theorem~\ref{intro:thm-classification}
assigns an exponent to each of the remaining full pencils. In terms of
spectral mass it gives $\mu_S([-a,a])\asymp a^{2/(\ell(\mathcal K)+2)}$.
This power is the Novikov--Shubin invariant of $S$. A planar analogue
for non-Hermitian block matrices is studied in \citet{kruger_renfrew2024}.

On the algebraic side, fullness is equivalent to maximal noncommutative
rank, and that rank equals $n(1-\mu_S(\{0\}))$
\citep[Theorem~4.3]{hoffmann_mai_speicher2026}. The orbit infimum is
related to the capacity used by \citet{mai_speicher2024} to compute the
Fuglede--Kadison determinant. Minimization along an orbit also occurs
in Kempf--Ness theory and operator scaling
\citep{kempf_ness1979,richardson_slodowy1990,gurvits2004,ggow2020,bgowW2018}.
With respect to the Hilbert--Schmidt norm of $g$,
Theorem~\ref{intro:thm-lojasiewicz} gives the \L{}ojasiewicz exponent
at infinity $-4/\ell(\mathcal K)$ in the convention of
\citet[Section~1]{kurdyka_spodzieja_szlachcinska2016}.

\medskip
\noindent\textbf{Organization of the paper.}
Section~\ref{sec:variational_reduction} relates the density to the
orbit energy. Sections~\ref{sec:tropical_program} and~\ref{sec:upper_bound}
construct the flags and trial families for the upper bound.
Sections~\ref{sec:local_geometry} and~\ref{sec:lower_bound} develop the
slice argument and prove the matching lower bound.
Section~\ref{sec:consequences_examples} identifies the exponent from
the tight lattice, proves Theorems~\ref{intro:thm-classification}
and~\ref{intro:thm-lojasiewicz}, and gives examples.
Section~\ref{sec:amplification} proves invariance under amplification,
Theorem~\ref{intro:thm-loewy}, and the polynomial-time computation
result. Appendices~\ref{app:git} and~\ref{app:technical} collect the
invariant-theoretic and technical ingredients.

\medskip
\noindent\textbf{On the use of language models.}
This work was carried out in sustained interaction with large language
models (Claude and ChatGPT). Several of the ideas that shaped the
approach emerged in that interaction rather than from the
author alone. All statements and proofs in the paper were subsequently
worked out, checked, and rewritten by the author, who takes full
responsibility for their correctness.

%======================================================
\section{The Dyson equation and variational reduction}%S2
\label{sec:variational_reduction}
%=====================================================

\subsection{Dyson-Speicher equation and the exponent}
Let $\cA=(A_1,\ldots,A_r)$ be a basis of a real linear space $\KK\subseteq\Herm_n(\bC)$ and fix a positive
covariance matrix $Q\in\Sympp(r)$. Let $(s_1,\dots,s_r)$ be a semicircular family in a tracial
$W^*$-probability space $(\cM,\tau)$ with covariance
$Q=(\tau(s_is_j))_{ij}$, and put
\[
   S=S_{\cA,Q}:=\sum_{i=1}^{r}A_i\otimes s_i\ \in\ M_n(\bC)\otimes\cM .
\]
Its distribution $\mu_S$ with respect to $\tr\otimes\tau$ is symmetric
and compactly supported; we write $f_S$ for its density.

Let $\eta_Q(X)=\sum_{i,j}Q_{ij}A_iX A_j$ denote the covariance map and
$G_Q(z) = \tau\big((zI - S_{\cA, Q} )^{-1}\big)$ the matrix-valued Cauchy transform of $S_{\cA, Q}$.
The element $S$ is an operator-valued semicircular element over
$M_n(\bC)$ with covariance $\eta_Q$ \citep{speicher1998}.
For $\Im z>0$, $G_Q(z)$ is the unique solution of
Dyson-Speicher's equation
\[
        G(z)=\bigl(zI-\eta_Q(G(z))\bigr)^{-1},\qquad \Im G(z)\prec0
\]
\citep{speicher1998,hfs2007}. We use the normalized
scalar Cauchy transform and its Poisson transform,
\[
\begin{aligned}
  m_Q(z)&:=\frac1n\operatorname{Tr}G_Q(z),
  \\
  P_Q(u)&:=-\frac1\pi\operatorname{Im} m_Q(iu)
       =\frac1\pi\int_{\mathbb R}
          \frac{u}{x^2+u^2}\,d\mu_{S}(x).
 \end{aligned}
\]

For the local analysis at the origin we pass to the right half-plane.
Let $W_Q(u)=iG_Q(iu)$. Then $\Gch_Q$ is the strictly accretive solution
of the HFS equation \citep{hfs2007}
\begin{equation}
\label{eq:hfs}
        \Gch_Q(u)^{-1}=u\Id+\eta_Q(\Gch_Q(u)),\qquad \Re u>0,
\end{equation}
and $\Gch_Q(u)\succ0$ for $u>0$. We have
\[
  P_Q(u)=\frac{1}{n\pi}\operatorname{Tr}W_Q(u) \text{ for } u > 0.
\]
The behavior of the scalar density at the origin
is therefore governed by the asymptotics of $\Gch_Q(u)$ as $u\downarrow0$.

Recall that $\KK$ is \emph{full} if $\dim\KK V\ge\dim V$ for every
subspace $V\subseteq\bC^n$, where $\KK V=\sum_{A\in\KK}AV$
(Definition~\ref{def:full-LR}).
For a full pencil, the positive function $P_Q$ has a Puiseux
asymptotic $P_Q(u)\sim b_Q u^{-\gamma_Q}$, where $b_Q>0$ and
$\gamma_Q\in\mathbb Q\cap[0,1)$. Indeed, the entries of $G_Q$ are
algebraic functions \citep[Proposition~2.2]{kargin2026binary}, so
$P_Q$ has a Puiseux expansion at zero. Its leading exponent
$-\gamma_Q$ satisfies $\gamma_Q\ge0$ because $P_Q$ is nonincreasing
(it is the derivative of a concave function; see
Lemma~\ref{lem:variational-derivative} and the proof of
Corollary~\ref{cor:variational-exponent}), and $\gamma_Q<1$ because
$uP_Q(u)\to\mu_S(\{0\})/\pi$ as $u\downarrow0$, while $\mu_S$ has no
atom at zero \citep[Theorem~4.3]{hoffmann_mai_speicher2026}. Thus
we may define
\begin{equation}\label{ms:eq-gamma-Q}
  \gamma_Q:=\lim_{u\downarrow0}
            \frac{\log P_Q(u)}{\log(1/u)}.
\end{equation}

\begin{lemma}[Poisson--density correspondence]\label{ms:lem-bridge}
Suppose that $\KK$ is full. For every basis $\cA$ and every
$Q\in\Sympp(r)$, the scalar spectral measure of $S_Q$ is absolutely
continuous near zero, and its density has the asymptotic behavior
\begin{equation}\label{ms:eq-density-bridge}
  f_{S_Q}(x)\sim a_Q|x|^{-\gamma_Q}
  \qquad(x\to0,\ x\ne0),
  \qquad a_Q=b_Q\cos\!\left(\frac{\pi\gamma_Q}{2}\right)>0.
\end{equation}
In particular, $\gamma_Q$ is also the leading singularity exponent
of the density. When $\gamma_Q=0$, the density extends continuously
to zero with $f_{S_Q}(0)=a_Q>0$.
\end{lemma}

This is \cite[Lemma~2.8]{kargin2026binary}, applied with $c=\pi b_Q$
and $\gamma=\gamma_Q$; the Poisson transform used there is $\pi P_Q$.
The proof uses the algebraicity of the scalar Cauchy transform and
covers the regular case $\gamma_Q=0$.

Consequently, it suffices to determine $\gamma_Q$ for every
$Q\in\Sympp(r)$ and every basis of $\KK$. After the reduction to
$Q=I$ below, this is done in Theorem~\ref{thm:main}.

%=================================
\subsection{Variational problem}%S2.2
%======================================
We consider the functional
\begin{equation}\label{eq:functional}
  F_u^Q(W)=-\log\det W
       +\frac12\Tr\bigl(W\eta_Q(W)\bigr)
       +u\Tr W,
  \qquad W\succ0,\quad u>0.
\end{equation}
Define also
\begin{align*}
\cE_Q(u)=\min_{W\succ0}F_u^Q(W) \text{ and }L_Q=\inf_{W\succ0}F_0^Q(W).
\end{align*}
When $Q$ is fixed, we write $F_u$ for $F_u^Q$.

\begin{lemma}[Variational derivative]
\label{lem:variational-derivative}
For every $u>0$, the functional $F_u^Q$ has a unique minimizer.
The minimizer is the unique positive definite solution of the
Dyson equation \eqref{eq:hfs}; in particular, it coincides with
$W_Q(u)=iG_Q(iu)$.
The minimum value $\cE_Q(u)=F_u(W_Q(u))$ is continuously
differentiable and satisfies
\begin{equation}
\label{eq:variational-derivative}
  \cE_Q'(u)=\Tr W_Q(u)=n\, \pi P_Q(u).
\end{equation}
\end{lemma}

\begin{proof}
Since $\eta_Q$ is self-adjoint for the trace inner product,
for every Hermitian direction $H$ we have
\[
  DF_u(W)[H]
   =\Tr\bigl[(-W^{-1}+\eta_Q(W)+uI)H\bigr].
\]
Thus the critical points of $F_u$ are precisely the positive
definite solutions of \eqref{eq:hfs}.

For completeness, let us check existence and uniqueness.
Since $Q\succ0$, we may write
$\eta_Q(X)=\sum_{\nu}B_\nu X B_\nu$ with Hermitian $B_\nu$.
For $W\succ0$ this gives
\[
 \Tr(W\eta_Q(W))
   =\sum_\nu\Tr\bigl((W^{1/2}B_\nu W^{1/2})^2\bigr)
   \ge 0.
\]
Consequently, $F_u(W)$ tends to $+\infty$ if
$\Tr W\to\infty$ or if $W$ approaches the boundary of the
positive definite cone with $\Tr W$ bounded. Hence $F_u$
attains its minimum.

We also claim that $F_u$ is strictly convex along affine-invariant
geodesics. Fix $W_0\succ0$, a Hermitian $H$, and put
$W(t)=W_0^{1/2}e^{tH}W_0^{1/2}$.
The term $-\log\det W(t)$ is affine in $t$.
Diagonalizing $H=\operatorname{diag}(h_1,\ldots,h_n)$ and writing
$C_\nu=W_0^{1/2}B_\nu W_0^{1/2}$ in this basis, we obtain
\[
 \Tr\bigl(W(t)\eta_Q(W(t))\bigr)
   =\sum_{\nu,a,b}|(C_\nu)_{ab}|^2e^{t(h_a+h_b)},
\]
which is convex in $t$. Finally,
$
 u\Tr W(t)=u\sum_a (W_0)_{aa}e^{th_a}
$
is strictly convex when $H\ne0$, since $(W_0)_{aa}>0$.
Thus the minimizer is unique.  Moreover, a critical point of a
function that is strictly convex along these geodesics is its
unique minimizer.  Hence the minimizer is the only positive
definite solution of \eqref{eq:hfs}, and it coincides with
$W_Q(u)=iG_Q(iu)$, which is such a solution.
At this critical point the ordinary Hessian is positive definite
(as follows by differentiating along the geodesics above), so the
implicit function theorem shows that $u\mapsto W_Q(u)$ is smooth.

Differentiating $\cE_Q(u)=F_u(W_Q(u))$ and using the
critical-point equation, we conclude that
\[
\begin{aligned}
 \cE_Q'(u)
  &=\frac{\partial F_u}{\partial u}(W_Q(u))
    +DF_u(W_Q(u))[W_Q'(u)] =\Tr W_Q(u).
\end{aligned}
\]
This proves the assertion.
\end{proof}

\begin{remark}[Integral form]
\label{rem:variational-integral}
If $L_Q=\inf_{W\succ0}F_0(W)>-\infty$, then
$
  \lim_{u\downarrow0}\cE_Q(u)=L_Q.
$
Indeed, $\cE_Q(u)\ge L_Q$, while for each fixed $W\succ0$,
$\cE_Q(u)\le F_0(W)+u\Tr W$; take $u\downarrow0$
and then the infimum over $W$.
Integrating \eqref{eq:variational-derivative} therefore gives
\begin{equation}\label{eq:variational-integral}
  \cE_Q(u)-L_Q
    =\int_0^u\Tr W_Q(v)\,dv
    =n \pi\int_0^u P_Q(v)\,dv.
\end{equation}
For a full pencil, $L_Q$ is finite: after the reduction to $Q=I$
below, this follows from Lemmas~\ref{lem:nu-positive}
and~\ref{lem:exact-identity}.
\end{remark}

\begin{corollary}[Variational rate and singularity exponent]
\label{cor:variational-exponent}
Suppose $L_Q>-\infty$ and let $0\le\gamma<1$. Then
\begin{equation*}
   P_Q(u)\asymp u^{-\gamma}
   \quad\Longleftrightarrow\quad
   \cE_Q(u)-L_Q\asymp u^{1-\gamma}
   \qquad(u\downarrow0).
\end{equation*}
\end{corollary}

\begin{proof}
Set $p=1-\gamma>0$. The forward implication follows by integration in \eqref{eq:variational-integral}.

For the converse, observe that $\cE_Q$ is
concave, since it is the infimum of affine
functions of $u$. Thus $P_Q=\cE_Q'/(n \pi)$
is nonincreasing.

Suppose
$
  c u^p\le\cE_Q(u)-L_Q\le C u^p
$
for all sufficiently small $u>0$.
By monotonicity,
\[
  n \pi u\,P_Q(u)
  \le n \pi \int_0^u P_Q(v)\,dv
  \le C u^p,
\]
so $P_Q(u)\le\big(C/(n \pi)\big)u^{p-1}$.

For the reverse bound, fix $a>1$ such that
$c a^p>C$. Then
\[
\begin{aligned}
 n \pi (a-1)u\,P_Q(u)
 &\ge n \pi \int_u^{au}P_Q(v)\,dv =\cE_Q(au)-\cE_Q(u)\\
 &\ge(ca^p-C)u^p.
\end{aligned}
\]
Hence $P_Q(u)\ge c' u^{p-1}$ for some
$c'>0$, proving the equivalence of
two-sided power bounds.
\end{proof}

\subsubsection*{Reduction to $Q=I$.}
The functional $F_u$ depends on the metric $Q$ only through
$\eta_Q(W)=\sum_{i,j}Q_{ij}A_iWA_j$. Write $Q=LL^{T}$ with $L$ real
invertible and put
\[
   \tilde A_k:=\sum_{i=1}^{r}L_{ik}A_i,\qquad k=1,\dots,r .
\]
Then $\eta_Q^{\cA}(W)=\sum_k\tilde A_kW\tilde A_k=\eta_I^{\tilde\cA}(W)$,
so $F_u^{\cA,Q}=F_u^{\tilde\cA,I}$ for every $u$ and
$\gamma_Q(\cA)=\gamma_I(\tilde\cA)$. The tuple $\tilde\cA$ is again a
basis of $\KK$, so every quantity that is defined below in terms of
the subspace $\KK$ alone is the same for $\cA$ and $\tilde\cA$.

\emph{From now on we therefore
assume $Q=I$ and drop the tilde}; the metric is invisible in the rest
of the argument, and the only inner product in use is the one in
\eqref{eq:HS}:

\begin{equation}
\label{eq:HS}
   \langle (A_i),(C_i)\rangle
   =\sum_{i=1}^r\operatorname{Tr}(A_iC_i),
   \qquad
   N(v):=\|v\|^{2}=\langle v,v\rangle .
\end{equation}

%==========================
\subsection{Scalar reduction}%S2.3
%=============================
The point of the scalar reduction is to separate the \emph{overall size}
of $W$ from its \emph{shape}.  The size is represented by a single
positive number $c$; the shape is represented by a determinant-one
matrix $g^*g$.

Put $G=\SL_n(\C)$ and let $G$ act on
$V=\Herm_n(\bC)^{r}$ by $g \cdot v=g v g^{*}$.

Every $W\succ0$ can be written as
\begin{equation}\label{eq:factorization}
  W=cg^*g,\qquad c=(\det W)^{1/n}>0,
\end{equation}
for some  $g\in G$; for example, one may take $g=c^{-1/2}W^{1/2}$.

Define the \emph{energy} and \emph{penalty} by
\begin{align}
  N(g \cdot \cA)& = \| g \cdot \cA \|^2 := \sum_{i=1}^r
     \Tr\bigl((g A_i g^*)^2\bigr)
     \label{eq:N}\\
  R(g)&:=\Tr(gg^*)=\|g\|_{\mathrm{HS}}^2.\label{eq:R}
\end{align}
  By cyclicity of the trace,
\[
  \Tr\bigl(W\eta(W)\bigr)=c^2N(g \cdot \cA),
  \qquad -\log\det W=-n\log c.
\]
Thus \eqref{eq:functional} becomes
\begin{equation}\label{eq:reduced-form}
  \boxed{\quad
  F_u(cg^*g)=-n\log c+\frac{c^2}{2}N(g \cdot \AA)+ucR(g).
  \quad}
\end{equation}
Although $g$ is not uniquely determined by $W$, the numbers $N(g\cdot\cA)$
and $R(g)$ are: two choices differ by left multiplication by a
unitary $U\in\mathrm{SU}(n)$, and the transformed tuples are unitarily
conjugate.

Define the \emph{minimal energy} and \emph{energy excess} by
\begin{align*}
  \nu &:=\inf_{g\in G}N(g \cdot \cA), \\
  \Delta(g)&:=N(g\cdot\mathcal A)-\nu.
\end{align*}
The minimal energy of a full pencil is positive. To state this
quantitatively, recall that the \emph{capacity} of $\eta$ is
\[
   \Capa(\eta):=\inf_{W\succ0}\frac{\det\eta(W)}{\det W}.
\]

\begin{lemma}[Positivity of the minimal energy]
\label{lem:nu-positive}
For every Hermitian pencil,
\begin{equation}\label{eq:nu-capacity}
   \nu\ge n\,\Capa(\eta)^{1/n}.
\end{equation}
If $\KK$ is full, then $\Capa(\eta)>0$, and consequently $\nu>0$.
\end{lemma}

\begin{proof}
Let $g\in G$ and put $X=g^*g$, so that $X\succ0$ and $\det X=1$.
By cyclicity of the trace,
\[
   N(g\cdot\cA)=\Tr\bigl(X\eta(X)\bigr)
               =\Tr\bigl(X^{1/2}\eta(X)X^{1/2}\bigr).
\]
This matrix is positive semidefinite, so the arithmetic--geometric
mean inequality for its eigenvalues gives
\[
   N(g\cdot\cA)
   \ge n\bigl(\det X\,\det\eta(X)\bigr)^{1/n}
   =n\bigl(\det\eta(X)\bigr)^{1/n}
   \ge n\,\Capa(\eta)^{1/n}.
\]
Taking the infimum over $g\in G$ proves \eqref{eq:nu-capacity}.

For $W\succeq0$, the range of $\eta(W)$ is $\KK\operatorname{Ran}W$.
Thus fullness of $\KK$ means that $\eta$ is rank non-decreasing,
and Gurvits' capacity theorem \cite[Lemma~4.5]{gurvits2004} gives
$\Capa(\eta)>0$.
\end{proof}

From now on $\KK$ is full, so that $\nu>0$.

For $u>0$, define the \emph{regularized excess energy}
\[
   J(u):=\inf_{g\in G}\{\Delta(g)+uR(g)\}.
\]
The parameter $u$ controls the cost of using a large
transformation to reduce the energy excess.

For fixed $g$, abbreviate $N=N(g \cdot \cA)$ and $R=R(g)$.

\begin{lemma}[Exact identity]
\label{lem:exact-identity}
The infimum of $F_0$ is
\begin{equation}\label{eq:LQ}
  \boxed{\quad
  L:=\inf_{W\succ0}F_0(W)
     =\frac n2(1-\log n)+\frac n2\log\nu.
  \quad}
\end{equation}
This identity holds for every Hermitian pencil, with the convention
$\log0=-\infty$; in particular, $L>-\infty$ if and only if $\nu>0$.
Moreover, if $\nu>0$ and
\begin{equation}\label{eq:t-definition}
  c_0=\sqrt{\frac nN}, \quad
  t=\log(c/c_0),\qquad c=c_0e^t,
\end{equation}
then
\begin{equation}\label{eq:exact-identity}
  \boxed{\begin{aligned}
    F_u(cg^*g)-L
    ={}&\frac n2\log\frac N\nu +\frac n2\bigl(e^{2t}-1-2t\bigr) +u\sqrt{\frac nN}\,e^tR.
  \end{aligned}}
\end{equation}
All three terms are nonnegative.

\end{lemma}

\begin{proof}
To determine $L$, we minimize
$
  f_N(c)=-n\log c+\frac N2 c^2,\qquad c>0,
$
with respect to $c$. The unique minimizer is $c_0$ and
the minimum value is
\begin{equation}\label{eq:minimum-scalar}
  f_N(c_0)=\frac n2(1-\log n)+\frac n2\log N.
\end{equation}
Every $W\succ0$ has the form $cg^*g$, and by \eqref{eq:reduced-form}
with $u=0$ we have $F_0(cg^*g)=f_N(c)$ with $N=N(g\cdot\cA)$.
Taking the infimum of \eqref{eq:minimum-scalar} over $g\in G$
therefore gives \eqref{eq:LQ}; this step does not use $\nu>0$.
This is the first geometric interpretation: minimizing $F_0$
amounts to finding the infimum of the squared norm $N(g \cdot \cA)$ along the
$G$-orbit of the tuple $\cA$.

Substituting $c_0 = \sqrt{n/N}$ and \eqref{eq:t-definition} into
\eqref{eq:reduced-form}, and subtracting \eqref{eq:LQ}, gives
\eqref{eq:exact-identity}.
  Non-negativity of terms is clear from $N\ge\nu$,
$e^{2t}\ge 1+2t$, and $u,c_0,R>0$.
\end{proof}

The essential point is that the first two terms keep the energy
bounded away from zero unless $N$ is close to $\nu$ and $c$ is
comparable to $c_0$.

%============================================================
\begin{lemma}[Scalar reduction]
\label{lem:scalar}
Assume $\nu>0$. There exists $c_1>0$, depending only on
$n$ and $\nu$, such that for every $g\in G$, $c>0$,
and $0<u<1$,
\begin{equation}\label{eq:scalar-bound}
  F_u(cg^*g)-L
  \ge c_1\min\{1,\Delta(g)+uR(g)\}.
\end{equation}

Consequently, there is also a constant $C_1>0$,
depending only on $n$ and $\nu$, such that
\begin{equation}\label{eq:energy-comparison}
  c_1\min\{1,J(u)\}
  \le \cE(u)-L
  \le C_1J(u),
  \qquad 0<u<1.
\end{equation}
Moreover, $J(u)\to0$ as $u\downarrow0$, and hence
\begin{equation}\label{eq:energy-asymptotic-comparison}
  \cE(u)-L\asymp J(u)
  \qquad(u\downarrow0).
\end{equation}
\end{lemma}

\begin{proof}
\smallskip
\noindent\emph{The pointwise lower bound.}
In the exact identity \eqref{eq:exact-identity},
write
\[
  c=\sqrt{\frac nN}\,e^t,
  \qquad
  h(t)=e^{2t}-1-2t.
\]
All three terms in that identity are nonnegative.
We distinguish three cases.

\smallskip
\noindent\emph{Case 1: $N\ge2\nu$.}
The logarithmic term alone gives
\[
  F_u(cg^*g)-L\ge\frac n2\log2.
\]

\smallskip
\noindent\emph{Case 2: $N<2\nu$ and $|t|\ge1$.}
Since
\[
  h(0)=h'(0)=0,
  \qquad h''(t)=4e^{2t}>0,
\]
the function $h$ decreases on $(-\infty,0)$
and increases on $(0,\infty)$. Thus
\[
  h(t)\ge\min\{h(-1),h(1)\}
       =1+e^{-2},
\]
and the second term of the exact identity gives
\[
  F_u(cg^*g)-L\ge\frac n2(1+e^{-2}).
\]

\smallskip
\noindent\emph{Case 3: $N<2\nu$ and $|t|<1$.}
In this case
\[
  c=\sqrt{\frac nN}\,e^t
   \ge\frac1e\sqrt{\frac n{2\nu}}
   =:c'>0.
\]
Also, $0\le (N-\nu)/\nu<1$, so
$\log(1+x)\ge x/2$ for $0\le x\le1$ gives
\[
  \frac n2\log\frac N\nu
  \ge\frac n{4\nu}(N-\nu).
\]
Discarding the nonnegative middle term in
\eqref{eq:exact-identity}, we obtain
\begin{equation}\label{eq:near-bound}
  F_u(cg^*g)-L
  \ge\frac n{4\nu}\Delta(g)+c'uR(g).
\end{equation}

In the first two cases the energy excess is bounded
below by a positive constant; in the third it controls
$\Delta(g)+uR(g)$ linearly. Hence
\eqref{eq:scalar-bound} holds, for example, with
\[
  c_1=\min\left\{
     \frac n2\log2,\,
     \frac n2(1+e^{-2}),\,
     \frac n{4\nu},\,
     \frac1e\sqrt{\frac n{2\nu}}
  \right\}>0.
\]

\smallskip
\noindent\emph{Comparison with the regularized excess energy.}
Taking the infimum in \eqref{eq:scalar-bound} over
$c>0$ and $g\in G$ gives
\[
\begin{aligned}
  \cE(u)-L
  &\ge c_1\inf_{g\in G}
       \min\{1,\Delta(g)+uR(g)\}\\
  &=c_1\min\{1,J(u)\}.
\end{aligned}
\]

For the reverse inequality, fix $g\in G$ and choose
\[
  c_0=\sqrt{\frac n{N(g\cdot\cA)}},
\]
corresponding to $t=0$ in
\eqref{eq:exact-identity}. Since $h(0)=0$,
that identity gives
\[
  F_u(c_0g^*g)-L
  =\frac n2\log\frac N\nu
     +u\sqrt{\frac nN}\,R(g).
\]
Using
\[
  \log\frac N\nu
  =\log\left(1+\frac{\Delta(g)}{\nu}\right)
  \le\frac{\Delta(g)}{\nu}
\]
and $N\ge\nu$, we obtain
\[
  F_u(c_0g^*g)-L
  \le\frac n{2\nu}\Delta(g)
     +\sqrt{\frac n\nu}\,uR(g).
\]
Therefore, with
\[
  C_1=\max\left\{
       \frac n{2\nu},\sqrt{\frac n\nu}
      \right\},
\]
we have
\[
  \cE(u)-L
  \le C_1\bigl(\Delta(g)+uR(g)\bigr).
\]
Taking the infimum over $g$ proves the upper
bound in \eqref{eq:energy-comparison}.
Notice that this argument is valid for every
$g\in G$; no near-minimality assumption is needed.

\smallskip
\noindent\emph{Asymptotic comparison.}
By the definition of $\nu$, for every
$\varepsilon>0$ there exists $g_\varepsilon\in G$
such that $\Delta(g_\varepsilon)<\varepsilon$.
Consequently,
\[
  0\le J(u)
  \le \Delta(g_\varepsilon)+uR(g_\varepsilon)
  <\varepsilon+uR(g_\varepsilon).
\]
Letting $u\downarrow0$ and then
$\varepsilon\downarrow0$ shows that
$J(u)\to0$.

Thus $J(u)<1$ for all sufficiently small $u$,
and \eqref{eq:energy-comparison} becomes
\[
  c_1J(u)\le\cE(u)-L\le C_1J(u).
\]
This is \eqref{eq:energy-asymptotic-comparison}.
\end{proof}

\section{Admissible chains and the tropical program}
\label{sec:tropical_program}

%===========================
%===========================
\subsection{Chains, graded pencils, adapted coordinates}%S3.1.
%===========================================

Let $\mathcal A=(A_1,\ldots,A_r)$ be a full Hermitian pencil with real coefficient span $\mathcal K$. For a subspace $V\subseteq\bC^n$ set
\[
  \KK V:=\sum_{A\in\KK}AV,
  \qquad
  \Phi(V):=(\KK V)^\perp.
\]
Equivalently, $w\in\Phi(V)$ if and only if
$\ip{Aw}{v}=0$ for every $v\in V$ and $A\in\KK$.

\begin{defi}[Tight subspaces]
A subspace $V\subseteq\bC^n$ is \emph{tight} if
$\dim\KK V=\dim V$.
\end{defi}

\begin{defi}[Full tuples and LR-semisimplicity]\label{def:full-LR}
Let $\cC=(C_1,\ldots,C_r)$ be a tuple of complex $n\times n$
matrices, not necessarily Hermitian, and write $\cC V=\sum_iC_iV$
for a subspace $V\subseteq\bC^n$. The tuple is \emph{full} if
$\dim\cC V\ge\dim V$ for every subspace $V$, and $V$ is
\emph{tight} for $\cC$ if $\dim\cC V=\dim V$. A full tuple $\cC$ is
\emph{LR-semisimple} if there are invertible matrices $L$ and $R$
such that $(LC_iR)_{i=1}^r$ is a direct sum of one or more square
tuples, each of which is full and has no nonzero proper tight
subspaces \citep[see][Definition~2.14]{kargin2026algebraic}. We then
call $\cC$ the \emph{LR-direct sum} of these tuples.
\end{defi}

These notions depend only on the complex span of the tuple. For a
basis of $\KK$ they are the notions of the introduction.

\begin{defi}[Self-dual tight chain]\label{ac:def-chain}
A \emph{chain} of $\KK$ is a strictly increasing flag
$\cF=(F_j)_{j=0}^{d}$,
\[
  0=F_0\subsetneq F_1\subsetneq\cdots
  \subsetneq F_{d-1}\subsetneq F_d=\bC^n
\]
whose members are tight and satisfy
\begin{equation}\label{ac:eq-dual}
  \Phi(F_j)=F_{d-j}\qquad (j=0,\ldots,d).
\end{equation}
Its \emph{length} is $d$. We call
\[
 E_j:=F_j\cap F_{j-1}^{\perp},\qquad
 n_j:=\dim E_j\qquad (j=1,\ldots,d)
\]
its \emph{layers} and \emph{layer dimensions}, respectively, and
write $P_j$ for the orthogonal projection onto $E_j$.
\end{defi}

The duality relation has a simple interpretation:
$
  \KK F_j=F_{d-j}^{\perp}.
$
Because the subspaces are tight, it follows that
$\dim F_j+\dim F_{d-j}=n$; in particular,
$n_j=n_{d+1-j}$. Moreover, for every $A\in\KK$,
\begin{equation}\label{ac:eq-vanish}
\begin{aligned}
  \ip{A F_j}{F_{j'}}&=0
  \quad \text{whenever }j+j'\leq d,
  \\
  &\text{or equivalently}
  \\
  P_aAP_b&=0\quad\text{if }a+b\leq d.
\end{aligned}
\end{equation}
Thus each coefficient matrix is block anti-triangular with respect to
$\bC^n=E_1\oplus\cdots\oplus E_d$.

\begin{defi}[Graded pencil]\label{ac:def-gr}
The \emph{graded part} of $A\in\KK$ along a chain $\cF$ is
\begin{equation}\label{ac:eq-graded}
  \gr_{\cF}A
  :=\sum_{j=1}^d P_{d+1-j}AP_j.
\end{equation}
The \emph{graded pencil} is
\[
  \gr_{\cF}\cA
  :=(\gr_{\cF}A_1,\ldots,\gr_{\cF}A_r),
\]
and its coefficient space is
$\gr_{\cF}\KK:=\{\gr_{\cF}A:A\in\KK\}$.
In other words, $\gr_{\cF}\cA$ retains precisely the blocks
on the opposite-layer anti-diagonal $a+b=d+1$ and discards all blocks with $a+b>d+1$.
\end{defi}

The graded pencil of a chain is full. Indeed, after a permutation of
the layers in the target it is the direct sum of its blocks
$(P_{d+1-j}A_iP_j)_i$, which map $E_j$ to $E_{d+1-j}$, and a direct
sum of full tuples is full. For a subspace $Y\subseteq E_j$ put
$X=F_{j-1}\oplus Y$. Then
$\KK F_{j-1}=F_{d+1-j}^\perp\subseteq\KK X\subseteq F_{d-j}^\perp
=E_{d+1-j}\oplus F_{d+1-j}^\perp$, so that
$\KK X=P_{d+1-j}\KK Y\oplus F_{d+1-j}^\perp$, and fullness of $\KK$
gives $\dim P_{d+1-j}\KK Y\ge\dim X-\dim F_{j-1}=\dim Y$. In
particular, Lemma~\ref{pd:lem-polystable} below applies to graded
pencils.

\begin{defi}[Admissible chain]\label{ac:def-adm}
A chain $\cF$ is \emph{admissible} if its graded pencil
$\gr_{\cF}\cA$ is LR-semisimple.  Equivalently, by the scaling
characterization of LR-semisimplicity
(Lemma~\ref{pd:lem-polystable} below), its associated
covariance map is symmetrically DS-scalable: there exists a
positive definite matrix $C$ such that
\[
  \sum_{i=1}^r(\gr_{\cF}A_i)\,C\,(\gr_{\cF}A_i)
  =C^{-1}.
\]
\end{defi}

\begin{example}[Four layers]\label{ac:rem-four}
For $d=4$, the vanishing condition gives the schematic form
\[
 A_i=\begin{pmatrix}
  0&0&0&B_i\\
  0&0&C_i&D_i\\
  0&C_i^*&H_i&E_i\\
  B_i^*&D_i^*&E_i^*&J_i
 \end{pmatrix},
 \qquad
 \gr_{\cF}A_i=\begin{pmatrix}
  0&0&0&B_i\\
  0&0&C_i&0\\
  0&C_i^*&0&0\\
  B_i^*&0&0&0
 \end{pmatrix},
\]
where $H_i$ and $J_i$ are Hermitian blocks.
\end{example}

%=========================================================
\subsubsection*{Unipotent changes of adapted coordinates.}
Let $\cF=(F_j)_{j=0}^d$ be an admissible chain of length $d$,
with layers $E_j$ and projections $P_j$ as in
Definition~\ref{ac:def-chain}.

We consider changes of adapted coordinates that preserve
the flag and act trivially on its successive quotients.
These form the unipotent group
\[
  U_\cF:=
  \{\Theta\in\mathrm{GL}_n(\bC):
    (\Theta-I)F_j\subseteq F_{j-1}
    \text{ for every }j\}.
\]
Equivalently, relative to $E_1\oplus\cdots\oplus E_d$,
the elements of $U_\cF$ are block upper-unitriangular
matrices.

For $\Theta\in U_\cF$, define the raw block support
\[
  \Sigma_\cF(\Theta)
  :=\{(a,b):1\le a\le b\le d,\
       P_a\Theta^*\KK\Theta P_b\ne\{0\}\}.
\]

The blocks on the anti-diagonal $a+b=d+1$ form
the graded pencil. They remain unchanged under
the action of $U_\cF$ (because $\Theta$ acts trivially on each layer quotient),
whereas the blocks with $a+b>d+1$ may change.

We therefore define the higher-block support by
\begin{equation}
\label{defi:support_plus}
  \Sigma_\cF^+(\Theta)
  :=\{(a,b)\in\Sigma_\cF(\Theta):
       a+b>d+1\}.
\end{equation}

%==============================================
\subsection{Tropical program}
\label{sec:tropical_lp}
%===============================================

%===========================================
\subsubsection*{The tropical margin.}
For a higher-block support $\Sigma$, consider
symmetric, nondecreasing weights
\[
  y_1\le\cdots\le y_d,\qquad
  y_{d+1-j}=-y_j.
\]
The degree of block $(a,b)$ is $y_a + y_b$. The opposite-layer blocks then have degree zero.
We seek to make the degrees of all remaining
nonzero blocks (and of the regularizing terms)
as large as possible.

Precisely, define $t^*(\Sigma)$ as the optimal
value of the linear program
\begin{equation}
\label{ms:eq-lp}
\begin{aligned}
 \text{maximize}\quad &t\\
 \text{subject to}\quad
 &y_1\le\cdots\le y_d,\\
 &y_{d+1-j}=-y_j
       &&(1\le j\le d),\\
 &y_a+y_b\ge t
       &&((a,b)\in\Sigma),\\
 &1+y_j\ge t
       &&(1\le j\le d).
\end{aligned}
\end{equation}

The program is feasible and bounded above by $1$.
Its optimal value is attained and rational.
We then put
\begin{equation}
\label{ms:eq-Tmax}
\begin{aligned}
 T(\cF)
   &:=\max_{\Theta\in U_\cF}
       t^*(\Sigma_\cF^+(\Theta)),\\
 T_{\max}(\KK)
   &:=\max_{\cF\text{ admissible}}T(\cF),\\
 \gamma_{\mathrm{trop}}(\KK)
   &:=1-T_{\max}(\KK).
\end{aligned}
\end{equation}

%------------------------------------------------------------
\begin{remark}[Unipotent changes matter for a fixed chain]
\label{ex:unipotent-cancellation}
The higher-block support of a fixed chain is not determined by the
chain alone. For $A=\begin{pmatrix}0&1\\1&c\end{pmatrix}$ with real $c\ne0$ and
the chain $0\subset\bC e_1\subset\bC^2$, the block $(2,2)$ gives
$t^*=2/3$, whereas
$\Theta=\begin{pmatrix}1&-c/2\\0&1\end{pmatrix}\in U_\cF$ gives
$\Theta^*A\Theta=\begin{pmatrix}0&1\\1&0\end{pmatrix}$ and $t^*=1$.
(Here the trivial chain already gives $T_{\max}=1$, so the example
concerns a fixed chain only.)
\end{remark}
%------------------------------------------------------------

Although there may be infinitely many admissible
chains and infinitely many transformations
$\Theta$, there are only finitely many possible
layer-dimension vectors and block-support patterns.
Thus both maxima are taken over finite sets of
rational values. The existence theorem for admissible chains of
full pencils (Theorem~\ref{pd:lem-exist}) therefore implies that both maxima are attained.

The linear program \eqref{ms:eq-lp} has a simple geometric meaning.
Think of the weights $y_1\le\cdots\le y_d$ as points on a line,
placed symmetrically about the origin, and put $\bar a=d+1-a$.
Since $y_a=-y_{\bar a}$, the constraint of a pair $(a,b)\in\Sigma$
reads
\[
   y_b-y_{\bar a}\ge t .
\]
Thus the point $y_b$ lies to the right of the point $y_{\bar a}$, at
distance at least $t$: every element of $\Sigma$ is a rod of length
$t$ that has to fit between two of the points. The remaining
constraints $1+y_j\ge t$ bound the length of the whole
configuration,
\[
   y_d-y_1=-2y_1\le2(1-t).
\]
If $\ell$ rods follow one another along the line, each starting at
or to the right of the point where the previous one ends, then
$\ell t\le2(1-t)$, that is, $t\le2/(\ell+2)$. The next lemma says
that the longest such sequence of rods is the only obstruction.
Figure~\ref{fig:complemented-chain-strict} shows an example with
five points and a longest sequence of three rods.

\begin{lemma}[Longest-path formula for the tropical margin]
\label{lem:tropical-quantization}
Let
$\Sigma\subseteq\{(i,j):1\le i\le j\le d,\ i+j>d+1\}$
be a higher-block support, and let $t^*(\Sigma)$ be the value
of \eqref{ms:eq-lp}. Put $\bar j=d+1-j$.

Construct a directed graph on $\{1,\ldots,d\}$ with the edges
\begin{equation*}
   j\longrightarrow j+1
   \quad\text{of weight }0
   \qquad(1\le j<d),
\end{equation*}
and, for each $(i,j)\in\Sigma$, the edges
\begin{equation*}
   \bar i\longrightarrow j,
   \qquad
   \bar j\longrightarrow i,
   \quad\text{both of weight }1.
\end{equation*}
Parallel edges are allowed. Let $\ell_\Sigma$ be the maximum
sum of edge weights along a directed path from $1$ to $d$;
for $d=1$ the trivial path has weight zero. Then
\begin{equation}\label{eq:tropical-quantization}
   t^*(\Sigma)=\frac{2}{\ell_\Sigma+2},
   \qquad
   0\le\ell_\Sigma\le d-1.
\end{equation}
Moreover, $\ell_\Sigma=0$ if and only if
$\Sigma=\varnothing$.
\end{lemma}

\providecolor{heavy}{HTML}{C24B2B}
\providecolor{isofill}{HTML}{2E8B8B}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, font=\small]
%------------------------------------------------------------------
% (a) block degrees y_a+y_b on the standard flag
%------------------------------------------------------------------
\begin{scope}[x=0.62cm,y=0.62cm]
  \node[anchor=west] at (-1.1,6.3) {(a)};
  % the cell in row p and column q is [q-1,q] x [5-p,6-p]
  \foreach \p in {1,...,5}{
    \pgfmathtruncatemacro{\q}{6-\p}
    \fill[black!10] (\q-1,5-\p) rectangle (\q,6-\p);
    \node at (\q-.5,5.5-\p) {\footnotesize$0$};
  }
  \foreach \p/\q in {2/5,5/2,4/4}{
    \fill[heavy!22] (\q-1,5-\p) rectangle (\q,6-\p);
    \node at (\q-.5,5.5-\p) {\footnotesize$\tfrac25$};
  }
  \foreach \p/\q in {3/5,5/3}{
    \fill[isofill!22] (\q-1,5-\p) rectangle (\q,6-\p);
    \node at (\q-.5,5.5-\p) {\footnotesize$\tfrac35$};
  }
  \foreach \j in {1,...,4}{
    \draw[black!30] (\j,0) -- (\j,5);
    \draw[black!30] (0,\j) -- (5,\j);
  }
  \draw (0,0) rectangle (5,5);
  \foreach \j in {1,...,5}{
    \node[font=\footnotesize] at (\j-.5,5.45) {$\j$};
    \node[font=\footnotesize] at (-.45,5.5-\j) {$\j$};
  }
\end{scope}
%------------------------------------------------------------------
% (b) the poset, with vertex j placed at the weight y_j
%------------------------------------------------------------------
\begin{scope}[xshift=7.4cm, x=4.5cm, y=1cm,
    v/.style={circle, draw, fill=white, inner sep=0pt, minimum size=5.4mm,
              font=\footnotesize},
    tight/.style={->, heavy, line width=1pt, shorten >=1.5pt, shorten <=1.5pt},
    slack/.style={->, isofill, line width=.7pt, shorten >=1.5pt, shorten <=1.5pt}]
  \node[anchor=west] at (-0.82,3.906) {(b)};
  % weight axis
  \draw[->, black!55] (-0.72,0) -- (0.74,0) node[right, black] {$y$};
  \foreach \x/\j/\val in {-0.6/1/-\tfrac35, -0.2/2/-\tfrac15, 0/3/0,
                          0.2/4/\tfrac15, 0.6/5/\tfrac35}{
    \draw[black!55] (\x,0.07) -- (\x,-0.07);
    \node[below, align=center, font=\footnotesize] at (\x,-0.1)
      {$\val\vphantom{\tfrac35}$\\[1pt]$y_{\j}$};
  }
  % levels h_j of the proof of the longest-path lemma
  \begin{scope}[on background layer]
    \foreach \a/\b/\r in {-0.67/-0.53/0, -0.27/0.07/1, 0.13/0.27/2, 0.53/0.67/3}{
      \fill[black!7, rounded corners=3pt] (\a,0.55) rectangle (\b,3.2);
      \node[font=\scriptsize, black!70] at ({(\a+\b)/2},3.4) {$h=\r$};
    }
  \end{scope}
  % guides
  \foreach \x in {-0.6,-0.2,0.2,0.6}
    \draw[black!35, densely dotted] (\x,0.1) -- (\x,0.95);
  \draw[black!35, densely dotted] (0,0.1) -- (0,2.4);
  % vertices
  \node[v] (v1) at (-0.6,1.25) {$1$};
  \node[v] (v2) at (-0.2,1.25) {$2$};
  \node[v] (v4) at ( 0.2,1.25) {$4$};
  \node[v] (v5) at ( 0.6,1.25) {$5$};
  \node[v] (v3) at ( 0,  2.7 ) {$3$};
  % weight-one edges i -> j of the longest-path graph, labelled by y_j - y_i
  \draw[tight] (v1) -- node[below, black] {$\tfrac25$} (v2);
  \draw[tight] (v2) -- node[pos=.25, below, black] {$\tfrac25$} (v4);
  \draw[tight] (v4) -- node[below, black] {$\tfrac25$} (v5);
  \draw[slack] (v1) -- node[above left, black] {$\tfrac35$} (v3);
  \draw[slack] (v3) -- node[above right, black] {$\tfrac35$} (v5);
\end{scope}
\end{tikzpicture}
\caption{The graph of Lemma~\ref{lem:tropical-quantization} for
$d=5$ and $\Sigma=\{(2,5),(4,4),(3,5)\}$, the support that occurs in
Example~\ref{ex:complemented-chain-strict}.
(a)~The cells of $\Sigma$, with the degrees $y_a+y_b$ for the
optimal weights $y=\tfrac15(-3,-1,0,1,3)$; the antidiagonal cells
have degree~$0$.
(b)~The weight-one edges, with the vertex $j$ placed at $y_j$; the
weight-zero edges $j\to j+1$ are not drawn. A pair $(a,b)\in\Sigma$
gives the edges $\bar a\to b$ and $\bar b\to a$, each of length
$y_a+y_b$. The longest path $1\to2\to4\to5$ has weight
$\ell_\Sigma=3$, so $t^*(\Sigma)=2/5$; the edges through the vertex
$3$ have length $3/5$ and are not binding. The shaded bands are the
levels $h_j$ of the proof.
In Example~\ref{ex:complemented-chain-strict}, the matrix unit
$E_{ij}$ of $N_k$ appears in panel~(a) in the cell $(6-i,j)$ and in
panel~(b) as the edge $i\to j$.}
\label{fig:complemented-chain-strict}
\end{figure}

\begin{proof}
All edges point from a smaller index to a larger one,
so the graph is acyclic. It is also invariant under the
reflection of edges
\begin{equation*}
   (p\to q,w)\longmapsto(\bar q\to\bar p,w).
\end{equation*}
For symmetric weights $y_{\bar j}=-y_j$, the order and
support constraints in \eqref{ms:eq-lp} are equivalent to
\begin{equation*}
   y_q-y_p\ge wt
   \qquad\text{for every edge }(p\to q,w).
\end{equation*}
Summing along a path of weight $\ell_\Sigma$ gives
\begin{equation*}
   \ell_\Sigma t
   \le y_d-y_1
   =2y_d
   \le2(1-t),
\end{equation*}
where the last inequality uses $1+y_1\ge t$.
Thus $t^*(\Sigma)\le2/(\ell_\Sigma+2)$.

For the reverse inequality, let $h_j$ be the largest weight
of a path from $1$ to $j$. The zero-weight edges ensure that
these paths exist and that $h_1\le\cdots\le h_d$, with
$h_1=0$ and $h_d=\ell_\Sigma$.
For an edge $(p\to q,w)$ and its reflected edge,
\begin{equation*}
   h_q-h_p\ge w,
   \qquad
   h_{\bar p}-h_{\bar q}\ge w.
\end{equation*}
Set
\begin{equation*}
   t_0=\frac{2}{\ell_\Sigma+2},
   \qquad
   y_j=\frac{h_j-h_{\bar j}}{\ell_\Sigma+2}.
\end{equation*}
These weights are symmetric, and
\begin{equation*}
   y_q-y_p
   =
   \frac{(h_q-h_p)+(h_{\bar p}-h_{\bar q})}
        {\ell_\Sigma+2}
   \ge wt_0
\end{equation*}
on every edge. Hence the order and support constraints hold.
Finally,
\begin{equation*}
   1+y_j\ge1+y_1
   =1-\frac{\ell_\Sigma}{\ell_\Sigma+2}
   =t_0,
\end{equation*}
so $(y,t_0)$ is feasible.

Every path has at most $d-1$ edges, each of weight at most
one, proving $\ell_\Sigma\le d-1$.
An empty support gives $\ell_\Sigma=0$.
Conversely, any weight-one edge can be extended, using
zero-weight edges, to a path from $1$ to $d$.
Thus a nonempty support gives $\ell_\Sigma\ge1$.
\end{proof}

%============================================================
\subsection{The exponent from the lattice of tight subspaces}%S3.3
%============================================================

Write $\mathscr L(\mathcal K)$ for the set of tight subspaces ordered
by inclusion. Fullness makes this a lattice under sum and intersection.
Indeed, for tight $U,W$, the identities
$\mathcal K(U+W)=\mathcal K U+\mathcal K W$ and
$\mathcal K(U\cap W)\subseteq\mathcal K U\cap\mathcal K W$
give
\begin{align*}
  \dim\mathcal K(U+W)+\dim\mathcal K(U\cap W)
  &\le \dim U+\dim W 
  \\
  &=\dim(U+W)+\dim(U\cap W).
\end{align*}
Fullness forces equality in both dimension bounds.

The longest-path formula computes the margin for a fixed support.
To recover the optimum from the lattice, we allow arbitrary
\emph{tight filtrations}, that is, strictly increasing flags of
tight subspaces from $0$ to $\mathbb C^n$, without the self-duality
required of a chain, and ask which consecutive layers can be
combined.
For $U\subseteq V$ in $\mathscr L(\mathcal K)$, call the interval
$[U,V]$ \emph{complemented} if for every tight subspace $X$ with
$U\subseteq X\subseteq V$ there is a tight subspace $Y$ with
$U\subseteq Y\subseteq V$ such that
\[
   X\cap Y=U,\qquad X+Y=V.
\]

\begin{theo}[The singularity exponent from the tight lattice]
\label{thm:tight-lattice-exponent}
Let $\mathcal K$ be a full Hermitian coefficient space. Denote by
$m(\mathcal K)$ the minimum number of layers in a tight filtration
\[
   0=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_m=\mathbb C^n
\]
such that each interval $[F_{j-1},F_j]$ is complemented in the
tight lattice. The minimum is taken over all such filtrations,
without a self-duality requirement. Put
$\ell(\mathcal K)=m(\mathcal K)-1$. Then
\[
   T_{\max}(\mathcal K)=\frac{2}{\ell(\mathcal K)+2},
   \qquad
   \gamma_{\mathrm{trop}}(\mathcal K)
      =\frac{\ell(\mathcal K)}{\ell(\mathcal K)+2}
      =\frac{m(\mathcal K)-1}{m(\mathcal K)+1}.
\]
In particular, full Hermitian coefficient spaces with
order-isomorphic tight lattices have the same value of $T_{\max}$
and hence, by Theorem~\ref{thm:main}, the same singularity exponent.
\end{theo}

The proof is given in Section~\ref{sec:lattice-proof}. It uses the
energy asymptotics of Theorem~\ref{thm:main}; nothing in
Sections~\ref{sec:upper_bound}--\ref{sec:lower_bound} depends on
Theorem~\ref{thm:tight-lattice-exponent}.
Proposition~\ref{prop:Tmax-properties} below shows, without the
theorem, that
$T_{\max}(\mathcal K)=2/(\ell_{\mathrm{trop}}(\mathcal K)+2)$ for an
integer $\ell_{\mathrm{trop}}(\mathcal K)$. In these terms the theorem
says that $\ell_{\mathrm{trop}}(\mathcal K)=\ell(\mathcal K)$.

\begin{example}[A shortest self-dual chain can overestimate the exponent]
\label{ex:complemented-chain-strict}
Let $F$ be the $5\times5$ reversal matrix, so that $Fe_j=e_{6-j}$.
With $E_{ij}$ denoting the matrix units, set
\[
\begin{aligned}
   D   &= \operatorname{diag}(i,2i,0,-2i,-i),\\
   N_1 &= E_{12}+E_{45},\qquad
   N_2 = E_{24},\qquad
   N_3 = E_{13}+E_{35},
\end{aligned}
\]
and let
\[
   \mathcal K
   =\operatorname{span}_{\mathbb R}\{F,FD,FN_1,FN_2,FN_3\}.
\]
Each of $D,N_1,N_2,N_3$ satisfies $M^*=FMF$, so the coefficients
are Hermitian. The pencil is full because $F$ is invertible.

\smallskip
\noindent\emph{The tight lattice.}
A subspace $V$ is tight precisely when $\mathcal K V=FV$, or
equivalently when $V$ is invariant under $D,N_1,N_2,N_3$.
Since $D$ has distinct diagonal entries, every such $V$ is a
coordinate subspace. For every matrix unit $E_{ij}$ occurring in
$N_1,N_2,N_3$, draw an edge $i\to j$:
\[
   1\longrightarrow2\longrightarrow4\longrightarrow5,
   \qquad
   1\longrightarrow3\longrightarrow5.
\]
Since $E_{ij}e_j=e_i$, invariance under the $N_k$ means that
whenever $V$ contains the basis vector at the head of an edge, it
also contains the basis vector at its tail. Thus the tight lattice
is the lattice of order ideals of the five-element poset in which
$i<j$ whenever there is an edge $i\to j$.

\smallskip
\noindent\emph{The standard flag and its graph.}
The members of the coordinate flag
\[
   F_j=\operatorname{span}\{e_1,\ldots,e_j\},
   \qquad 0\le j\le5,
\]
are tight, and the flag is self-dual, since
$\Phi(F_j)=(FF_j)^\perp=F_{5-j}$. The coefficients $F$ and $FD$
lie on the antidiagonal, and each matrix unit $E_{ij}$ occurring in
an $N_k$ contributes to $FN_k$ the block $(6-i,j)$, which lies
below the antidiagonal because $i<j$. Hence the graded pencil of
this flag is spanned by $F$ and $FD$. Multiplication by $F$ on the
left makes it diagonal, so it is a direct sum of five full pencils
of size one, and the flag is an admissible chain. In the standard
coordinates its higher-block support is
\[
   \Sigma=\{(2,5),\,(4,4),\,(3,5)\},
\]
and the weight-one edges of the graph of
Lemma~\ref{lem:tropical-quantization} are exactly the five edges
displayed above; see Figure~\ref{fig:complemented-chain-strict}.
The longest path $1\to2\to4\to5$ has weight $3$, so
$t^*(\Sigma)=2/5$. The largest path weights from the vertex $1$ are
$h=(0,1,1,2,3)$, and the weights constructed in the proof of the
lemma are
\[
   (y_1,y_2,y_3,y_4,y_5)=\tfrac15(-3,-1,0,1,3).
\]
An edge $i\to j$ corresponds to a block of degree
$y_{6-i}+y_j=y_j-y_i$. This degree is $2/5$ along each edge of the
longest path and $3/5$ along each edge through the vertex $3$, and
$1+y_1=2/5$.

\smallskip
\noindent\emph{The minimum number of layers.}
For order ideals $I\subseteq J$, the interval $[I,J]$ is the
ideal lattice of the induced poset $J\setminus I$. It is
complemented precisely when $J\setminus I$ is an antichain:
a complement of an ideal must be its set-theoretic complement,
and the complement of every ideal is an ideal exactly in an
antichain. Hence the four comparable vertices $1,2,4,5$ must
enter in four distinct layers of any tight filtration with
complemented successive intervals.

Four layers suffice. The path weights $h=(0,1,1,2,3)$ agree on the
layers $2$ and $3$ of the standard flag; merge these two layers.
(This is the general construction of
Lemma~\ref{lem:coarsening-path-levels}.) In order-ideal notation,
the resulting filtration is
\[
   \varnothing\subsetneq\{1\}\subsetneq\{1,2,3\}
   \subsetneq\{1,2,3,4\}\subsetneq\{1,2,3,4,5\}.
\]
The only layer with two vertices is $\{2,3\}$, an antichain.
Thus $m(\mathcal K)=4$, and Theorem~\ref{thm:tight-lattice-exponent}
gives
\[
   \ell(\mathcal K)=3,
   \qquad
   T_{\max}(\mathcal K)=\frac25.
\]
In particular, the standard flag in the standard coordinates attains
$T_{\max}(\mathcal K)$.

\smallskip
\noindent\emph{Self-dual filtrations.}
The filtration with four layers is not self-dual: in order-ideal
notation, $\Phi(\{1,2,3\})=\{1,2\}$, which is not one of its
members. In a self-dual chain, opposite layers have equal
dimension. Since the ambient dimension is odd, the number of layers
must also be odd. A self-dual chain with complemented successive
intervals therefore has at least five layers. Five suffice: the
successive intervals of the standard flag have two elements each.
For such a chain the general bound $\ell_\Sigma\le d-1$ of
Lemma~\ref{lem:tropical-quantization} gives only
$\ell(\mathcal K)\le4$, whereas $\ell(\mathcal K)=3$.
The strict inequality comes from the middle vertex. Self-duality
makes it a layer of its own, but it does not lie on the longest
path: the two edges through it have degree $3/5$, strictly above
the margin $2/5$.
\end{example}

%==============================================================
\subsection{Closed orbits and polystability}%S3.3
%==============================================================

The relation between closed orbits and vectors of minimal norm goes
back to \citet{kempf_ness1979} for complex reductive groups. We use
its version for real reductive groups, due to
\citet{richardson_slodowy1990} and recalled in
Appendix~\ref{app:git}. For the left--right action of
Remark~\ref{app:rs-LR}, the minimization of the norm along an orbit
is the operator scaling problem
\citep{gurvits2004,ggow2020,bgowW2018}; the congruence action is its
restriction to the pairs $(g,g)$.

\subsubsection*{Destabilizing directions and admissible chains}
\label{sec:admissible-existence}

We have defined admissible chains by requiring their graded
pencils to be LR-semisimple.  It remains to show that such chains
exist.  The basic idea is geometric: move a full pencil towards
the unique closed orbit in its orbit closure, and record the
directions in which its coefficients disappear.  The spectral
subspaces of a suitable Hermitian one-parameter subgroup will
form the required chain.

Two points need care.  First, the limit must remain full.
Second, an ordinary congruence preserves the underlying flag
but not its orthogonal layers.  A change of adapted coordinates
is needed to compare the graded pencils and their block supports.

%--------------------------------------------------------------
\subsubsection*{Fullness and closed orbits}
%--------------------------------------------------------------

Recall that $N(v)=\|v\|^2$ and
$\nu=\inf_{g\in G}N(g\cdot\cA)$.  The following
criterion explains why the closed orbit of a full pencil cannot
be zero.  The implication from fullness to $\nu>0$ is
Lemma~\ref{lem:nu-positive}; we record the remaining equivalences
for completeness.

\begin{propo}[Fullness and the orbit minimum]\label{co:prop-full}
For a Hermitian pencil $\cA$ with coefficient space $\KK$, the
following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item\label{co:full-i}
 $\KK$ is full: $\dim\KK R\ge\dim R$ for every
 subspace $R\subseteq\bC^n$;
\item\label{co:full-ii}
 $0\notin\overline{G\cdot\cA}$;
\item\label{co:full-iii}
 $\nu>0$;
\item\label{co:full-iv}
 $L:=\inf_{W\succ0}F_0(W)>-\infty$;
\item\label{co:full-v}
 $\Capa(\eta)>0$, where
 $\displaystyle\Capa(\eta)=\inf_{W\succ0}
       \frac{\det\eta(W)}{\det W}$.
\end{enumerate}
Moreover,
\begin{equation}\label{co:eq-L-cap}
  L\ge\frac n2+\frac12\log\Capa(\eta).
\end{equation}
\end{propo}

\begin{proof}
If $\KK$ is full, then $\Capa(\eta)>0$ by
Lemma~\ref{lem:nu-positive}; thus \ref{co:full-i} implies
\ref{co:full-v}.  By the inequality \eqref{eq:nu-capacity} of the
same lemma, \ref{co:full-v} implies \ref{co:full-iii}.  Since $N$
is the squared norm on $V$, the condition $\nu>0$ says precisely
that the orbit $G\cdot\cA$ stays away from zero; hence
\ref{co:full-iii} and \ref{co:full-ii} are equivalent.  A non-full
pencil admits a degeneration to zero, by
Lemma~\ref{co:lem-destab} in Appendix~\ref{sec:not_full_lemma}, so
\ref{co:full-ii} implies \ref{co:full-i}.  This completes the
cycle of implications among \ref{co:full-i}, \ref{co:full-ii},
\ref{co:full-iii}, and \ref{co:full-v}.  Finally, the scalar
identity \eqref{eq:LQ} shows that \ref{co:full-iii} and
\ref{co:full-iv} are equivalent.

It remains to prove \eqref{co:eq-L-cap}.  If $\Capa(\eta)=0$, the
right-hand side is $-\infty$ and there is nothing to prove.
Otherwise, substituting \eqref{eq:nu-capacity} into \eqref{eq:LQ}
gives
\begin{align*}
  L&=\frac n2(1-\log n)+\frac n2\log\nu\\
   &\ge\frac n2(1-\log n)+\frac n2\log n+\frac12\log\Capa(\eta)
   =\frac n2+\frac12\log\Capa(\eta).
\end{align*}
\end{proof}

A full Hermitian pencil is called \emph{polystable} if its
congruence orbit is closed.  Here is the connection with the
algebraic notion used in the definition of admissibility.

\begin{lemma}[Polystability and symmetric scaling]
\label{pd:lem-polystable}
For a full Hermitian pencil $\cB$ the following are equivalent:
\textup{(i)} $G\cdot\cB$ is closed;
\textup{(ii)} $\cB$ is symmetrically DS-scalable;
\textup{(iii)} $\cB$ is LR-semisimple.
\end{lemma}

\begin{proof}
A closed orbit contains a minimal tuple
$\cC=g\cdot\cB$ by Theorem~\ref{app:rs-minimal}.
Since $\cC\ne0$, balance gives
$\sum_iC_i^2=\lambda I$ with $\lambda>0$.
Thus $W=\lambda^{-1/2}I$ solves
$\eta_{\cC}(W)=W^{-1}$; the corresponding solution for
$\cB$ is $g^*Wg$.  Conversely, a symmetric DS normalizer
produces a balanced tuple in the same $G$-orbit by
\eqref{co:eq-DS-to-balanced}.  Such a tuple is minimal,
and its orbit is closed.  The equivalence with
LR-semisimplicity is proved in \cite[Theorem~5.3]{kargin2026algebraic}.
\end{proof}

\begin{lemma}[The closed orbit of a full pencil is full]
\label{co:lem-closed-full}
A nonzero Hermitian tuple $\cB$ satisfying the balance condition
$\sum_iB_i^2=\lambda I$ is full.  Consequently, if $\cA$ is a full
Hermitian pencil, then every tuple in the unique closed orbit
$\cO(\cA)\subseteq\overline{G\cdot\cA}$ of
Theorem~\ref{app:rs-degeneration} is full; in particular, every
minimal tuple in $\overline{G\cdot\cA}$ is full and polystable.
\end{lemma}

\begin{proof}
Taking traces in the balance condition gives
$n\lambda=N(\cB)>0$.  The map
$\Psi(X)=\lambda^{-1}\sum_iB_iXB_i$ is therefore unital and
trace-preserving.  For a subspace $R$ with orthogonal projection
$P_R$,
\[
  0\preceq\Psi(P_R)\preceq I,
  \qquad \Tr\Psi(P_R)=\dim R.
\]
Thus $\operatorname{rank}\Psi(P_R)\ge\dim R$, while
$\operatorname{Ran}\Psi(P_R)=\cB R$.  Hence
$\dim\cB R\ge\dim R$ for every $R$, and $\cB$ is full.

Now let $\cA$ be full.  By Proposition~\ref{co:prop-full},
$0\notin\overline{G\cdot\cA}$, so the closed orbit $\cO(\cA)$ is
nonzero.  By Theorem~\ref{app:rs-minimal} it contains a minimal
tuple, which is balanced by Lemma~\ref{lem:balance} and hence
full by the first part.  Fullness is preserved by congruence,
because $(g\cdot\cB)R=g\bigl(\cB(g^*R)\bigr)$.  Therefore every
tuple in $\cO(\cA)$ is full.  Finally, a minimal tuple in
$\overline{G\cdot\cA}$ has a closed orbit by
Theorem~\ref{app:rs-minimal}, so it belongs to $\cO(\cA)$; it is
therefore full and polystable.
\end{proof}

%--------------------------------------------------------------
\subsection{Transport and existence}%3.4
%--------------------------------------------------------------

\subsubsection*{Transport}
For any tuple $\cV=(V_i)$ and subspace $R$, write
$\cV R=\sum_iV_iR$ and
$\Phi_{\cV}(R)=(\cV R)^\perp$.
If $\cV=g^*\cA g$ with $g\in\GL_n(\bC)$, then
\begin{equation}\label{pd:eq-transport}
  \cA(gR)=g^{-*}(\cV R),
  \qquad
  \Phi_{\cA}(gR)=g\Phi_{\cV}(R).
\end{equation}
In particular, the image under $g$ of a self-dual tight
chain for $\cV$ is a self-dual tight chain for $\cA$.
There is a small complication: $g$ does not normally send
orthogonal layers to orthogonal layers.  The next lemma
identifies the induced maps on the successive quotients and
uses them to correct $g$ by an adapted unipotent map.

\begin{lemma}[Transport of chains under congruence]
\label{pd:lem-transport}
Let $\cV=g^*\cA g$, where $g\in\GL_n(\bC)$, and
let $\cF=(F_j)_{j=0}^d$ be a chain of $\cV$.
Write $E_j=F_j\ominus F_{j-1}$ and let $P_j$ be the
projections onto $E_j$.  Define
\[
  \mathcal G_j=gF_j,\qquad
  E'_j=\mathcal G_j\ominus\mathcal G_{j-1},
\]
and let $P'_j$ be the projections onto $E'_j$.  Set
\[
  D_j=P_jg^{-1}|_{E'_j}:E'_j\longrightarrow E_j,
  \qquad
  D=\sum_{j=1}^dP_jg^{-1}P'_j,
  \qquad \Theta=gD.
\]
Then $\mathcal G=(\mathcal G_j)$ is a chain of $\cA$,
all $D_j$ are invertible, and
$\Theta\in U_{\mathcal G}$.  Moreover,
\begin{equation}\label{pd:eq-gr-congruent}
  \gr_{\mathcal G}\cA
       =D^*(\gr_{\cF}\cV)D,
\end{equation}
and, for every coefficient index $\ell$,
\begin{equation}\label{pd:eq-Theta}
\begin{aligned}
  \Theta^*A_\ell\Theta&=D^*V_\ell D,\\
  P'_i(\Theta^*A_\ell\Theta)P'_j
      &=D_i^*(P_iV_\ell P_j)D_j.
\end{aligned}
\end{equation}
Thus the two tuples have the same block support under
identification of the corresponding layers.  Finally,
$\cF$ is admissible for $\cV$ if and only if
$\mathcal G$ is admissible for $\cA$.
\end{lemma}

The proof is a direct block calculation; it is given in
Appendix~\ref{app:chains-transport}.

\begin{coro}[Unipotent changes preserve the graded pencil]
\label{pd:cor-gr-invariant}
Let $\cF$ be a chain of $\cA$ and let $\Theta\in U_{\cF}$.  Then
$\cF$ is a chain of $\Theta^*\cA\Theta$, and
\begin{equation}\label{pd:eq-gr-invariant}
  \gr_{\cF}(\Theta^*\cA\Theta)=\gr_{\cF}\cA.
\end{equation}
In particular, $\cF$ is admissible for $\Theta^*\cA\Theta$ if and
only if it is admissible for $\cA$.
\end{coro}

\begin{proof}
Apply Lemma~\ref{pd:lem-transport} to the pencil
$\Theta^*\cA\Theta$ in place of $\cA$, with $g=\Theta^{-1}$; the
tuple denoted by $\cV$ in the lemma is then
$(\Theta^{-1})^*(\Theta^*\cA\Theta)\Theta^{-1}=\cA$, of which
$\cF$ is a chain.  Since $\Theta^{-1}F_j=F_j$ for every $j$, the
transported chain is $\mathcal G=\cF$, with the same layers
$E_j$.  Moreover, $(\Theta-I)E_j\subseteq F_{j-1}$ gives
$P_j\Theta|_{E_j}=\id_{E_j}$, so $D_j=\id_{E_j}$ and $D=I$.  The
lemma therefore shows that $\cF$ is a chain of
$\Theta^*\cA\Theta$, and \eqref{pd:eq-gr-congruent} becomes
\eqref{pd:eq-gr-invariant}.  The statement about admissibility is
the last assertion of the lemma.
\end{proof}

%--------------------------------------------------------------
\subsubsection*{From a closed-orbit limit to an admissible chain}
%--------------------------------------------------------------

Let $a\in\fp$ be nonzero, with distinct eigenvalues
$c_1<\cdots<c_d$, orthogonal eigenspaces $E_j$, and
projections $P_j$.  Its increasing eigenflag is
\[
  F_j=E_1\oplus\cdots\oplus E_j,
  \qquad F_0=0,\quad F_d=\bC^n.
\]
Under congruence by $e^{-ta}$, the $(i,j)$ block of a tuple $\cV$
has weight $c_i+c_j$:
\begin{equation}\label{pd:eq-degree}
  P_i(e^{-ta}\cdot\cV)P_j
    =e^{-t(c_i+c_j)}P_i\cV P_j.
\end{equation}

\begin{propo}[Polystable limits determine admissible chains]
\label{pd:prop-destab}
Let $\cA$ be full, let $\cV=g^*\cA g$ for some
$g\in\GL_n(\bC)$, and suppose that
$a\in\fp\setminus\{0\}$ satisfies
\[
  e^{-ta}\cdot\cV\longrightarrow\cB
  \qquad(t\to+\infty),
\]
where the Hermitian tuple $\cB$ is full and polystable.
Let $c_1<\cdots<c_d$, $E_j$, $P_j$, and $\cF=(F_j)$ be
the spectral data of $a$ as above.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=3pt]
\item\label{pd:destab-i}
  Every negative-degree block of $\cV$ vanishes, and
  $\cB$ is precisely the degree-zero part of $\cV$.
\item\label{pd:destab-ii}
  The eigenvalues of $a$ are symmetric, with matching
  multiplicities:
  \[
    c_{d+1-j}=-c_j,\qquad
    \dim E_{d+1-j}=\dim E_j.
  \]
  Hence $d\ge2$ and $\cB=\gr_{\cF}\cV$.
\item\label{pd:destab-iii}
  The eigenflag $\cF$ is an admissible chain for $\cV$.
  Its transport $\mathcal G=g\cF$ is admissible for
  $\cA$, with
  $\gr_{\mathcal G}\cA=D^*\cB D$.
\item\label{pd:destab-iv}
  The corresponding $\Theta=gD$ lies in
  $U_{\mathcal G}$, and the block supports of
  $\Theta^*\cA\Theta$ and $\cV$ agree through the
  maps $D_j$, as in \eqref{pd:eq-Theta}.
\end{enumerate}
\end{propo}

\begin{proof}
The weight formula \eqref{pd:eq-degree} proves
\ref{pd:destab-i}: the blocks with $c_i+c_j<0$ must
vanish, while the zero-degree blocks constitute $\cB$.
In particular, for every eigenvalue $c$ of $a$,
\[
  \cB E_c\subseteq E_{-c},
\]
where $E_{-c}=0$ if $-c$ is absent.  As $\cB$ is full,
\[
  \dim E_c\le\dim(\cB E_c)\le\dim E_{-c}.
\]
Applying the same inequality to $-c$ proves the spectral
symmetry in \ref{pd:destab-ii}.  Thus the degree-zero
blocks lie exactly on the opposite-layer anti-diagonal
$i+j=d+1$, and $\cB=\gr_{\cF}\cV$.

It remains to explain why this flag is tight.  Spectral
symmetry and the vanishing of negative-degree blocks give
\[
  \cV F_j\subseteq
  E_{d+1-j}\oplus\cdots\oplus E_d
  =F_{d-j}^{\perp}.
\]
Fullness of $\cV$ gives $\dim(\cV F_j)\ge\dim F_j$;
symmetry gives $\dim F_{d-j}^{\perp}=\dim F_j$.
The inclusion must therefore be equality:
\[
  \cV F_j=F_{d-j}^{\perp}\qquad(0\le j\le d).
\]
Hence $\cF$ is a self-dual tight chain.  Its graded
pencil is $\cB$, which is LR-semisimple by
Lemma~\ref{pd:lem-polystable}.  This proves its
admissibility.  The remaining assertions, including the
transport of block supports, follow from
Lemma~\ref{pd:lem-transport}.
\end{proof}

%--------------------------------------------------------------
\subsubsection*{Existence of admissible chains}
%--------------------------------------------------------------

\begin{theo}[Existence of admissible chains]
\label{pd:lem-exist}
Every full Hermitian pencil $\cA$ has an admissible chain.
If $\cA$ is LR-semisimple, the trivial chain is
admissible.  Otherwise there exists a nonzero
$a\in\fp$ whose eigenflag is an admissible chain of
length at least two.  More precisely, this holds for every
$a\in\fp$ for which $e^{-ta}\cdot\cA$ converges to a
point of the unique closed orbit $\cO(\cA)$.
\end{theo}

\begin{proof}
For an LR-semisimple pencil, the trivial chain is
admissible by definition.  Otherwise the orbit is not closed,
by Lemma~\ref{pd:lem-polystable}.  The real reductive
degeneration theorem \ref{app:rs-degeneration} gives a
nonzero $a\in\fp$ and a limit
\[
  \cC=\lim_{t\to+\infty}e^{-ta}\cdot\cA
       \in\cO(\cA).
\]
The limit $\cC$ is full and polystable by
Lemma~\ref{co:lem-closed-full}.
Proposition~\ref{pd:prop-destab}, applied with $g=I$, now makes
the eigenflag of $a$ admissible.  The same argument applies to every
Hermitian direction with a limit in $\cO(\cA)$.
\end{proof}

%------------------------------------------------
\subsection{The canonical graded limit}%3.5
\label{sec:graded-limit}
%------------------------------------------------

Theorem~\ref{app:rs-degeneration} associates to $\cA$ a unique
closed orbit $\cO(\cA)\subseteq\overline{G\cdot\cA}$.
We now identify this orbit using admissible chains and compute
its minimal norm in terms of a symmetric DS normalizer.

\begin{lemma}[Canonical graded limit and variational value]
\label{co:lem-capacity}
Let $\cF$ be an admissible chain of a full Hermitian pencil
$\cA=(A_1,\ldots,A_r)$. Put $\cB=\gr_{\cF}\cA$, and choose
any $\hat W\succ0$ satisfying
$\eta_{\cB}(\hat W)=\hat W^{-1}$; such a matrix exists by
admissibility. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{co:cap-closure}
  $\cB\in\overline{G\cdot\cA}$.
\item\label{co:cap-closed}
  $G\cdot\cB=\cO(\cA)$. In particular, the graded pencils
  of any two admissible chains are
  $\operatorname{SL}_n(\bC)$-congruent.
\item\label{co:cap-value}
  One has
  \begin{equation*}
    \nu=n(\det\hat W)^{-2/n},
    \qquad
    L=\min_{W\succ0}F_0^{\cB}(W)
      =\frac n2-\log\det\hat W.
  \end{equation*}
  For the fixed tuple $\cA$, the determinant $\det\hat W$
  is independent of both the admissible chain and the chosen
  symmetric DS normalizer of its graded pencil.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Let $P_1,\ldots,P_d$ be the layer projections and set
\begin{equation*}
  D=\sum_{j=1}^d\left(j-\frac{d+1}{2}\right)P_j.
\end{equation*}
The symmetry of the layer dimensions gives $\Tr D=0$, so
$e^{-tD}\in G$. Since $P_jA_iP_\ell=0$ when $j+\ell\le d$,
\begin{equation*}
  e^{-tD}A_i e^{-tD}
  =\sum_{j+\ell\ge d+1}
    e^{-t(j+\ell-d-1)}P_jA_iP_\ell
  \longrightarrow
  \sum_{j+\ell=d+1}P_jA_iP_\ell=B_i.
\end{equation*}
Thus $e^{-tD}\cdot\cA\to\cB$.

\smallskip
\noindent\emph{(b)} By admissibility and
Lemma~\ref{pd:lem-polystable}, the orbit $G\cdot\cB$ is
closed. Part~\ref{co:cap-closure} and uniqueness of the closed
orbit in Theorem~\ref{app:rs-degeneration} therefore give
$G\cdot\cB=\cO(\cA)$.

\smallskip
\noindent\emph{(c)} Set
\begin{equation*}
  b=(\det\hat W)^{-1/(2n)}\hat W^{1/2}\in G,
  \qquad \cC=b\cdot\cB.
\end{equation*}
By \eqref{co:eq-DS-to-balanced}, $\cC$ is balanced, with
$N(\cC)=n(\det\hat W)^{-2/n}$.
Lemma~\ref{lem:balance} and Theorem~\ref{app:rs-minimal}
show that $\cC$ is minimal. Since it belongs to $\cO(\cA)$,
its squared norm is the common minimum on this orbit and on
$\overline{G\cdot\cA}$; hence
\begin{equation*}
  \nu=N(\cC)=n(\det\hat W)^{-2/n}.
\end{equation*}

Applying the scalar identity \eqref{eq:LQ} to $\cA$ and
$\cB$, whose orbit-norm infima are both $\nu$, gives
\begin{equation*}
  L=\inf_{W\succ0}F_0^{\cB}(W)
   =\frac n2(1-\log n)+\frac n2\log\nu
   =\frac n2-\log\det\hat W.
\end{equation*}
This infimum is attained at $\hat W$, because
\begin{equation*}
  F_0^{\cB}(\hat W)
  =-\log\det\hat W
   +\frac12\Tr\bigl(\hat W\eta_{\cB}(\hat W)\bigr)
  =\frac n2-\log\det\hat W.
\end{equation*}
Finally, the formula for $\nu$ proves the asserted independence
of $\det\hat W$.
\end{proof}

%=======================================
\subsection{Properties of $T_{\max}$}%3.6
\label{sec:properties_Tmax}
%=========================================
\begin{propo}[Properties of $T_{\max}$]
\label{prop:Tmax-properties}
Let $\KK\subseteq\Herm_n(\bC)$ be full.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=3pt]
\item\label{Tmax:attained}
  The maxima in \eqref{ms:eq-Tmax} are attained, and
  $T_{\max}(\KK)$ depends only on the subspace $\KK$, not on a
  choice of its generators.
\item\label{Tmax:range}
  There is an integer $\ell_{\mathrm{trop}}(\KK)\in\{0,1,\ldots,n-1\}$
  such that $T_{\max}(\KK)=2/(\ell_{\mathrm{trop}}(\KK)+2)$.
  In particular,
  \[
     \frac{2}{n+1}\le T_{\max}(\KK)\le1 .
  \]
\item\label{Tmax:regular}
  $T_{\max}(\KK)=1$ if and only if $\KK$ is LR-semisimple.
\item\label{Tmax:congruence}
  $T_{\max}$ and $\gamma_{\mathrm{trop}}$ are invariant under
  congruence of the coefficient space:
  $T_{\max}(g^*\KK g)=T_{\max}(\KK)$ for every
  $g\in\GL_n(\bC)$.
\end{enumerate}
\end{propo}

\begin{proof}
Fix a basis $\cA$ of $\KK$.

\smallskip
\noindent\ref{Tmax:attained}
By Theorem~\ref{pd:lem-exist}, $\KK$ has an admissible chain.  As
explained after \eqref{ms:eq-Tmax}, only finitely many
layer-dimension vectors and block-support patterns occur, so
both maxima are taken over nonempty finite sets.  Chains, their
graded coefficient spaces, the groups $U_\cF$ and the supports
$\Sigma_\cF^+(\Theta)$ are defined in terms of $\KK$ alone, and
LR-semisimplicity is a property of the coefficient space.

\smallskip
\noindent\ref{Tmax:range}
Choose an admissible chain $\cF$ with $d$ layers and
$\Theta\in U_\cF$ attaining $T_{\max}(\KK)$.  By
Lemma~\ref{lem:tropical-quantization},
$T_{\max}(\KK)=2/(\ell+2)$ with
$\ell=\ell_{\Sigma_\cF^+(\Theta)}$ and
$0\le\ell\le d-1\le n-1$.  Thus $\ell_{\mathrm{trop}}(\KK)=\ell$.

\smallskip
\noindent\ref{Tmax:regular}
If $\KK$ is LR-semisimple, the trivial chain
$0\subsetneq\bC^n$ is admissible: it is a chain because $\KK$ is
full, and its graded pencil is $\cA$ itself.  It has one layer
and empty higher-block support, so $t^*=1$ and
$T_{\max}(\KK)=1$.

Conversely, suppose that $T_{\max}(\KK)=1$, and let $\cF$ and
$\Theta\in U_\cF$ attain the maximum.  By
Lemma~\ref{lem:tropical-quantization}, the support
$\Sigma_\cF^+(\Theta)$ is empty.  By
Corollary~\ref{pd:cor-gr-invariant}, $\cF$ is a chain of
$\Theta^*\cA\Theta$, so the blocks of $\Theta^*\cA\Theta$ with
$a+b<d+1$ vanish by \eqref{ac:eq-vanish}, and those with
$a+b>d+1$ vanish because the support is empty.  Hence
\[
  \Theta^*\cA\Theta=\gr_\cF(\Theta^*\cA\Theta)=\gr_\cF\cA,
\]
which is LR-semisimple because $\cF$ is admissible.
LR-semisimplicity is invariant under invertible congruence, so
$\KK$ is LR-semisimple.

\smallskip
\noindent\ref{Tmax:congruence}
Let $\widetilde{\mathcal K}=g^*\mathcal K g$ with
$g\in\operatorname{GL}_n(\mathbb C)$. The map
$\mathcal F\mapsto\mathcal G:=g\mathcal F$ is a bijection between
the admissible chains of $\widetilde{\mathcal K}$ and those of
$\mathcal K$, preserving their layer dimensions. Fix such a pair
of chains, and denote their orthogonal layers by $E_j,E'_j$ and
the corresponding projections by $P_j,P'_j$.
The transport lemma provides isomorphisms $D_j:E'_j\to E_j$ such that,
with $D=\bigoplus_jD_j$, one has $\Theta_0:=gD\in U_{\mathcal G}$.

Since $D$ maps the layers of $\mathcal G$ onto those of $\mathcal F$,
we have $D^{-1}U_{\mathcal F}D=U_{\mathcal G}$. Hence
\begin{equation*}
  U_{\mathcal F}\longrightarrow U_{\mathcal G},\qquad
  \Theta\longmapsto
  \Theta':=\Theta_0(D^{-1}\Theta D)=g\Theta D,
\end{equation*}
is a bijection. For every pair of layers,
\begin{equation*}
  P'_i\bigl(\Theta'^*\mathcal K\Theta'\bigr)P'_j
  =D_i^*\bigl(P_i\Theta^*\widetilde{\mathcal K}\Theta P_j\bigr)D_j.
\end{equation*}
Because $D_i$ and $D_j$ are invertible, the block on the left
vanishes if and only if the block on the right vanishes.
Thus corresponding choices of $\Theta$ and $\Theta'$ have the
same higher-block support and define identical tropical linear programs.
It follows that
\begin{equation*}
  T_{\widetilde{\mathcal K}}(\mathcal F)
  =T_{\mathcal K}(g\mathcal F),
\end{equation*}
where the subscript specifies the coefficient space.
Taking the maximum over admissible chains gives
\begin{equation*}
  T_{\max}(g^*\mathcal K g)=T_{\max}(\mathcal K).
\end{equation*}

In particular, $\gamma_{\mathrm{trop}}(\mathcal K)=1-T_{\max}(\mathcal K)$
is congruence invariant as well.
\end{proof}

%=========================================
\section{Upper bound via tropical trial families}%S4
\label{sec:upper_bound}
%=================================================

Throughout this section $\cF$ is an admissible chain of $\cA$ of length $d$,
with layers $E_1,\dots,E_d$, projections $P_a$, and $\bar a:=d+1-a$.
We write $\cB=\gr_\cF\cA$ and, for $\Theta\in U_\cF$,
\begin{align*}
  \cC_\Theta:=\Theta^*\cA\Theta,
  \qquad
  \cC_\Theta^{\{a,b\}}
   &:=\bigl(P_a\Theta^*A_i\Theta P_b+P_b\Theta^*A_i\Theta P_a\bigr)_{i=1}^r
   \quad(a<b),
   \\
  \cC_\Theta^{\{a,a\}}&:=\bigl(P_a\Theta^*A_i\Theta P_a\bigr)_{i=1}^r .
\end{align*}
By Corollary~\ref{pd:cor-gr-invariant}, $\cF$ is a chain of $\cC_\Theta$ and
$\gr_\cF\cC_\Theta=\cB$,
and by \eqref{ac:eq-vanish} the blocks of $\cC_\Theta$ with $a+b<d+1$
vanish.  Hence
\begin{equation}\label{ub:eq-decomp}
  \cC_\Theta=\cB+\sum_{(a,b)\in\Sigma_\cF^+(\Theta)}\cC_\Theta^{\{a,b\}},
\end{equation}
where $\Sigma_\cF^+(\Theta)$ is the higher-block support
\eqref{defi:support_plus}; every summand in the sum is nonzero.

For a Hermitian tuple $\cC$ and $W\succ0$ put
\[
  \|\cC\|_W^2:=\sum_i\Tr(WC_iWC_i)=\Tr\bigl(W\eta_{\cC}(W)\bigr)
             =\sum_i\|W^{1/2}C_iW^{1/2}\|_{\mathrm{HS}}^2 ,
\]
so that $F_0^{\cC}(W)=-\log\det W+\tfrac12\|\cC\|_W^2$, and
$\|\cC\|_W>0$ unless $\cC=0$.

\subsubsection*{Block-diagonal DS normalizer}

\begin{lemma}[Block-diagonal DS normalizer]
\label{ub:lem-blockdiag}
Let $\cF$ be an admissible chain of a full Hermitian
pencil $\cA$, with layers $E_1,\ldots,E_d$, and let
$\cB=\gr_\cF\cA$.
Then $\cB$ admits a positive definite DS normalizer
$\widehat W$ which is block diagonal with respect
to the layers:
\[
  \eta_\cB(\widehat W)=\widehat W^{-1},
  \qquad
  \widehat W=\sum_{a=1}^dP_a\widehat WP_a.
\]
\end{lemma}

\begin{proof}
Let
\[
  \mathcal D
  =\bigoplus_{a=1}^d\operatorname{End}(E_a)
  \subseteq M_n(\bC)
\]
be the algebra of block-diagonal matrices.
Since each coefficient $B_i$ of the graded pencil
has nonzero blocks only between opposite layers,
\[
  B_iE_a\subseteq E_{\bar a},
  \qquad \bar a=d+1-a.
\]
Consequently,
\begin{equation}\label{ub:eq-D-invariant}
  \eta_\cB(\mathcal D)\subseteq\mathcal D.
\end{equation}

For $u>0$, let $W_u$ be the unique minimizer
of $F_u^\cB$ on the positive definite cone.
By Lemma~\ref{lem:variational-derivative},
\begin{equation}\label{ub:eq-regularized}
  W_u^{-1}=\eta_\cB(W_u)+uI.
\end{equation}

We claim that $W_u\in\mathcal D$.
Indeed, minimize $F_u^\cB$ over the positive
definite matrices in $\mathcal D$.
A minimizer $V_u$ exists by coercivity.
Its gradient is
\[
  -V_u^{-1}+\eta_\cB(V_u)+uI,
\]
which belongs to $\mathcal D$ by
\eqref{ub:eq-D-invariant}.
Since $V_u$ is a critical point of the
restriction, this gradient must vanish.
Thus $V_u$ satisfies \eqref{ub:eq-regularized},
and uniqueness gives $V_u=W_u\in\mathcal D$.

It remains to pass to the limit $u\downarrow0$.
By admissibility, $\cB$ has a positive definite
DS normalizer $W_0$. By
Lemma~\ref{co:lem-capacity}\ref{co:cap-value},
it minimizes $F_0^\cB$.
Writing $L=F_0^\cB(W_0)$, we obtain
\[
  L+u\Tr W_u
  \le F_u^\cB(W_u)
  \le F_u^\cB(W_0)
  =L+u\Tr W_0.
\]
Therefore
\[
  \Tr W_u\le\Tr W_0=:M,
  \qquad W_u\preceq MI.
\]
Using \eqref{ub:eq-regularized} and positivity
of $\eta_\cB$, for $0<u\le1$ we also have
\[
  W_u^{-1}
  =\eta_\cB(W_u)+uI
  \preceq M\eta_\cB(I)+I.
\]
Thus the matrices $W_u$ are uniformly bounded
above and away from zero.

We may consequently choose $u_j\downarrow0$
such that $W_{u_j}\to\widehat W\succ0$.
Since $\mathcal D$ is closed,
$\widehat W\in\mathcal D$.
Passing to the limit in
\eqref{ub:eq-regularized} gives
$
  \eta_\cB(\widehat W)=\widehat W^{-1},
$
as required.
\end{proof}

From now on $\widehat W$ denotes a block-diagonal DS normalizer of $\cB$
and $\widehat W_a:=P_a\widehat WP_a\succ0$.  By
Lemma~\ref{co:lem-capacity}\ref{co:cap-value},
\begin{equation}\label{ub:eq-capacity}
  L=\min_{W\succ0}F_0^{\cB}(W)=F_0^{\cB}(\widehat W)
   =-\log\det\widehat W+\tfrac12\|\cB\|_{\widehat W}^2 .
\end{equation}

%------------------------------------------------
\subsubsection*{Trial points}
Let $y=(y_1,\dots,y_d)$ be symmetric, $y_{\bar a}=-y_a$, and $0<u<1$.
Put
\begin{equation}\label{ub:eq-trial}
\begin{aligned}
  D_u(y)&:=\sum_{a=1}^d u^{y_a/2}P_a,
  \\
  W_{\Theta,y}(u)&:=\Theta\,D_u(y)\,\widehat W\,D_u(y)\,\Theta^*
  \qquad(\Theta\in U_\cF).
  \end{aligned}
\end{equation}
Since $n_a=n_{\bar a}$ and $y_{\bar a}=-y_a$, we have $\det D_u(y)=1$;
also $\det\Theta=1$.  Conjugation by $D_u(y)$ multiplies the block
$(a,b)$ of a pencil by $u^{(y_a+y_b)/2}$; in particular it leaves
$\cB$ unchanged.

\begin{lemma}[Trial-energy estimate]\label{nf:lem-rate}
Let $\cA$ be a full Hermitian pencil, $\cF$ an admissible chain, and
$\Theta\in U_\cF$.  For every symmetric $y$ and $0<u<1$,
\begin{equation}\label{nf:eq-trial-identity}
 F_u^{\cA}\bigl(W_{\Theta,y}(u)\bigr)-L
 =\tfrac12\sum_{(a,b)\in\Sigma_\cF^+(\Theta)}
       c_{ab}(\Theta)\,u^{y_a+y_b}
   +\sum_{a=1}^{d}h_a(\Theta)\,u^{1+y_a},
\end{equation}
with
\begin{align*}
  c_{ab}(\Theta)&=\|\cC_\Theta^{\{a,b\}}\|_{\widehat W}^2>0,
  \\
  h_a(\Theta)&=\Tr\bigl(P_a\Theta^*\Theta P_a\,\widehat W_a\bigr)
            \ge\Tr\widehat W_a>0 .
\end{align*}
\end{lemma}
\begin{proof}
By the covariance \eqref{co:eq-covariance} applied to $\Theta D_u(y)$,
which has determinant one,
\[
  F_0^{\cA}\bigl(W_{\Theta,y}(u)\bigr)
  =F_0^{D_u(y)\,\cC_\Theta\,D_u(y)}(\widehat W).
\]
By \eqref{ub:eq-decomp} and the scaling rule,
\[
  D_u(y)\,\cC_\Theta\,D_u(y)
  =\cB+\sum_{(a,b)\in\Sigma_\cF^+(\Theta)}
      u^{(y_a+y_b)/2}\,\cC_\Theta^{\{a,b\}} .
\]
Because $\widehat W$ is block diagonal, tuples supported on distinct
unordered block positions are orthogonal for the form
$\langle\cC,\cD\rangle_{\widehat W}=\sum_i\Tr(\widehat WC_i\widehat WD_i)$:
indeed $\Tr(\widehat WC\widehat WD)=\sum_{a,b}
\Tr(\widehat W_aC_{ab}\widehat W_bD_{ba})$.  In particular $\cB$, which
is supported on the positions $\{a,\bar a\}$, is orthogonal to every
$\cC_\Theta^{\{a,b\}}$ with $a+b>d+1$.  Hence
\[
  \bigl\|D_u(y)\,\cC_\Theta\,D_u(y)\bigr\|_{\widehat W}^2
  =\|\cB\|_{\widehat W}^2
   +\sum_{(a,b)\in\Sigma_\cF^+(\Theta)}u^{y_a+y_b}
     \|\cC_\Theta^{\{a,b\}}\|_{\widehat W}^2 ,
\]
and by \eqref{ub:eq-capacity}
\[
  F_0^{\cA}\bigl(W_{\Theta,y}(u)\bigr)-L
  =\tfrac12\sum_{(a,b)\in\Sigma_\cF^+(\Theta)}
     \|\cC_\Theta^{\{a,b\}}\|_{\widehat W}^2\,u^{y_a+y_b}.
\]
The coefficients are positive since $\widehat W\succ0$ and
$\cC_\Theta^{\{a,b\}}\ne0$ on the support.  For the source term,
$D_u(y)\widehat WD_u(y)=\sum_au^{y_a}\widehat W_a$ is block diagonal, so
\[
  u\Tr W_{\Theta,y}(u)
  =u\Tr\bigl(\Theta^*\Theta\,D_u(y)\widehat WD_u(y)\bigr)
  =\sum_au^{1+y_a}\Tr\bigl(P_a\Theta^*\Theta P_a\,\widehat W_a\bigr).
\]
Writing $\Theta=I+N$ with $N$ strictly block upper triangular,
$P_a\Theta^*\Theta P_a=P_a+P_aN^*NP_a\succeq P_a$, which gives
$h_a(\Theta)\ge\Tr\widehat W_a>0$.  This proves
\eqref{nf:eq-trial-identity}.
\end{proof}

\begin{coro}[Trial bound]
\label{cor:trial-bound}
If $y$ is an optimizer of tropical program \eqref{ms:eq-lp} for
$\Sigma=\Sigma_\cF^+(\Theta)$,
\begin{equation}\label{nf:eq-trial-bound}
\begin{aligned}
 \cE(u)-L\ &\le\ C_{\Theta}\,u^{t^{*}(\Sigma_\cF^+(\Theta))}
 \qquad(0<u<1),
 \\
 \text{where }C_\Theta&=\tfrac12\sum_{(a,b)}c_{ab}(\Theta)+\sum_ah_a(\Theta).
 \end{aligned}
\end{equation}
\end{coro}

\begin{proof}
If $y$ is an optimizer of \eqref{ms:eq-lp} for $\Sigma_\cF^+(\Theta)$,
every exponent on the right of \eqref{nf:eq-trial-identity} is at least
$t^*(\Sigma_\cF^+(\Theta))$, and $0<u<1$ gives
$\cE(u)-L\le F_u^{\cA}(W_{\Theta,y}(u))-L\le C_\Theta
u^{t^*(\Sigma_\cF^+(\Theta))}$.
\end{proof}

\begin{propo}[Upper bound with a metric-independent exponent]
\label{nf:prop-upper}
Let $\cA$ be a full Hermitian pencil with Kraus space $\KK$.
Then there exists a constant $C>0$, independent of $u$, such that
\begin{equation}\label{nf:eq-upper}
  \cE(u)-L\le C\,u^{T_{\max}(\KK)}
  \qquad(0<u<1).
\end{equation}
Consequently,
$\gamma\le\gamma_{\mathrm{trop}}(\KK)$.
\end{propo}

\begin{proof}
Put $T=T_{\max}(\KK)$. Since the maxima defining $T$ are
attained, choose an admissible chain $\cF$ and
$\Theta\in U_\cF$ such that
\begin{equation*}
  t^*(\Sigma_\cF^+(\Theta))=T(\cF)=T,
\end{equation*}
and choose an optimizer of the corresponding tropical linear
program. The trial bound \eqref{nf:eq-trial-bound} gives
\begin{equation*}
  \cE(u)-L\le C_\Theta u^T
  \qquad(0<u<1).
\end{equation*}
Here the trial data are fixed, so $C_\Theta$ is independent of $u$.

Since $\cE$ is concave, $\cE(0+)=L$, and
$\cE'(u)=n\pi P(u)$, we obtain
\begin{equation*}
  n\pi P(u)
  =\cE'(u)
  \le\frac{\cE(u)-L}{u}
  \le C_\Theta u^{T-1}.
\end{equation*}
Taking logarithmic growth rates as $u\downarrow0$ yields
\begin{equation*}
  \gamma\le1-T=\gamma_{\mathrm{trop}}(\KK).
\end{equation*}
\end{proof}

%=====================================
\section{Local geometry near the closed orbit}%S5
\label{sec:local_geometry}
%============================================

The lower bound in Section~\ref{sec:lower_bound} requires us to
estimate how large a congruence $g$ must be to bring
$N(g\cdot\mathcal A)$ close to its infimum $\nu$.
Choose a minimal tuple $\mathcal B$ in the orbit closure and let
$H=\operatorname{Stab}_G(\mathcal B)$. We construct a slice at
$\mathcal B$ and find a vector $s_*$ in the slice such that
$\mathcal B+s_*$ lies in the orbit of $\mathcal A$. Since $H$
fixes $\mathcal B$, it acts on this representative by
\[
   h\cdot(\mathcal B+s_*)=\mathcal B+h\cdot s_*.
\]
Thus $h\cdot s_*$ is the displacement that remains after applying
$h$, and $\operatorname{Tr}(hh^*)$ measures the cost of that
transformation.

The estimates below control both quantities for congruences whose
norm excess $N(g\cdot\mathcal A)-\nu$ is small. They allow us to
prove in Proposition~\ref{prop:stabilizer-reduction} that
\[
   \inf_{g\in G}
   \bigl\{N(g\cdot\mathcal A)-\nu
          +u\operatorname{Tr}(gg^*)\bigr\}
   \asymp
   \inf_{h\in H}
   \bigl\{\|h\cdot s_*\|^2
          +u\operatorname{Tr}(hh^*)\bigr\},
   \qquad 0<u<1,
\]
with comparison constants independent of $u$. We begin by
showing that every tuple with sufficiently small norm excess lies
near the compact orbit $\operatorname{SU}(n)\cdot\mathcal B$.

%====================================
\subsection{Localization}%S5.1
\label{sec:localization}
%=====================================

 Recall that $G=\SL_n(\bC)$ acts on
$V=\Herm_n(\bC)^{r}$ by $g\cdot v=g v g^{*}$.  Let
\[
 \nu(\cA)=\inf_{g\in G}N(g\cdot\cA),\qquad
 \cB\in\overline{G\cdot\cA},\qquad N(\cB)=\nu(\cA).
\]
Such a tuple exists: $N$ is a positive definite quadratic form on
$V$, so it attains its infimum on the closed set
$\overline{G\cdot\cA}$, and this infimum equals $\nu(\cA)$ by
continuity. Since $\overline{G\cdot\cA}$ is $G$-invariant,
$N(g\cdot\cB)\ge\nu(\cA)=N(\cB)$ for every $g\in G$. Thus $\cB$ is a
minimal vector in the sense of Appendix~\ref{app:rs}.

\begin{lemma}[Localization]\label{lem:loc}
Let $K=\SU(n)$.  For every neighborhood $U$ of $K\cdot\cB$ in $V$ there is $\delta>0$
such that $v \in G\cdot\cA$, $N(v)\le\nu+\delta$ imply $v\in U$.
\end{lemma}

\begin{proof}
The sets $\overline{G\cdot\cA}\cap\{N\le\nu+\delta\}$ are compact,
decreasing in $\delta$, with intersection $\overline{G\cdot\cA}\cap\{N=\nu\}$.
A point of the closure with $N=\nu$ is a minimal vector of its own
orbit, hence lies in a closed orbit (Theorem \ref{app:rs-minimal}), hence in $G\cdot\cB$ (unique closed orbit in the
closure by Theorem \ref{app:rs-degeneration}), and the minimal vectors of $G\cdot\cB$ form the single
$K$-orbit $K\cdot\cB$ (Theorem~\ref{app:rs-minimal}). So the intersection is $K\cdot\cB$, and by
compactness the sets are eventually inside $U$.
\end{proof}

\subsection{The real-analytic slice}
\label{sec:slice}

We want coordinates near the closed orbit of a minimal tuple
$\mathcal B$. The purpose is to separate movement along the orbit
from movement transverse to it. The slice theorem turns this
infinitesimal distinction into an actual local description of the
group action.

\subsubsection*{Orbit directions and transverse directions}

Three objects describe the geometry at $\mathcal B$.
The stabilizer $H$ consists of the transformations that fix
$\mathcal B$. The tangent space $\Tang$ consists of the infinitesimal
changes produced by congruence. We choose its orthogonal complement
$\calS$ as the space of transverse directions:
\begin{equation}\label{sl:eq-HTS}
\begin{aligned}
   H&=\operatorname{Stab}_G(\mathcal B),\\
   \Tang&=T_{\mathcal B}(G\cdot\mathcal B)
      =\bigl\{(YB_i+B_iY^*)_{i=1}^r:
                  Y\in\mathfrak{sl}_n(\mathbb C)\bigr\},\\
   \calS&=\Tang^\perp.
\end{aligned}
\end{equation}
Thus $V=\Tang\oplus \calS$. The orthogonal choice will also simplify the
quadratic estimate later.

To use $\calS$ as a slice direction, we must check that $H$ preserves it.
Every $h\in H$ fixes $\mathcal B$ and maps its orbit to itself, so its
differential preserves $\Tang$. Minimality gives $H^*=H$ by the
stabilizer theorem for minimal vectors, Proposition~\ref{app:rs-stabilizer}.
On the other hand, cyclicity of the trace gives
\begin{equation*}
   \langle h\cdot v,w\rangle=\langle v,h^*\cdot w\rangle.
\end{equation*}
For $s\in \calS$ and $t\in \Tang$, it follows that
\[
   \langle h\cdot s,t\rangle
   =\langle s,h^*\cdot t\rangle=0,
\]
because $h^*\cdot t\in \Tang$. Hence $\calS$ is $H$-invariant.

The algebraic slice theorem requires one further check: the
complexification $\calS_{\mathbb C}$ of $\calS$ must be invariant under the full algebraic
stabilizer of $\mathcal B$. We verify this in
Appendix~\ref{app:orthogonal-complement}.
The conclusion is that the theorem permits precisely the orthogonal
complement chosen in \eqref{sl:eq-HTS}.

\subsubsection*{What the slice coordinates mean}

The desired representation of a tuple is
\[
   A=g\cdot(\mathcal B+s),\qquad g\in G,\quad s\in \calS.
\]
Here $s$ specifies a point in the affine transverse space
$\mathcal B+\calS$, and $g$ moves that point along its $G$-orbit.
These coordinates have an unavoidable ambiguity: for $h\in H$,
\[
   g\cdot(\mathcal B+s)
   =gh^{-1}\cdot(\mathcal B+h\cdot s).
\]
We therefore identify
\[
   (g,s)\sim(gh^{-1},h\cdot s),\qquad h\in H.
\]
For an $H$-invariant set $\calS_0\subseteq \calS$, the resulting space of
equivalence classes is denoted by $G\times_H \calS_0$.
The slice theorem says that, on a suitable open neighborhood
$\calS_0$ of $0$, this is the only ambiguity.

We also choose the neighborhood of the orbit to be
\emph{saturated}. To explain this condition, recall that the closure
of each $G$-orbit contains a unique closed orbit
(Theorem~\ref{app:rs-degeneration}).
Let
\[
   q_G:V\longrightarrow V/\!/_{\mathrm{top}}G
\]
assign this closed orbit to each tuple. A set $U$ is saturated if
\[
   U=q_G^{-1}(q_G(U)).
\]
In words, if $U$ contains one tuple, it contains every tuple whose
orbit closure has the same closed orbit. This is the real
topological quotient of Definition~\ref{app:def-real-quotient}.

\begin{lemma}[Real-analytic slice]
\label{lem:luna}
There is an $H$-invariant open neighborhood $\calS_0$ of $0$ in
$\calS=\Tang^\perp$ with the following properties.
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=*]
\item\label{S1}
\emph{Coordinates near the orbit.}
The map
\[
   \alpha:G\times_H \calS_0\longrightarrow V,\qquad
   [g,s]\longmapsto g\cdot(\mathcal B+s),
\]
is a $G$-equivariant real-analytic diffeomorphism onto the open
$G$-saturated neighborhood
\[
   \mathcal U_{\mathrm{sat}}=G\cdot(\mathcal B+\calS_0)
\]
of $G\cdot\mathcal B$.

\item\label{S2}
\emph{Group elements relating slice points.}
If $s,s'\in \calS_0$ and $g\in G$ satisfy
\[
   g\cdot(\mathcal B+s)=\mathcal B+s',
\]
then $g\in H$ and $s'=g\cdot s$.
In particular,
$\operatorname{Stab}_G(\mathcal B+s)=\operatorname{Stab}_H(s)$
for every $s\in\calS_0$, and two points $\mathcal B+s$ and
$\mathcal B+s'$ of the slice lie in the same $G$-orbit if and only
if $s'\in H\cdot s$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Obtaining the slice.}
Minimality of $\mathcal B$ implies that $G\cdot\mathcal B$ is
closed (Theorem~\ref{app:rs-minimal}).
Its algebraic orbit is therefore Zariski-closed
(Proposition~\ref{app:bremigan-real-orbits}).
By Lemma~\ref{lem:perp-complement} below, the chosen $\calS$ is the real
part of an invariant algebraic complement to the orbit tangent
space. The prescribed-complement clause of
Theorem~\ref{app:bremigan-linear-slice}
therefore provides an algebraic slice in $\mathcal B+\calS_{\mathbb C}$,
defined over $\mathbb R$.
Its real locus $W$ is $H$-invariant and open in $\mathcal B+\calS$,
and contains $\mathcal B$.

The real-point slice theorem,
Theorem~\ref{app:bremigan-analytic-slice},
then gives a $G$-invariant open neighborhood
$\Omega\subseteq G\times_H W$ of $[e,\mathcal B]$ on which the
natural action map is a real-analytic diffeomorphism onto an open
$G$-saturated neighborhood $\mathcal U_{\mathrm{sat}}$ of
$\mathcal B$.

\emph{Writing the slice as transverse coordinates.}
Define
\[
   \calS_0=\{s\in \calS:\mathcal B+s\in W
          \text{ and }[e,\mathcal B+s]\in\Omega\}.
\]
This set is open in $\calS$: $W$ is open in $\mathcal B+\calS$, and the
condition involving $\Omega$ is open by continuity.
It contains $0$.
It is $H$-invariant because $W$ is $H$-invariant,
$H$ fixes $\mathcal B$, and $\Omega$ is $G$-invariant.
The latter invariance also shows that
\[
   [g,\mathcal B+s]\in\Omega
   \quad\Longleftrightarrow\quad
   [e,\mathcal B+s]\in\Omega.
\]
Consequently
\[
   \Omega=G\times_H(\mathcal B+\calS_0)
          \simeq G\times_H \calS_0,
\]
and the restricted action map is exactly $\alpha$.
This proves \ref{S1}.

\emph{Group elements relating slice points.}
If $s,s'\in \calS_0$, injectivity of $\alpha$ gives
\[
\begin{aligned}
   g\cdot(\mathcal B+s)=\mathcal B+s'
   &\quad\Longleftrightarrow\quad [g,s]=[e,s']\\
   &\quad\Longleftrightarrow\quad
       g\in H\ \text{and}\ s'=g\cdot s.
\end{aligned}
\]
This is \ref{S2}. Its two consequences follow by taking $s'=s$ and
by letting $g$ vary, respectively.
\end{proof}

From now on, $\calS$ denotes this orthogonal complement.
The later coordinate argument uses only that $\calS$ is a fixed
$H$-invariant direct complement of $\Tang$.
The stronger relation $\calS\perp \Tang$ will be used in the Morse--Bott
estimate to eliminate the mixed quadratic term.

%=================================================
\subsection{The null cone of the slice}%S5.3
\label{sec:null_cone}
%=================================================

We use the previously established inclusion
$\mathcal B\in\overline{G\cdot\mathcal A}$.
Since $\mathcal U_{\mathrm{sat}}$ is an open neighborhood of
$\mathcal B$, it meets $G\cdot\mathcal A$; by $G$-invariance,
$\mathcal A\in\mathcal U_{\mathrm{sat}}$.
By \ref{S1}, we may therefore fix $g_*\in G$ and $s_*\in \calS_0$ such that
\begin{equation}
\label{eq:base}
   \mathcal A=g_*\cdot(\mathcal B+s_*).
\end{equation}
Property \ref{S2} and the $H$-invariance of $\calS_0$ give
\begin{equation*}
   G\cdot\mathcal A\cap(\mathcal B+\calS_0)
   =\mathcal B+H\cdot s_*.
\end{equation*}

\begin{defi}[Null cone]\label{def:null-cone}
Define the \emph{ambient null cone} by
\[
   \mathcal N_H(V)
   :=\{v\in V:0\in\overline{H\cdot v}\},
\]
where the closure is taken in the Euclidean topology, and the \emph{null cone} by
\[
\mathcal N:=\{s\in \calS:\ 0\in\overline{H\cdot s}\}.
\]
\end{defi}

The set $\mathcal N$ is $H$-invariant and invariant under multiplication by
positive scalars. It is contained in $\calS_0$: if $s\in\mathcal N$, some
point of $H\cdot s$ lies in the open neighborhood $\calS_0$ of $0$, and
$\calS_0$ is $H$-invariant.

%=============================================
\subsubsection*{The slice point is in the null cone}
%============================================

\begin{lemma}\label{lem:sstar}
$H\cdot s_*\subseteq\mathcal N$.
\end{lemma}

\begin{proof}
Since $\mathcal N$ is $H$-invariant, it suffices to show
$s_*\in\mathcal N$.

\emph{Step 1: $\mathcal B$ is a limit of the $G$-orbit of
$\mathcal B+s_*$.} We have $G\cdot(\mathcal B+s_*)=G\cdot\mathcal A$
by \eqref{eq:base}, and $\mathcal B\in\overline{G\cdot\mathcal A}$. So there are
$g_n\in G$ with $g_n\cdot(\mathcal B+s_*)\to\mathcal B$.

\emph{Step 2: transfer to the slice model.} For large $n$ these points
lie in the open set $\mathcal U_{\mathrm{sat}}$, where the slice map
of \ref{S1} is a homeomorphism. It sends $[g_n,s_*]$ to
$g_n\cdot(\mathcal B+s_*)$ and $[e,0]$ to $\mathcal B$, so
$[g_n,s_*]\to[e,0]$ in $G\times_H\calS_0$.

\emph{Step 3: lift the convergence.} A point of $G\times_H\calS_0$ is a pair
$(g,s)$ up to $(g,s)\sim(gh^{-1},h\cdot s)$, $h\in H$; this is the
ambiguity in writing $g\cdot(\mathcal B+s)$, since $H$ fixes $\mathcal B$.
The pairs $(g_n,s_*)$ themselves need not converge,
but other representatives of the same classes do.

Indeed, the quotient
map $\pi$ of a group action is open, so for each neighborhood $U$ of
$(e,0)$ the set $\pi(U)$ is a neighborhood of $[e,0]$; for large $n$
some representative $(g_nh_n^{-1},h_n\cdot s_*)$ of $[g_n,s_*]$ lies in
$U$. Choosing $U$ along a decreasing basis gives $h_n\in H$ with
$g_nh_n^{-1}\to e$ and $h_n\cdot s_*\to0$; the latter says
$0\in\overline{H\cdot s_*}$. (The former says that the degenerating
elements $g_n$ lie, up to a small correction, in the stabilizer $H$.)
\end{proof}

%--------------------------------------------------------------
\begin{lemma}[Orthogonality of the ambient null cone]
\label{lem:null-orthogonality}
Let $V=\operatorname{Herm}_n(\mathbb C)^r$, equipped with its
real Hilbert--Schmidt inner product, and let
$G=\operatorname{SL}_n(\mathbb C)$ act on $V$ by congruence.
Suppose that $\mathcal B\in V$ is minimal, and put
\[
   H=\operatorname{Stab}_G(\mathcal B),
   \qquad
   V^H=\{f\in V:h\cdot f=f\text{ for every }h\in H\}.
\]
Then
\begin{equation}\label{eq:null-orthogonality}
   \mathcal N_H(V)\subseteq(V^H)^\perp.
\end{equation}
In particular, for every $v\in\mathcal N_H(V)$ and $h\in H$,
\begin{equation}\label{eq:null-excess}
   \langle\mathcal B,h\cdot v\rangle=0,
   \qquad
   N(\mathcal B+h\cdot v)-N(\mathcal B)
   =\|h\cdot v\|^2,
\end{equation}
where $N(x)=\|x\|^2$.
\end{lemma}

\begin{proof}
By Proposition~\ref{app:rs-stabilizer}, minimality of
$\mathcal B$ implies $H^*=H$.
Let $v\in\mathcal N_H(V)$ and choose $h_m\in H$ such that
$h_m\cdot v\to0$.
For every $f\in V^H$, the adjoint identity
\eqref{co:eq-adjoint} gives
\[
   \langle f,h_m\cdot v\rangle
   =\langle h_m^*\cdot f,v\rangle
   =\langle f,v\rangle,
\]
because $h_m^*\in H$.
The left-hand side tends to zero, so
$\langle f,v\rangle=0$. This proves
\eqref{eq:null-orthogonality}.

Since $\mathcal B\in V^H$ and $\mathcal N_H(V)$ is
$H$-invariant, we obtain
$\langle\mathcal B,h\cdot v\rangle=0$ for every $h\in H$.
Expanding the squared norm proves the second identity in
\eqref{eq:null-excess}.
\end{proof}

\providecolor{mbH}{RGB}{136,135,128}     % stabilizer pieces (killed by Lambda_B)
\providecolor{mbK}{RGB}{29,158,117}      % compact directions
\providecolor{mbP}{RGB}{83,74,183}       % Hermitian directions
\providecolor{mbS}{RGB}{216,90,48}       % slice
\providecolor{mbOrbit}{RGB}{225,245,238} % orbit surface fill

%=====================================

%===========================================================================
\subsection{Coordinates and quadratic growth near the compact orbit}
%=============================================================================
We keep the minimal vector $\cB$, $\nu=N(\cB)$,
$H=\operatorname{Stab}_G(\cB)$, $\Tang$ and $\calS=\Tang^\perp$ from
Section~\ref{sec:slice}, and put $K=\SU(n)$, $\fh=\operatorname{Lie}(H)$.

On the real Lie algebra $\fg=\mathfrak{sl}_n(\mathbb C)$, use the
real inner product $\langle Y,Z\rangle=\operatorname{Re}\Tr(YZ^*)$,
with norm $|Y|^2=\Tr(YY^*)$. Orthogonal complements in $\fg$ are
taken with respect to it. Set
\[
   \fk=\mathfrak{su}(n),\qquad
   \fp=\{X=X^*:\Tr X=0\},\qquad
   \fk_0=\fk\cap\fh^\perp,\qquad
   \fp_\perp=\fp\cap\fh^\perp.
\]
Thus $|\cdot|$ measures a matrix in the Lie algebra, whereas
$\|\cdot\|$ measures a tuple in $V$.

The infinitesimal action and the two tangent spaces are
\[
   \Lambda_{\cB}(Y)=(YB_i+B_iY^*)_i,\qquad
   \Tang=\Lambda_{\cB}(\fg),\qquad
   T_{\cB}(K\cdot\cB)=\Lambda_{\cB}(\fk_0).
\]
Minimality gives $H^*=H$
(Proposition~\ref{app:rs-stabilizer}).
Consequently $\fh$ is stable under $Y\mapsto Y^*$, and therefore
under the Cartan decomposition $\fg=\fk\oplus\fp$.
The summands $\fk$ and $\fp$ are orthogonal, because $\Tr(YX)$ is
purely imaginary for $Y\in\fk$ and $X\in\fp$, and the inner product
is invariant under $Y\mapsto Y^*$. Hence $\fh^\perp$ is also stable
under the Cartan decomposition, and
$\fh^\perp=\fk_0\oplus\fp_\perp$.
Since $\ker\Lambda_{\cB}=\fh$, the map
$\Lambda_{\cB}:\fk_0\oplus\fp_\perp\to \Tang$ is an isomorphism.

The compact orbit $K\cdot\cB$ consists of points with the same norm
as $\cB$. We now measure how the norm increases when we move away
from that orbit. There are two kinds of displacement to control:
noncompact congruence directions, represented by
$X\in\fp_\perp$, and transverse slice directions, represented by
$s\in \calS$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, font=\small]
%------------------------------------------------------------------
%------------------------------------------------------------------
\begin{scope}
  \node[anchor=west] at (-0.3,3.55) {(a)};
  \node[mbH]   at (1.3,2.95) {$\fh=\ker\Lambda_{\cB}$};
  \node        at (3.6,2.95) {$\fh^{\perp}\cong \Tang$};
  \node[anchor=east] at (0.15,2.2) {$\fk$};
  \node[anchor=east] at (0.15,1.2) {$\fp$};
  \node[draw=mbH, fill=mbH!12, rounded corners=3pt, minimum width=1.9cm, minimum height=0.7cm] (kH) at (1.3,2.2) {$\fk_H$};
  \node[draw=mbH, fill=mbH!12, rounded corners=3pt, minimum width=1.9cm, minimum height=0.7cm] (pH) at (1.3,1.2) {$\fp_H$};
  \node[draw=mbK, fill=mbK!12, rounded corners=3pt, minimum width=1.9cm, minimum height=0.7cm] (k0) at (3.6,2.2) {$\fk_0$};
  \node[draw=mbP, fill=mbP!12, rounded corners=3pt, minimum width=1.9cm, minimum height=0.7cm] (pp) at (3.6,1.2) {$\fp_\perp$};
  \draw[->, mbH, dashed] (pH.south) -- (1.3,-0.15) node[below] {$0$};
  \draw[->, mbK] (k0.south) -- (3.6,0.05);
  \draw[->, mbP] (pp.south) -- (3.6,0.05);
  \node[anchor=west] at (3.85,0.55) {$\Lambda_{\cB}$};
  \node[draw=mbK, fill=mbK!12, rounded corners=3pt, minimum width=1.45cm, minimum height=0.65cm] (TK) at (2.7,-0.45) {$\fk_0\!\cdot\!\cB$};
  \node[draw=mbP, fill=mbP!12, rounded corners=3pt, minimum width=1.45cm, minimum height=0.65cm] (TP) at (4.5,-0.45) {$\fp_\perp\!\cdot\!\cB$};
  \node[draw=mbS, fill=mbS!12, rounded corners=3pt, minimum width=1.0cm, minimum height=0.65cm] (SS) at (6.0,-0.45) {$\calS$};
  \node at (3.6,-0.45) {$\perp$};
  \node at (5.25,-0.45) {$\oplus$};
  \draw[decorate, decoration={brace, mirror, amplitude=4pt}] (1.95,-0.95) -- (5.25,-0.95) node[midway, below=4pt] {$\Tang=T_{\cB}(G\cdot\cB)$};
  \draw[decorate, decoration={brace, mirror, amplitude=4pt}] (1.95,-1.65) -- (6.55,-1.65) node[midway, below=4pt] {$V$};
  \node[mbK, anchor=west] at (1.5,-2.5) {\scriptsize $\fk_0\cdot\cB=T_{\cB}(K\cdot\cB)$};
\end{scope}
%------------------------------------------------------------------
%------------------------------------------------------------------
\begin{scope}[xshift=7.4cm, yshift=-1.2cm, scale=0.85]
  \node[anchor=west] at (-0.3,4.95) {(b)};
  \fill[mbOrbit] (0,0.6) .. controls (1.2,0.1) and (3.3,0.2) .. (4.8,0.9)
       -- (5.4,3.4) .. controls (3.6,2.8) and (1.5,2.9) .. (0.4,3.5) -- cycle;
  \draw[mbK!60!black, thin] (0,0.6) .. controls (1.2,0.1) and (3.3,0.2) .. (4.8,0.9)
       -- (5.4,3.4) .. controls (3.6,2.8) and (1.5,2.9) .. (0.4,3.5) -- cycle;
  \node[mbK!60!black, anchor=south west] at (3.7,0.8) {$G\cdot\cB$};
  \draw[mbK, thick] (0.6,2.4) .. controls (1.6,1.5) and (2.6,1.4) .. (3.8,1.9);
  \node[mbK, anchor=north] at (3.5,1.78) {$K\cdot\cB$};
  \fill (1.9,1.62) circle (2pt);
  \node[anchor=north east] at (1.95,1.55) {$\cB$};
  \draw[mbP, thick, ->] (1.9,1.62) -- (2.75,2.5);
  \fill[mbP] (2.75,2.5) circle (1.6pt);
  \node[mbP, anchor=west] at (2.8,2.45) {$e^{X}\!\cdot\cB$};
  \draw[mbS, thick] (1.9,1.62) -- (1.1,3.9);
  \draw[mbS, thin, dashed] (1.9,1.62) -- (2.3,0.9);
  \node[mbS, anchor=south] at (1.05,3.95) {$\cB+\calS$};
  \fill[mbS] (1.56,2.58) circle (1.6pt);
  \node[mbS, anchor=east] at (1.42,2.62) {$\cB+s$};
  \draw[mbP, thick, ->] (1.56,2.58) -- (2.4,3.45);
  \fill (2.4,3.45) circle (2pt);
  \node[anchor=south west] at (2.3,3.45) {$e^{X}\!\cdot(\cB+s)$};
  \draw[mbK, thick, ->] (1.9,1.62) .. controls (1.4,1.75) .. (1.0,2.05);
  \node[mbK, anchor=north east] at (1.05,2.05) {$k$};
\end{scope}
\end{tikzpicture}
\caption{The setting of the Morse--Bott estimate.
(a)~The Lie algebra $\fg=\mathfrak{sl}_n(\bC)$ as an orthogonal sum of
four pieces. The stabilizer column is the kernel
of $\Lambda_{\cB}\colon Y\mapsto Y\cdot\cB$; the transverse column is
mapped isomorphically onto $\Tang=T_{\cB}(G\cdot\cB)$, whose two summands are
orthogonal in $V$ by balance. The slice $\calS$ is a linear orthogonal
complement of $\Tang$.
(b)~The three coordinates of $\Xi(k,X,s)=k\cdot e^{X}\cdot(\cB+s)$:
$s$ leaves the $G$-orbit along the slice, $e^{X}$ moves inside the orbit
transversally to the compact orbit $K\cdot\cB$, and $k$ moves along
$K\cdot\cB$, where $N$ is constant.}
\label{mb:fig-setup}
\end{figure}

We write a nearby point in the form
\[
   \Xi(k,X,s)=k\cdot\bigl(e^X\cdot(\cB+s)\bigr).
\]
Reading this expression from the inside out, $s$ first chooses a
point in the transverse slice, $e^X$ applies a noncompact
congruence, and $k$ makes a unitary change of coordinates.
The last operation preserves the norm.
The coordinate lemma says that every point near $K\cdot\cB$ has
this form with $X$ and $s$ small.

\begin{lemma}[Coordinates near $K\cdot\cB$]
\label{lem:coord}
There is $\delta_0>0$ such that, for every $0<\delta\le\delta_0$,
there is an open neighborhood $\cU_\delta$ of $K\cdot\cB$ in $V$
every point of which has a representation
\[
   \Xi(k,X,s)=k\cdot\bigl(e^X\cdot(\cB+s)\bigr),
   \qquad
   k\in K,\quad X\in\fp_\perp,\quad s\in \calS,
   \quad |X|,\|s\|<\delta.
\]
\end{lemma}

The local construction is an application of the inverse function
theorem. At $\cB$, the map
\[
   (\kappa,X,s)\longmapsto
      e^\kappa\cdot\bigl(e^X\cdot(\cB+s)\bigr),
   \qquad
   (\kappa,X,s)\in\fk_0\oplus\fp_\perp\oplus \calS,
\]
has differential
\[
   (\kappa,X,s)\longmapsto
      \Lambda_{\cB}(\kappa)+\Lambda_{\cB}(X)+s.
\]
The first two terms span the orbit tangent space $\Tang$, with the
stabilizer directions removed; the last term lies in its fixed
complement $\calS$. Thus the differential is an isomorphism.
Appendix~\ref{sec:proof_lemma_coord} gives the full argument.

\subsubsection*{Why the norm grows quadratically}

We now restrict the transverse coordinate to the slice null cone
$\mathcal N$. This condition eliminates the linear change in norm
in the $s$-direction. Minimality eliminates the linear change in
the $X$-direction. Finally, $\calS=\Tang^\perp$ eliminates the mixed
quadratic term. The terms that remain form a positive quadratic
expression.

\begin{lemma}[Quadratic growth on the slice null cone]
\label{lem:MB}
There exist $\delta>0$ and $c_2>0$ such that, for every
$k\in K$, $X\in\fp_\perp$, and $s\in\mathcal N$ with
$|X|,\|s\|<\delta$,
\begin{equation}\label{eq:MB}
   N\bigl(k\cdot e^X\cdot(\cB+s)\bigr)-\nu
   \ge c_2\bigl(|X|^2+\|s\|^2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Since $K$ preserves $N$, we may take $k=e$.
For Hermitian $X$, put
\[
   L_Xv=(Xv_i+v_iX)_i.
\]
This operator is self-adjoint,
$e^X\cdot v=e^{L_X}v$, and
$L_X\cB=\Lambda_{\cB}(X)\in \Tang$.
Also $\|L_X\|_{\mathrm{op}}\le2|X|$.

\emph{The quadratic term.}
Fix $X$ and $s$, and turn on both displacements along the path
\[
   f(t)=N\bigl(e^{tX}\cdot(\cB+t s)\bigr),
   \qquad 0\le t\le1.
\]
Thus $f(0)=\nu$, while $f(1)$ is the quantity we want to estimate.
Self-adjointness gives
\[
   f(t)=\langle\cB+t s,e^{2tL_X}(\cB+t s)\rangle.
\]
Differentiating at $t=0$, we obtain
\begin{align*}
   f'(0)
   &=2\langle\cB,s\rangle
        +2\langle\cB,L_X\cB\rangle,\\
   \frac12 f''(0)
   &=\|s\|^2+4\langle L_X\cB,s\rangle
        +2\|L_X\cB\|^2.
\end{align*}
Each possible obstruction has a separate reason to vanish:
\begin{itemize}[leftmargin=*]
\item The null-cone condition gives
      $\langle\cB,s\rangle=0$ by
      Lemma~\ref{lem:null-orthogonality}.
\item Minimality implies that
      $t\mapsto N(e^{tX}\cdot\cB)$ has a minimum at $0$,
      so $\langle\cB,L_X\cB\rangle=0$.
\item Since $L_X\cB\in \Tang$ and $s\in \calS=\Tang^\perp$,
      we have $\langle L_X\cB,s\rangle=0$.
\end{itemize}
Therefore $f'(0)=0$, and the quadratic term is
$\|s\|^2+2\|L_X\cB\|^2$.

For $|X|,\|s\|\le1$, the bound on $\|L_X\|_{\mathrm{op}}$ gives
\[
   \sup_{0\le t\le1}|f'''(t)|
       \le C_{\cB}(|X|+\|s\|)^3.
\]
The constant is uniform in $X$ and $s$; the short verification is
in Appendix~\ref{sec:mb-remainder}.
Taylor's theorem consequently gives
\begin{equation}\label{eq:MB-taylor}
\begin{gathered}
   N\bigl(e^X\cdot(\cB+s)\bigr)-\nu
   =\|s\|^2+2\|L_X\cB\|^2+\operatorname{Rem}(X,s),\\
   |\operatorname{Rem}(X,s)|\le C(|X|+\|s\|)^3,
\end{gathered}
\end{equation}
where we may take $C\ge1$.

\emph{Why this quadratic term controls both displacements.}
The directions in $\fp_\perp$ were chosen to exclude the
stabilizer. Hence $L_X\cB=0$ for $X\in\fp_\perp$ implies $X=0$.
An injective linear map on a finite-dimensional space is bounded
below, so there is $m>0$ such that
\[
   \|L_X\cB\|\ge m|X|,\qquad X\in\fp_\perp.
\]
If $\fp_\perp=\{0\}$, this inequality is vacuous and we may take
$m=1$. Thus, with $c_0=\min\{1,2m^2\}$,
\[
   \|s\|^2+2\|L_X\cB\|^2
       \ge c_0(|X|^2+\|s\|^2).
\]

\emph{Why the remainder cannot cancel this growth.}
Put $\rho=|X|+\|s\|$.
For $|X|,\|s\|<\delta$, we have
$\rho<2\delta$ and $\rho^2\le2(|X|^2+\|s\|^2)$.
Therefore
\[
   |\operatorname{Rem}(X,s)|
   \le C\rho^3
   \le4C\delta(|X|^2+\|s\|^2).
\]
Choose $\delta\le\min\{1,c_0/(8C)\}$.
The error is then at most half of the positive quadratic lower
bound, and \eqref{eq:MB} follows with $c_2=c_0/2$.
\end{proof}

\begin{remark}[The role of the null cone]
\label{rem:null-cone-role}
The estimate concerns transverse directions in $\mathcal N$.
For an arbitrary $s\in \calS$, the term $2\langle\cB,s\rangle$ need
not vanish. For example, minimality gives $\cB\perp \Tang$, so
$-\varepsilon\cB\in \calS$; if $\cB\ne0$ and $0<\varepsilon<1$, then
\[
   N(\cB-\varepsilon\cB)-\nu
      =(-2\varepsilon+\varepsilon^2)\nu<0.
\]
Such a nonzero vector is not in $\mathcal N$, because $H$ fixes it.
The null-cone condition is therefore essential to the quadratic
growth statement.
\end{remark}

%=====================================
\section{The stabilizer and the lower bound}%S6
\label{sec:lower_bound}
%==============================================
Throughout this section $\cB\in V$ is a minimal vector, $\nu=N(\cB)$, $H=\operatorname{Stab}_G(\cB)$, and  $g_*\in G$ and $s_*\in \calS_0$ are chosen in such a way that $\cA=g_*\cdot(\mathcal B+s_*)$ as in \eqref{eq:base}. Write
$R(g)=\operatorname{Tr}(gg^*)$.

%=============================
\subsection{	Reduction to the stabilizer energy}%S6.1
\label{sec:unf_tl}
%=======================================================
\begin{defi}
For the fixed slice vector $s_*$, define the
\emph{regularized stabilizer energy}
\begin{equation}\label{eq:EH}
   E_H(u)
   :=\inf_{h\in H}
      \left\{
         \|h\cdot s_*\|^2
         +u R(h)
      \right\},
   \qquad u>0.
\end{equation}
We refer to $E_H$ simply as the \emph{stabilizer energy}.
Its dependence on $s_*$ and the fixed inner products
is suppressed in the notation.
\end{defi}

The two terms in \eqref{eq:EH} measure the remaining size
of the slice vector and the cost of the transformation used
to contract it. We first show that this optimization problem
captures the regularized orbit-norm excess. We then determine
its rate as $u\downarrow0$ by a finite family of linear programs.

Near the compact minimum orbit $K\cdot\cB$, a transformation
can be written as a product of a compact factor, a uniformly
bounded transverse factor, and a stabilizer factor.
Only the last factor can carry an unbounded cost.

\begin{lemma}[Comparison of costs]\label{lem:cost}
Let $\delta>0$ and $g\in G$, and suppose that
\begin{equation*}
   g\cdot\cA
   =ke^X\cdot(\cB+s),
   \qquad
   k\in K,\quad X\in\fp_\perp,\quad |X|<\delta,
   \quad s\in \calS_0.
\end{equation*}
Then there exists $h\in H$ such that
\begin{equation}\label{eq:cost-factorization}
   s=h\cdot s_*,
   \qquad
   g=ke^Xhg_*^{-1}.
\end{equation}
Moreover,
\begin{equation}\label{eq:cost}
   c_5R(h)\le R(g)\le C_5R(h),
\end{equation}
where $c_5,C_5>0$ depend only on $\delta$ and $g_*$.
\end{lemma}

\begin{proof}
Set $h=(ke^X)^{-1}gg_*\in G$. Then
$
   h\cdot(\cB+s_*)=\cB+s.
$
Both slice coordinates belong to $\calS_0$, so property~\ref{S2}
of Lemma~\ref{lem:luna} gives $h\in H$ and
$s=h\cdot s_*$. This proves \eqref{eq:cost-factorization}.

Since $k$ is unitary and
$\|e^{\pm X}\|_{\mathrm{op}}\le e^\delta$, the factorization
and its inverse give
\begin{align*}
   R(g)^{1/2}
   &\le e^\delta\|g_*^{-1}\|_{\mathrm{op}}R(h)^{1/2},\\
   R(h)^{1/2}
   &\le e^\delta\|g_*\|_{\mathrm{op}}R(g)^{1/2}.
\end{align*}
Squaring proves \eqref{eq:cost}.
\end{proof}

We can now combine the cost comparison with the preceding
geometric estimates.

%===============================================
\begin{propo}[Reduction to the stabilizer energy]
\label{prop:stabilizer-reduction}
There exist constants $c,C>0$, depending only on the fixed
data, such that
\begin{equation}\label{eq:stabilizer-reduction}
\begin{aligned}
   cE_H(u)
   &\le
   \inf_{g\in G}
      \left\{
         N(g\cdot\cA)-\nu+uR(g)
      \right\}\\
   &\le CE_H(u),
   \qquad 0<u<1.
\end{aligned}
\end{equation}
\end{propo}

\begin{proof}
Put $\Delta(g)=N(g\cdot\cA)-\nu$.

\emph{Lower bound.}
First fix $\delta>0$ so small that Lemma~\ref{lem:coord} and
Lemma~\ref{lem:MB} hold with this $\delta$ and that every
$s\in\calS$ with $\|s\|<\delta$ belongs to $\calS_0$. The last
condition can be met because $\calS_0$ is an open neighborhood of
$0$ in $\calS$ (Lemma~\ref{lem:luna}). Then let
$\mathcal U=\cU_\delta$ be the neighborhood of $K\cdot\cB$ given by
Lemma~\ref{lem:coord}, and let $c_5$ be the constant of
Lemma~\ref{lem:cost} for this $\delta$.

If $g\cdot\cA\in\mathcal U$, then Lemma~\ref{lem:coord} gives
$g\cdot\cA=ke^X\cdot(\cB+s)$ with $k\in K$, $X\in\fp_\perp$,
$s\in\calS$, and $|X|,\|s\|<\delta$, so that $s\in\calS_0$.
By Lemma~\ref{lem:cost},
$g=ke^Xhg_*^{-1}$ with $h\in H$ and
$s=h\cdot s_*\in\mathcal N$, where membership in
$\mathcal N$ follows from Lemma~\ref{lem:sstar}.
Consequently, by \eqref{eq:MB} and \eqref{eq:cost},
\begin{align*}
   \Delta(g)+uR(g)
   &\ge c_2\|h\cdot s_*\|^2+c_5uR(h)\\
   &\ge \min\{c_2,c_5\}E_H(u).
\end{align*}

By Lemma~\ref{lem:loc}, there is $\varepsilon>0$ such
that $\Delta(g)\ge\varepsilon$ whenever
$g\cdot\cA\notin\mathcal U$.
On the other hand, taking $h=e$ in \eqref{eq:EH} gives
\begin{equation*}
   E_H(u)\le\|s_*\|^2+un
            \le M_0:=\|s_*\|^2+n
   \qquad(0<u<1).
\end{equation*}
Thus, outside $\mathcal U$,
\begin{equation*}
   \Delta(g)+uR(g)
   \ge\varepsilon
   \ge\frac{\varepsilon}{M_0}E_H(u).
\end{equation*}
Taking the infimum over $g$ proves the lower bound.

\smallskip
\noindent\emph{Upper bound.}
For $h\in H$, take $g=hg_*^{-1}$. Since $H$ fixes
$\cB$,
\begin{equation*}
   g\cdot\cA=\cB+h\cdot s_*.
\end{equation*}
Lemmas~\ref{lem:sstar} and \ref{lem:null-orthogonality} imply
$\langle\cB,h\cdot s_*\rangle=0$, and hence
\begin{equation*}
   \Delta(g)=\|h\cdot s_*\|^2.
\end{equation*}
Also,
$R(hg_*^{-1})\le\|g_*^{-1}\|_{\mathrm{op}}^2R(h)$.
It follows that
\begin{equation*}
   \Delta(g)+uR(g)
   \le
   \max\{1,\|g_*^{-1}\|_{\mathrm{op}}^2\}
   \bigl(\|h\cdot s_*\|^2+uR(h)\bigr).
\end{equation*}
Taking the infimum over $h$ proves the upper bound.
\end{proof}

%--------------------------------------------------------------
\subsection{The rate of the stabilizer energy}
%--------------------------------------------------------------

By Proposition~\ref{app:rs-stabilizer},
$H=K_H\exp(\mathfrak p_H)$, where $K_H=H\cap K$ and
$\mathfrak p_H=\mathfrak h\cap\mathfrak p$.
Let $\mathfrak a_H$ be a maximal abelian subspace of
$\mathfrak p_H$. The identity component $H^\circ$ of $H$ is a
connected closed linear group stable under conjugate transpose. It
is therefore a reductive Lie group in the sense of
\citet[Section~VII.2, Example~2]{knapp1996}, with the group
$H^\circ\cap K\subseteq K_H$ in the role of $K$, and every element
of $\mathfrak p_H$ is conjugate under $H^\circ\cap K$ to an element
of $\mathfrak a_H$ \citep[Proposition~7.29]{knapp1996}. Hence
\begin{equation*}
   H=K_H\exp(\mathfrak a_H)K_H.
\end{equation*}

The operators $L_a$ for $a\in\mathfrak a_H$ commute and
are self-adjoint. They preserve $\calS$, because $\calS$ is
$H$-invariant and $e^{ta}\in H$ for every $t\in\mathbb R$.
They therefore give an orthogonal
weight decomposition
\begin{equation*}
   \calS=\bigoplus_{\omega\in\Omega}\calS_\omega,
   \qquad
   e^a\cdot s_\omega=e^{\omega(a)}s_\omega,
\end{equation*}
with a finite set
$\Omega\subseteq\mathfrak a_H^*$.
Let $P_\omega$ denote the orthogonal projection onto
$\calS_\omega$, and put
\begin{equation*}
   b_\omega(k)
      :=\|P_\omega(k\cdot s_*)\|^2,
   \qquad
   \Omega(k)
      :=\{\omega\in\Omega:b_\omega(k)>0\},
   \qquad k\in K_H.
\end{equation*}

Let $\lambda_1,\ldots,\lambda_n$ be the weights of the
defining representation on $\mathbb C^n$, counted with
multiplicity. Thus
\begin{equation*}
   \operatorname{Tr}(e^{2a})
      =\sum_{i=1}^n e^{2\lambda_i(a)},
   \qquad
   \sum_{i=1}^n\lambda_i=0.
\end{equation*}
The second identity follows from
$\mathfrak a_H\subseteq\mathfrak{sl}_n(\mathbb C)$.

For $h=k_1e^ak_2$, invariance under the compact factors
gives
\begin{equation}\label{eq:trop-cartan}
\begin{aligned}
   \|h\cdot s_*\|^2+uR(h)
   &=
   \sum_{\omega\in\Omega(k_2)}
       b_\omega(k_2)e^{2\omega(a)}
   +u\sum_{i=1}^n e^{2\lambda_i(a)}.
\end{aligned}
\end{equation}
For $0<u<1$, write $a=\tfrac12(\log u)y$.
Since this is a bijective change of variables on
$\mathfrak a_H$, we obtain the exact expression
\begin{equation}\label{eq:trop-monomials}
   E_H(u)
   =
   \inf_{\substack{k\in K_H\\y\in\mathfrak a_H}}
   \left\{
      \sum_{\omega\in\Omega(k)}
         b_\omega(k)u^{\omega(y)}
      +\sum_{i=1}^n u^{1+\lambda_i(y)}
   \right\}.
\end{equation}

For a fixed support $\Sigma\subseteq\Omega$, the smallest
exponent in this sum is
\begin{equation*}
   t_\Sigma(y)
   :=
   \min\left(
      \{\omega(y):\omega\in\Sigma\}
      \cup
      \{1+\lambda_i(y):1\le i\le n\}
   \right).
\end{equation*}
Thus the associated optimization of exponents is the
linear program
\begin{equation}\label{eq:lpH}
\begin{aligned}
   t_H^*(\Sigma):=\max\ &t
      &&\text{over }(y,t)\in\mathfrak a_H\times\mathbb R,\\
   \omega(y)&\ge t
      &&(\omega\in\Sigma),\\
   1+\lambda_i(y)&\ge t
      &&(1\le i\le n).
\end{aligned}
\end{equation}

The program is feasible at $(y,t)=(0,0)$, and summing
the last $n$ constraints gives $t\le1$.
The maximum is attained. Indeed, we may restrict to
$t\ge0$, in which case
\begin{equation*}
   -1\le\lambda_i(y)\le n-1
   \qquad(1\le i\le n).
\end{equation*}
In a common orthonormal eigenbasis these are the diagonal
entries of $y$, so the feasible $y$ are bounded.
The restricted feasible set is therefore compact.
In particular,
$0\le t_H^*(\Sigma)\le1$.

Define the \emph{stabilizer exponent} by
\begin{equation}\label{eq:TH}
   T_H:=\max_{k\in K_H}t_H^*(\Omega(k)).
\end{equation}
This maximum is attained because only finitely many
support patterns $\Omega(k)\subseteq\Omega$ occur.
No continuity of the support map is required.

The finite-sum formula identifies the candidate exponent.
The remaining issue is uniformity: the compact factor
$k$ may depend on $u$, and some coefficients
$b_\omega(k)$ may approach zero.

\begin{propo}[Tropical rate of the stabilizer energy]
\label{prop:stabilizer-rate}
There exists $c_6>0$ such that
\begin{equation}\label{eq:trop-sharp}
   c_6u^{T_H}
   \le E_H(u)
   \le(\|s_*\|^2+n)u^{T_H},
   \qquad 0<u<1.
\end{equation}
In particular, $E_H(u)\asymp u^{T_H}$.
\end{propo}

\begin{proof}
\emph{Uniform lower bound.}
Fix $k_0\in K_H$ and set $\Sigma_0=\Omega(k_0)$.
By continuity of the finitely many coefficient functions,
there are a neighborhood $U_{k_0}$ of $k_0$ and
$c_{k_0}>0$, with $c_{k_0}\le1$, such that
\begin{equation*}
   b_\omega(k)\ge c_{k_0}
   \qquad(k\in U_{k_0},\ \omega\in\Sigma_0).
\end{equation*}
If $\Sigma_0$ is empty, take $c_{k_0}=1$.

For $k\in U_{k_0}$, discard all slice terms whose weights
do not belong to $\Sigma_0$. Every discarded term is
nonnegative, so the expression in braces in
\eqref{eq:trop-monomials} is bounded below by
\begin{equation*}
   c_{k_0}
   \left(
      \sum_{\omega\in\Sigma_0}u^{\omega(y)}
      +\sum_{i=1}^n u^{1+\lambda_i(y)}
   \right).
\end{equation*}
For every $y\in\mathfrak a_H$, at least one of the
retained exponents is
\begin{equation*}
   t_{\Sigma_0}(y)
   \le t_H^*(\Sigma_0)\le T_H.
\end{equation*}
Since $0<u<1$, the preceding sum is therefore at least
$c_{k_0}u^{T_H}$, uniformly in $y$.

A finite subcover of the neighborhoods $U_{k_0}$
covers the compact group $K_H$.
Taking $c_6$ to be the minimum of their positive
constants gives the same lower bound for every
$k\in K_H$ and $y\in\mathfrak a_H$.
Taking the infimum in \eqref{eq:trop-monomials}
proves the lower bound.

\smallskip
\noindent\emph{Matching upper bound.}
Choose $k_*\in K_H$ attaining \eqref{eq:TH}, and choose
an optimizer $y_*$ of \eqref{eq:lpH} for
$\Sigma=\Omega(k_*)$.
Set
\begin{equation*}
   h_u
   :=\exp\bigl(\tfrac12(\log u)y_*\bigr)k_*.
\end{equation*}
Every exponent in \eqref{eq:trop-cartan}, after this
substitution, is at least $T_H$. Hence
\begin{align*}
   E_H(u)
   &\le\|h_u\cdot s_*\|^2+uR(h_u)\\
   &\le
      \left(
         \sum_{\omega\in\Omega(k_*)}b_\omega(k_*)+n
      \right)u^{T_H}\\
   &=(\|s_*\|^2+n)u^{T_H},
\end{align*}
where the last equality uses the orthogonal weight
decomposition and the $K_H$-invariance of the norm.
\end{proof}

In particular, for every $h\in H$,
\begin{equation}\label{eq:trop-uniform}
   \|h\cdot s_*\|^2+uR(h)
   \ge E_H(u)\ge c_6u^{T_H}.
\end{equation}
The geometric reduction and the tropical calculation
therefore give
\begin{equation*}
   \inf_{g\in G}
      \left\{
         N(g\cdot\cA)-\nu+uR(g)
      \right\}
   \asymp E_H(u)\asymp u^{T_H}.
\end{equation*}
The remaining task is to compare $T_H$ with the
chain invariant $T_{\max}(\KK)$.

%==============================================================
\subsection{From stabilizer weights to admissible chains}
\label{sec:link}
%==============================================================

We retain the fixed slice data
\begin{equation*}
   \cA=g_*\cdot(\cB+s_*),\qquad
   H=\operatorname{Stab}_G(\cB),\qquad
   s_*\in\mathcal N,
\end{equation*}
where $\cA$ is full with Kraus space $\KK$ and $\cB$ is the
minimal pencil fixed in the geometric reduction.
By Lemma~\ref{co:lem-closed-full}, $\cB$ is full and polystable.

Proposition~\ref{prop:stabilizer-rate} identifies $T_H$ as the
exponent of the stabilizer energy:
$E_H(u)\asymp u^{T_H}$.
We now compare it with the chain invariant $T_{\max}(\KK)$.

The comparison transfers a feasible solution of the stabilizer
program \eqref{eq:lpH} to a feasible solution of a chain
program \eqref{ms:eq-lp}, without decreasing its objective
value. The algebraic input is
Proposition~\ref{pd:prop-destab}: a Hermitian degeneration
to a full polystable pencil determines an admissible
eigenflag, and this flag can be transported back to the
original pencil with its block support intact.

%--------------------------------------------------------------
\subsubsection*{Transferring a feasible rate to a chain}
%--------------------------------------------------------------

\begin{lemma}[Feasible rates pass to admissible chains]
\label{lemma:B}
Let $\cA$ be a full Hermitian pencil with Kraus space $\KK$,
and let $\cB$ be full and polystable. Suppose that
$\cV=g^*\cA g$ for some $g\in\operatorname{GL}_n(\bC)$,
that $\cV\ne\cB$, and that a nonzero traceless Hermitian
matrix $a$ satisfies
\begin{equation}\label{eq:B-hypotheses}
   e^{-ta}\cdot\cV\longrightarrow\cB
   \qquad(t\to+\infty).
\end{equation}
Let $c_1<\cdots<c_d$ be the distinct eigenvalues of $a$,
with eigenspaces $E_j$ and orthogonal projections $P_j$.
Write $F_j=E_1\oplus\cdots\oplus E_j$, $\cF=(F_j)_{j=0}^{d}$, and set
\begin{equation}\label{eq:direction-support}
   \Sigma(\cV,a)
   :=\{(i,j):1\le i\le j\le d,\ c_i+c_j>0,\
                          P_i\cV P_j\ne0\}.
\end{equation}
Here a tuple block is nonzero if at least one of its
coefficient blocks is nonzero.

Suppose that $\tau>0$ satisfies
\begin{equation}\label{eq:chain-rate-input}
\begin{aligned}
   c_i+c_j&\ge\tau
      &&((i,j)\in\Sigma(\cV,a)),\\
   1+c_j&\ge\tau
      &&(1\le j\le d).
\end{aligned}
\end{equation}
Then $\cG:=g\cF$ is an admissible chain of $\cA$, and
\begin{equation}\label{eq:feasible-rate-comparison}
   \tau\le t^*(\Sigma(\cV,a))
       \le T(\cG)\le T_{\max}(\KK).
\end{equation}
\end{lemma}

\begin{proof}
By Proposition~\ref{pd:prop-destab}, $\cF$ and
$\cG=g\cF$ are admissible for $\cV$ and $\cA$,
respectively, and $c_{d+1-j}=-c_j$. Hence
\begin{equation}\label{eq:B-degree-index}
   c_i+c_j>0
   \quad\Longleftrightarrow\quad
   i+j>d+1.
\end{equation}
The choice $y_j=c_j$ is therefore symmetric and increasing.
Together with \eqref{eq:chain-rate-input}, this shows that
$(y,\tau)$ is feasible for the chain program with support
$\Sigma(\cV,a)$. Thus
$\tau\le t^*(\Sigma(\cV,a))$.

It remains to realize this support in adapted coordinates
for $\cA$. By Lemma~\ref{pd:lem-transport}, there are
$\Theta\in U_{\cG}$ and invertible layer maps $D_j$ such that
\begin{equation*}
   P'_i(\Theta^*A_\ell\Theta)P'_j
   =D_i^*(P_iV_\ell P_j)D_j,
\end{equation*}
where $P'_j$ are the orthogonal layer projections of $\cG$.
Consequently the corresponding blocks vanish simultaneously.
Using \eqref{eq:B-degree-index}, we obtain
\begin{equation*}
   \Sigma_{\cG}^+(\Theta)=\Sigma(\cV,a).
\end{equation*}
The definitions of $T(\cG)$ and $T_{\max}(\KK)$ now give
\begin{equation*}
   t^*(\Sigma(\cV,a))
   =t^*(\Sigma_{\cG}^+(\Theta))
   \le T(\cG)\le T_{\max}(\KK).
\end{equation*}
\end{proof}

%--------------------------------------------------------------
\subsubsection*{From the stabilizer optimizer to the eigenflag}
%--------------------------------------------------------------

\begin{lemma}[Comparison of the stabilizer and chain exponents]
\label{lem:TH}
For the slice data fixed at the beginning of this subsection,
\begin{equation}\label{eq:TH-comparison}
   T_H\le T_{\max}(\KK).
\end{equation}
\end{lemma}

\begin{proof}
If $T_H=0$, the claim follows from $T_{\max}(\KK)\ge0$.
If $s_*=0$, then $\cA$ is congruent to $\cB$ and is
polystable. Its trivial chain is admissible and has
tropical value $1$, so $T_{\max}(\KK)=1\ge T_H$.
We may therefore assume that $T_H>0$ and $s_*\ne0$.

Choose $k_*\in K_H$ attaining \eqref{eq:TH} and an
optimizer $a\in\mathfrak a_H$ of \eqref{eq:lpH}
for $\Sigma=\Omega(k_*)$. Set
\begin{equation*}
   s=k_*\cdot s_*,
   \qquad
   \cV=\cB+s.
\end{equation*}
Feasibility gives
\begin{equation}\label{eq:TH-constraints}
\begin{aligned}
   \omega(a)&\ge T_H>0
      &&(\omega\in\Omega(k_*)),\\
   1+\lambda_m(a)&\ge T_H
      &&(1\le m\le n).
\end{aligned}
\end{equation}

\emph{The optimizer produces a polystable degeneration.}
Since $k_*\in H$ fixes $\cB$,
\begin{equation*}
   \cV=(k_*g_*^{-1})\cdot\cA=g^*\cA g,
   \qquad
   g=(k_*g_*^{-1})^*.
\end{equation*}
Moreover, $s\ne0$, so $\cV\ne\cB$.
Because $a\in\mathfrak p_H$, the group $e^{-ta}$ fixes
$\cB$. Writing
$s=\sum_{\omega\in\Omega(k_*)}s_\omega$, we obtain
\begin{equation*}
   e^{-ta}\cdot\cV
   =\cB+\sum_{\omega\in\Omega(k_*)}
               e^{-t\omega(a)}s_\omega
   \longrightarrow\cB.
\end{equation*}
The positive weight inequalities and $s\ne0$ also imply
$a\ne0$. Thus the geometric hypotheses of
Lemma~\ref{lemma:B} are satisfied.

\smallskip
\noindent\emph{Its eigenvalues satisfy the chain constraints.}
Let $c_1<\cdots<c_d$ and $P_j$ be the distinct eigenvalues
and spectral projections of $a$.
For each weight component and each coefficient index
$\ell$, the identity
$L_as_\omega=\omega(a)s_\omega$ gives
\begin{equation}\label{eq:TH-weight-block}
   (c_i+c_j-\omega(a))
       P_i(s_\omega)_\ell P_j=0.
\end{equation}
Therefore a nonzero block of $s$ can occur only at a degree
$c_i+c_j=\omega(a)\ge T_H$ for some
$\omega\in\Omega(k_*)$.

Since $L_a\cB=0$, the positive-degree blocks of $\cV$
are precisely those of $s$. Hence
\begin{equation*}
   c_i+c_j\ge T_H
   \qquad((i,j)\in\Sigma(\cV,a)).
\end{equation*}
Also, the numbers $\lambda_m(a)$ are the eigenvalues
of $a$ counted with multiplicity. The second family in
\eqref{eq:TH-constraints} therefore implies
\begin{equation*}
   1+c_j\ge T_H
   \qquad(1\le j\le d).
\end{equation*}
Lemma~\ref{lemma:B}, applied with $\tau=T_H$, now yields
\begin{equation*}
   T_H\le t^*(\Sigma(\cV,a))
       \le T(g\cF)\le T_{\max}(\KK),
\end{equation*}
as claimed.
\end{proof}

Consequently, Proposition~\ref{prop:stabilizer-rate} gives
\begin{equation}\label{eq:EH-chain-bound}
   E_H(u)\ge c_6u^{T_H}
           \ge c_6u^{T_{\max}(\KK)}
   \qquad(0<u<1).
\end{equation}
The direction of the second inequality follows from $u<1$.
Together with Proposition~\ref{prop:stabilizer-reduction},
this provides the chain exponent in the lower bound for
the regularized orbit-norm excess. The scalar reduction
then connects that bound to $\cE(u)-L$.

%================================
\subsection{The lower bound and the energy asymptotics}
%====================================
\begin{theo}[Energy asymptotics]
\label{thm:main}
Let $\cA$ be a full Hermitian pencil with Kraus space $\KK$, and
put $T=T_{\max}(\KK)$. As $u\downarrow0$,
\begin{equation}\label{eq:main}
   J(u)\asymp u^{T},
   \qquad
   \cE(u)-L\asymp u^{T},
   \qquad
   \operatorname{Tr}W(u)\asymp u^{T-1}.
\end{equation}
Consequently,
\begin{equation*}
   \gamma
   =1-T_{\max}(\KK)
   =\gamma_{\mathrm{trop}}(\KK).
\end{equation*}
\end{theo}

\begin{proof}
\emph{Lower bound for $J$.}
By Proposition~\ref{prop:stabilizer-reduction} and
\eqref{eq:EH-chain-bound}, there is $c>0$ such that
\begin{equation}\label{eq:main-geometric}
   J(u)\ge c\,u^{T}
   \qquad(0<u<1).
\end{equation}

\smallskip
\noindent\emph{The energy.}
By Lemma~\ref{lem:scalar}, $\cE(u)-L\asymp J(u)$ as
$u\downarrow0$. Together with \eqref{eq:main-geometric}, this
gives $\cE(u)-L\ge c'u^{T}$ for small $u$, while
Proposition~\ref{nf:prop-upper} gives
$\cE(u)-L\le Cu^{T}$. Hence $\cE(u)-L\asymp u^{T}$, and
therefore also $J(u)\asymp u^{T}$.

\smallskip
\noindent\emph{The trace.}
By Proposition~\ref{prop:Tmax-properties}, $0<T\le1$.
Corollary~\ref{cor:variational-exponent}, applied with
$\gamma=1-T\in[0,1)$, turns the estimate for $\cE(u)-L$ into
$P_I(u)\asymp u^{T-1}$, and
$\operatorname{Tr}W(u)=n\pi P_I(u)$ by
\eqref{eq:variational-derivative}.
A two-sided power bound determines the limit in
\eqref{ms:eq-gamma-Q}, so $\gamma=1-T$.
\end{proof}

\begin{remark}[The stabilizer exponent is intrinsic]
\label{rem:stabilizer-exponent-intrinsic}
For any fixed slice data used in the geometric reduction,
\begin{equation*}
   T_H=T_{\max}(\KK).
\end{equation*}
Indeed, Propositions~\ref{prop:stabilizer-reduction} and
\ref{prop:stabilizer-rate}, together with Lemma~\ref{lem:scalar},
give $\cE(u)-L\ge c u^{T_H}$ for small $u$, whereas
Proposition~\ref{nf:prop-upper} gives
$\cE(u)-L\le C u^{T_{\max}(\KK)}$.
As $u\downarrow0$, these inequalities force
$T_H\ge T_{\max}(\KK)$; the reverse inequality is
Lemma~\ref{lem:TH}.

Thus the stabilizer energy may depend on the slice data,
but its power-law exponent does not.
\end{remark}

%===================================
\section{Proofs of the main theorems and examples}%S7
\label{sec:consequences_examples}
%===========================================

%===================================
\subsection{The classification theorem}%S7.1
\label{sec:classification}
%===================================

\begin{theo}[Tropical classification of the singularity at zero]
\label{ms:conj-main}
Let $\KK\subseteq\operatorname{Herm}_n(\bC)$ be a full real
coefficient space, and put
\begin{equation*}
   r=\dim_{\bR}\KK,
   \qquad
   T=T_{\max}(\KK),
   \qquad
   \gamma=\gamma_{\mathrm{trop}}(\KK)=1-T.
\end{equation*}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item\label{ms:main-iii}\textup{(Range of the exponent.)}
  The integer $\ell=\ell_{\mathrm{trop}}(\KK)\in\{0,1,\ldots,n-1\}$ of
  Proposition~\ref{prop:Tmax-properties}\ref{Tmax:range} satisfies
  \begin{equation*}
     T=\frac{2}{\ell+2},
     \qquad
     \gamma=\frac{\ell}{\ell+2}.
  \end{equation*}
  Moreover, $\gamma=0$ if and only if $\KK$ is LR-semisimple.

\item\label{ms:main-ii}\textup{(Spectral density.)}
  Let $\cA=(A_1,\ldots,A_r)$ be a basis of $\KK$, let
  $Q\in\Sympp(r)$, and let $S=S_{\cA,Q}$.
  The measure $\mu_S$ is absolutely continuous on a
  neighborhood of zero. Its density has a representative
  satisfying
  \begin{equation*}
     f_S(x)\sim a_{\cA,Q}|x|^{-\gamma}
     \qquad(x\to0,\ x\ne0)
  \end{equation*}
  for some $a_{\cA,Q}>0$.
  If $\gamma=0$, this representative extends continuously
  to zero with $f_S(0)=a_{\cA,Q}>0$.

\item\label{ms:main-congruence}\textup{(Congruence invariance.)}
  $\gamma_{\mathrm{trop}}(g^*\KK g)=\gamma_{\mathrm{trop}}(\KK)$
  for every $g\in\GL_n(\bC)$.
\end{enumerate}
In particular, the exponent depends only on $\KK$, whereas the
leading coefficient may depend on $\cA$ and $Q$.
\end{theo}

\begin{proof}
Parts~\ref{ms:main-iii} and~\ref{ms:main-congruence} are
items~\ref{Tmax:range}, \ref{Tmax:regular}
and~\ref{Tmax:congruence} of
Proposition~\ref{prop:Tmax-properties}.

For part~\ref{ms:main-ii}, let $\widetilde{\cA}$ be the basis of
$\KK$ given by the reduction to $Q=I$ in
Section~\ref{sec:variational_reduction}. The pencil $\cA$ with
covariance $Q$ and the pencil $\widetilde{\cA}$ with covariance
$I$ have the same covariance map, hence the same solution of
\eqref{eq:hfs} and the same function $P_Q$.
Theorem~\ref{thm:main}, applied to $\widetilde{\cA}$, and
\eqref{eq:variational-derivative} give
\begin{equation*}
   P_Q(u)=\frac{1}{n\pi}\Tr W_Q(u)\asymp u^{T-1}=u^{-\gamma}
   \qquad(u\downarrow0).
\end{equation*}
Consequently the exponent $\gamma_Q$ of \eqref{ms:eq-gamma-Q}
equals $\gamma$. Lemma~\ref{ms:lem-bridge} now gives the absolute
continuity near zero and the asserted asymptotic, with
\begin{equation*}
   a_{\cA,Q}
   =
   b_Q\cos\!\left(\frac{\pi\gamma}{2}\right)>0,
   \qquad
   P_Q(u)\sim b_Qu^{-\gamma},
\end{equation*}
as well as the continuous positive extension when $\gamma=0$.
\end{proof}

%===================================
\subsection{The inequality at infinity}%S7.2
\label{sec:lojasiewicz}
%===================================

We return to an arbitrary covariance $Q\in\Sympp(r)$. For a
Hermitian tuple $v=(V_1,\ldots,V_r)$ and a pencil $\cA$, put
\begin{equation*}
   N_Q(v)=\sum_{i,j=1}^rQ_{ij}\Tr(V_iV_j),
   \qquad
   \nu_Q=\inf_{g\in G}N_Q(g\cdot\cA),
\end{equation*}
\begin{equation*}
   \Delta_Q(g)=N_Q(g\cdot\cA)-\nu_Q,
   \qquad
   J_Q(u)=\inf_{g\in G}\{\Delta_Q(g)+uR(g)\}.
\end{equation*}
For $Q=I$ these are the quantities $N$, $\nu$, $\Delta$ and $J$
of Section~\ref{sec:variational_reduction}. As in the reduction
to $Q=I$ there, write $Q=LL^{T}$ and
$\tilde A_k=\sum_iL_{ik}A_i$. Since
$g\tilde A_kg^*=\sum_iL_{ik}\,gA_ig^*$, we have
\begin{equation}\label{eq:NQ-reduction}
   N(g\cdot\widetilde{\cA})
   =\sum_{k}\sum_{i,j}L_{ik}L_{jk}
      \Tr\bigl(gA_ig^*\,gA_jg^*\bigr)
   =N_Q(g\cdot\cA)
   \qquad(g\in G).
\end{equation}
Thus $\nu_Q$, $\Delta_Q$ and $J_Q$ for the pencil $\cA$ are $\nu$,
$\Delta$ and $J$ for the basis $\widetilde{\cA}$ of the same Kraus
space $\KK$. In particular, Theorem~\ref{thm:main} gives, for every
full pencil and every $Q\in\Sympp(r)$,
\begin{equation}\label{eq:JQ}
   J_Q(u)\asymp u^{T_{\max}(\KK)}
   \qquad(u\downarrow0).
\end{equation}

\begin{coro}[\L{}ojasiewicz-type inequality at infinity]
\label{cor:lojasiewicz-infinity}
Let $\cA$ be a full Hermitian pencil that is not LR-semisimple,
with Kraus space $\KK$, let $Q\in\Sympp(r)$, and let
$\ell=\ell_{\mathrm{trop}}(\KK)$, so that $T_{\max}(\KK)=2/(\ell+2)$.
Then $\ell\ge1$, and there exists $C>0$, depending on $\cA$ and
$Q$, such that
\begin{equation}\label{eq:lojasiewicz-infinity}
   N_Q(g\cdot\cA)-\nu_Q
   \ge
   C\bigl(\Tr(gg^*)\bigr)^{-2/\ell}
   \qquad(g\in G).
\end{equation}
\end{coro}

\begin{proof}
By \eqref{eq:NQ-reduction}, it suffices to consider $Q=I$.
Put $T=T_{\max}(\KK)$. By
Proposition~\ref{prop:Tmax-properties}\ref{Tmax:regular},
$T<1$. Hence $\ell\ge1$ and
\begin{equation}\label{eq:exponent-relation}
   \frac{T}{1-T}=\frac{2}{\ell}.
\end{equation}
The lower bound \eqref{eq:main-geometric} in the proof of
Theorem~\ref{thm:main} gives a constant $c_0>0$ such that
\begin{equation}\label{eq:lojasiewicz-regularized}
   \Delta(g)+uR(g)\ge c_0u^T
   \qquad(g\in G,\ 0<u<1).
\end{equation}
Decrease $c_0$ if necessary so that $c_0\le1$.

Fix $g\in G$. Since $\det(gg^*)=1$, the
arithmetic--geometric mean inequality gives $R(g)\ge n$.
Thus
\begin{equation*}
   u_g:=\left(\frac{c_0}{2R(g)}\right)^{1/(1-T)}
\end{equation*}
belongs to $(0,1)$ and satisfies
$u_gR(g)=\tfrac12c_0u_g^T$.
Applying \eqref{eq:lojasiewicz-regularized} at $u=u_g$
therefore yields
\begin{equation*}
\begin{aligned}
   \Delta(g)
   &\ge c_0u_g^T-u_gR(g)\\
   &=\frac{c_0}{2}u_g^T\\
   &=\left(\frac{c_0}{2}\right)^{1/(1-T)}
      R(g)^{-T/(1-T)}.
\end{aligned}
\end{equation*}
By \eqref{eq:exponent-relation}, this is
\eqref{eq:lojasiewicz-infinity} with $C=(c_0/2)^{1/(1-T)}$.
\end{proof}

\begin{propo}[Sharpness of the power]
\label{prop:lojasiewicz-sharp}
In the setting of Corollary~\ref{cor:lojasiewicz-infinity}, let
$0\le q<2/\ell$. Then
\begin{equation*}
   \inf_{g\in G}
   \bigl(N_Q(g\cdot\cA)-\nu_Q\bigr)
   \bigl(\Tr(gg^*)\bigr)^{q}=0.
\end{equation*}
Thus no smaller power can replace $2/\ell$ in
\eqref{eq:lojasiewicz-infinity}, whatever the positive constant.
\end{propo}

\begin{proof}
By \eqref{eq:NQ-reduction}, it suffices to consider $Q=I$.
Suppose, to the contrary, that there is $c>0$ such that
$\Delta(g)\ge cR(g)^{-q}$ for every $g\in G$.
If $q=0$, this contradicts $\inf_{g\in G}\Delta(g)=0$, which
holds by the definition of $\nu$.

Let $q>0$. For every $g\in G$ and $u>0$,
\begin{equation*}
   \Delta(g)+uR(g)
   \ge cR(g)^{-q}+uR(g)
   \ge\min_{\rho>0}\{c\rho^{-q}+u\rho\}
   =c_q\,u^{q/(q+1)},
\end{equation*}
where $c_q=(1+q)\,q^{-q/(q+1)}c^{1/(q+1)}>0$.
Hence $J(u)\ge c_q\,u^{q/(q+1)}$ for every $u>0$.
Since $q<2/\ell=T/(1-T)$ by \eqref{eq:exponent-relation}, we
have $q/(q+1)<T$. This contradicts the bound $J(u)\le Cu^{T}$
for small $u$, which is part of Theorem~\ref{thm:main}.
\end{proof}

\begin{remark}[Transformation cost]
\label{rem:lojasiewicz-cost}
Inequality \eqref{eq:lojasiewicz-infinity} bounds from below the
size of a congruence that brings the pencil to within
$\varepsilon$ of the infimum:
\begin{equation*}
   N_Q(g\cdot\cA)-\nu_Q\le\varepsilon
   \quad\Longrightarrow\quad
   \Tr(gg^*)\ge(C/\varepsilon)^{\ell/2}.
\end{equation*}
In particular, the infimum $\nu_Q$ is not attained.
In terms of the density exponent $\gamma=\ell/(\ell+2)$, the
power is $2/\ell=(1-\gamma)/\gamma$.
\end{remark}

%===================================
\subsection{The exponent and the lattice of tight subspaces}%S7.3
\label{sec:lattice-proof}
%===================================

This subsection proves Theorem~\ref{thm:tight-lattice-exponent}. In
terms of the integer $\ell_{\mathrm{trop}}(\mathcal K)$ of
Proposition~\ref{prop:Tmax-properties}\ref{Tmax:range}, the theorem
asserts that $\ell_{\mathrm{trop}}(\mathcal K)=m(\mathcal K)-1$.
The inequality $\ell_{\mathrm{trop}}(\mathcal K)\le m(\mathcal K)-1$ comes from a
trial family built on a tight filtration with complemented
intervals; the reverse inequality, from a coarsening of an
admissible chain that attains $T_{\max}(\mathcal K)$.

\begin{propo}[A bound from the tight lattice]
\label{prop:complemented-filtration-bound}
Let $\mathcal K$ be a full Hermitian coefficient space. Suppose that
\[
   0=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_d=\mathbb C^n
\]
is a tight filtration, not necessarily self-dual, and that each
interval $[F_{j-1},F_j]$ is complemented in the tight lattice. Then
\[
   T_{\max}(\mathcal K)\ge \frac{2}{d+1},
   \qquad\text{equivalently}\qquad
   \ell_{\mathrm{trop}}(\mathcal K)\le d-1.
\]
\end{propo}

\begin{proof}
Fix a Hermitian basis $\mathcal A=(A_1,\ldots,A_r)$ of $\mathcal K$
and use the identity covariance. Write
$N(\mathcal A)=\sum_i\|A_i\|_{\mathrm{HS}}^2$.

\smallskip
\noindent\emph{The diagonal factors.}
Put $Y_j=\mathcal K F_j$. Since $\dim Y_j=\dim F_j$, orthonormal
bases adapted to the source flag $(F_j)$ and the target flag $(Y_j)$
put the pencil in block upper triangular form with square diagonal
blocks. Its $j$th diagonal tuple is the factor pencil
\[
   D_i:F_j/F_{j-1}\longrightarrow Y_j/Y_{j-1}.
\]
For $F_{j-1}\subseteq X\subseteq F_j$, the image span of
$X/F_{j-1}$ under this factor is $\mathcal K X/Y_{j-1}$.
Thus the factor is full, and its tight lattice identifies with
$[F_{j-1},F_j]$.

Each factor is LR-semisimple. Indeed, if $R$ is a proper nonzero
tight subspace of the factor, complementedness gives a tight
complement $R'$. Their image spans together fill the target, and
tightness makes the sum of their dimensions equal to the target
dimension. Thus the image spans are complementary as well, giving
an LR-direct sum. The argument iterates inside each summand:
if $Z\subseteq R$ is tight and $C$ is a tight complement of $Z$
in the factor, then $C\cap R$ is a tight complement of $Z$ in $R$.
Here we use closure of the tight lattice under intersections.
Induction on dimension proves the assertion.

\smallskip
\noindent\emph{A left--right trial family.}
Let $\nu_{\mathrm{LR}}$ be the infimum of $N(L\mathcal A R)$
over invertible $L,R$ satisfying $|\det L\,\det R|=1$.
For such a pair,
\[
   L\mathcal A R=\zeta L_0\mathcal A R_0,
   \qquad \det L_0=\det R_0=1,\quad |\zeta|=1,
\]
and the factor $\zeta$ does not change $N$. Thus
$\nu_{\mathrm{LR}}$ is the infimum of $N$ over the orbit of
$\mathcal A$ under the left--right action of
$G_{\mathrm{LR}}=\operatorname{SL}_n(\mathbb C)\times
\operatorname{SL}_n(\mathbb C)$ on $M_n(\mathbb C)^r$
described in Remark~\ref{app:rs-LR}.

By \cite[Proposition~3.7]{kargin2026algebraic}, which does not
require the pencil to be Hermitian, each diagonal factor can be
scaled to a doubly stochastic tuple; this rests on
\cite[Theorem~4.7]{gurvits2004}.
Make these scalings blockwise and multiply the resulting tuple
by a common positive scalar to restore $|\det L\,\det R|=1$.
The resulting block-diagonal part $\mathcal B=(B_i)_i$ satisfies
\[
   \sum_i B_iB_i^*=\sum_i B_i^*B_i=cI_n
\]
for some $c>0$. By Remark~\ref{app:rs-LR}, $\mathcal B$ is a
minimum-norm vector for the left--right action, and its orbit is
closed.

Let $n_j=\dim F_j-\dim F_{j-1}$ and set
\[
   a_j=j-\frac{d+1}{2},\qquad
   S_s=\bigoplus_{j=1}^d e^{sa_j}I_{n_j},
   \qquad s\ge0.
\]
Apply $S_s$ on the target and $S_s^{-1}$ on the source of the
normalized upper triangular tuple. Their determinants cancel.
The diagonal blocks stay fixed, while a block in position
$(p,q)$ with $p<q$ acquires the factor $e^{-s(q-p)}$.
Thus $\mathcal B$ lies in the closure of the left--right orbit
of $\mathcal A$, and so $N(\mathcal B)\ge\nu_{\mathrm{LR}}$.
Conversely, let $\mathcal C$ be a point of smallest norm in this
closure, so that $N(\mathcal C)=\nu_{\mathrm{LR}}$. Its orbit lies
in the closure, so $\mathcal C$ is a minimum-norm vector, and its
orbit is closed. An orbit closure contains a unique closed orbit
(Theorem~\ref{app:rs-degeneration} and Remark~\ref{app:rs-LR}).
Hence $\mathcal C$ lies in
the orbit of $\mathcal B$, and
$N(\mathcal C)\ge N(\mathcal B)$ by minimality of $\mathcal B$.
Therefore $N(\mathcal B)=\nu_{\mathrm{LR}}$.

Including the fixed changes of coordinates and block scalings,
write the trial tuple as $L_s\mathcal A R_s$. Orthogonality of
distinct matrix blocks gives
\[
   N(L_s\mathcal A R_s)-\nu_{\mathrm{LR}}=O(e^{-2s}).
\]
Moreover, since $\max_j|a_j|=(d-1)/2$,
\[
   \|L_s\|_{\mathrm{op}}+\|R_s\|_{\mathrm{op}}
      =O\bigl(e^{s(d-1)/2}\bigr).
\]

\smallskip
\noindent\emph{Passage to a Hermitian congruence.}
Put $X=L_s^*L_s$, $Y=R_sR_s^*$, and let $Z=X\#Y$ be their
positive geometric mean. Thus $ZX^{-1}Z=Y$ and
$\det Z=(\det X\det Y)^{1/2}=1$.
For every Hermitian $A$ we have
\[
   \operatorname{Tr}(AZAZ)\le \operatorname{Tr}(AXAY).
\]
Indeed, for $M=X^{1/2}AZX^{-1/2}$, the two sides equal
$\operatorname{Tr}(M^2)$ and $\|M\|_{\mathrm{HS}}^2$,
respectively, so the inequality follows by Cauchy--Schwarz.
Taking $g_s=Z^{1/2}\in\operatorname{SL}_n(\mathbb C)$ and summing
over the coefficients gives
\[
   N(g_s\cdot\mathcal A)\le N(L_s\mathcal A R_s).
\]
The arithmetic--geometric mean inequality $Z\le (X+Y)/2$ also gives
\[
   \operatorname{Tr}(g_sg_s^*)
      \le \tfrac12\operatorname{Tr}(X+Y)
      =O\bigl(e^{s(d-1)}\bigr).
\]

Let $\nu$ denote the congruence infimum. Since every
determinant-one congruence is an LR transformation,
\[
   \nu_{\mathrm{LR}}\le \nu\le N(g_s\cdot\mathcal A)
      \le \nu_{\mathrm{LR}}+O(e^{-2s}).
\]
Letting $s\to\infty$ gives $\nu=\nu_{\mathrm{LR}}$. The same
trial family therefore bounds the regularized congruence energy by
\[
   J(u)\le C\bigl(e^{-2s}+u e^{s(d-1)}\bigr).
\]
For $0<u<1$, take $s=\log(1/u)/(d+1)$. This yields
$J(u)\le C' u^{2/(d+1)}$. On the other hand,
$J(u)\asymp u^{T_{\max}(\mathcal K)}$ as $u\downarrow0$ by
Theorem~\ref{thm:main}. Letting $u\downarrow0$ gives
$T_{\max}(\mathcal K)\ge 2/(d+1)$.
\end{proof}

In particular, the minimum number of nonzero proper members of a
tight filtration with complemented successive intervals is an
upper bound on $\ell_{\mathrm{trop}}(\mathcal K)$ determined by the abstract
tight lattice alone.

\begin{lemma}[Coarsening by longest-path levels]
\label{lem:coarsening-path-levels}
Let $\mathcal F=(F_j)_{j=0}^d$ be an admissible chain of a full
Hermitian coefficient space $\mathcal K$. Fix a choice of adapted
coordinates, and let $L$ be the maximum weight of a path from $1$
to $d$ in the graph of Lemma~\ref{lem:tropical-quantization} for
the resulting higher-block support. Then $\mathcal F$ has a
subflag with at most $L+1$ layers whose successive intervals are
complemented in the tight lattice.
\end{lemma}

\begin{proof}
For each vertex $j$, let $r_j$ be the maximum weight of a path
from $1$ to $j$, with $r_1=0$. The weight-zero edges
$j\to j+1$ give
\[
   0=r_1\le r_2\le\cdots\le r_d=L.
\]
Moreover, $r_j\ge r_i+1$ whenever there is a weight-one edge
$i\to j$. Partition $\{1,\ldots,d\}$ into the maximal consecutive
groups on which $r_j$ is constant. Retain $F_0$ and the last flag
member of each group. Since the levels are integers between $0$
and $L$, the resulting subflag has at most $L+1$ layers.

Work with the transformed tuple $\Theta^*\mathcal A\Theta$.
Its tight subspaces correspond to the original ones by $X\mapsto
\Theta X$, since left multiplication by $\Theta^*$ preserves image
dimensions. This correspondence fixes each $F_j$. Write
$\bar i=d+1-i$ and reverse the order of the output layers in
the chosen adapted coordinates. The pencil is then block upper
triangular. Its diagonal blocks $D_i$ are the opposite-layer
factors of the original flag. If a strictly upper block $(i,j)$
is nonzero, then the original block $(\bar i,j)$ is nonzero.
By the graph construction this gives a weight-one edge $i\to j$.
Consequently,
\[
   i<j,\quad r_i=r_j
   \quad\Longrightarrow\quad
   \text{the entire tuple block $(i,j)$ vanishes}.
\]

Consider a group $\{a+1,\ldots,b\}$. The induced factor pencil
from $F_b/F_a$ to $\mathcal K F_b/\mathcal K F_a$ is therefore,
up to LR-equivalence,
\[
   D_{a+1}\oplus\cdots\oplus D_b.
\]
Admissibility says that the full graded pencil
$\bigoplus_{i=1}^d D_i$ is LR-semisimple. By
Lemma~\ref{ub:lem-blockdiag}, it has a symmetric DS normalizer
$\widehat W$ that is block diagonal with respect to the layers.
The congruence by $\widehat W^{1/2}$ preserves every $F_j$,
transports the tight lattice, and does not change which blocks
vanish. Replace $\Theta^*\mathcal A\Theta$ by its image under this
congruence. Its graded coefficients $G_k$ then satisfy
$\sum_kG_k^2=I$. Writing $D_i=(D_i^{(k)})_k$, this says that
\[
   \sum_kD_i^{(k)*}D_i^{(k)}=I,
   \qquad
   \sum_kD_i^{(k)}D_i^{(k)*}=I
   \qquad(1\le i\le d).
\]
Thus every $D_i$ is doubly stochastic, and so is the factor tuple
$(B_k)_k$ of the group, where
$B_k=D_{a+1}^{(k)}\oplus\cdots\oplus D_b^{(k)}$.

To see why this gives a complemented interval,
let $R$ be a tight subspace of the source of this factor and put
$M=\sum_k B_kR$.
The two doubly stochastic identities give
\[
\begin{aligned}
   \sum_k\|P_M B_k P_{R^\perp}\|_{\mathrm{HS}}^2
   &=
   \sum_k\|P_M B_k\|_{\mathrm{HS}}^2
   -\sum_k\|B_k P_R\|_{\mathrm{HS}}^2\\
   &=\dim M-\dim R=0.
\end{aligned}
\]
Thus $\sum_k B_k R^\perp\subseteq M^\perp$. Fullness and
$\dim M^\perp=\dim R^\perp$ imply that $R^\perp$ is tight.
Transporting this complement back to the original coordinates
shows that every tight subspace of the factor has a tight
complement. Under the correspondence $X\mapsto X/F_a$, the
tight subspaces in $[F_a,F_b]$ are exactly those of the factor.
Hence $[F_a,F_b]$ is complemented.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tight-lattice-exponent}]
A saturated tight filtration exists by finite dimensionality,
and each of its successive intervals has two elements and is
therefore complemented. Thus $m(\mathcal K)$ is well defined.
Proposition~\ref{prop:complemented-filtration-bound} gives
\[
   \ell_{\mathrm{trop}}(\mathcal K)\le m(\mathcal K)-1.
\]

For the reverse inequality, choose an admissible chain and adapted
coordinates attaining $T_{\max}(\mathcal K)$; they exist by
Proposition~\ref{prop:Tmax-properties}. If $L$ is the maximum
path weight of the corresponding graph, then
Lemma~\ref{lem:tropical-quantization} gives
\[
   \frac{2}{L+2}
   =T_{\max}(\mathcal K)
   =\frac{2}{\ell_{\mathrm{trop}}(\mathcal K)+2}.
\]
Hence $L=\ell_{\mathrm{trop}}(\mathcal K)$. By
Lemma~\ref{lem:coarsening-path-levels}, this chain has a subflag
with complemented successive intervals and at most
$\ell_{\mathrm{trop}}(\mathcal K)+1$ layers. Thus
$m(\mathcal K)\le\ell_{\mathrm{trop}}(\mathcal K)+1$, proving equality.

Thus $\ell_{\mathrm{trop}}(\mathcal K)=m(\mathcal K)-1=\ell(\mathcal K)$,
which is the formula for $T_{\max}(\mathcal K)$; the formula for
$\gamma_{\mathrm{trop}}(\mathcal K)=1-T_{\max}(\mathcal K)$ follows.
Finally, an order isomorphism of tight lattices carries tight
filtrations to tight filtrations and preserves complementedness of
intervals, so it preserves $m(\mathcal K)$, and with it $T_{\max}$.
The singularity exponents then agree by Theorem~\ref{thm:main}.
\end{proof}

%===================================
\subsection{Proofs of the theorems of the introduction}%S7.4
\label{sec:intro-proofs}
%===================================

In the introduction, $\ell(\KK)=m(\KK)-1$ and
$\gamma(\KK)=\ell(\KK)/(\ell(\KK)+2)$. By
Theorem~\ref{thm:tight-lattice-exponent},
\begin{equation}\label{eq:ell-identification}
   \ell(\KK)=\ell_{\mathrm{trop}}(\KK),
   \qquad
   \gamma(\KK)=\gamma_{\mathrm{trop}}(\KK)=1-T_{\max}(\KK).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{intro:thm-classification}]
By \eqref{eq:ell-identification}, the density asymptotic is
Theorem~\ref{ms:conj-main}\ref{ms:main-ii}, with
$c_{\cA,Q}=a_{\cA,Q}$. If $\ell(\KK)=0$, then $\gamma(\KK)=0$, and the
density has the finite positive limit $a_{\cA,Q}$ at zero by the same
part; if $\ell(\KK)>0$, it is unbounded near zero. Finally,
$\ell(\KK)=0$ means $m(\KK)=1$, that is, the interval $[0,\bC^n]$ is
complemented.
\end{proof}

By Theorem~\ref{ms:conj-main}\ref{ms:main-iii} and
\eqref{eq:ell-identification}, $\ell(\KK)=0$ if and only if $\KK$ is
LR-semisimple. Thus a full coefficient space is LR-semisimple if and
only if its lattice of tight subspaces is complemented, as stated
after Theorem~\ref{intro:thm-classification}.

\begin{proof}[Proof of Corollary~\ref{intro:cor-lattice}]
The first assertion of (i) is the last assertion of
Theorem~\ref{thm:tight-lattice-exponent}. For
$P\in\GL_n(\bC)$ and a subspace $V$ we have
\[
   (P\KK P^*)V=P\bigl(\KK(P^*V)\bigr),
\]
so $V$ is tight for $P\KK P^*$ if and only if $P^*V$ is tight for
$\KK$. Thus $V\mapsto P^*V$ is an order isomorphism of the two tight
lattices, and $\gamma(P\KK P^*)=\gamma(\KK)$. Part (ii) is
Corollary~\ref{ms:coro-special} below, whose statement does not
involve the dimensions of the tight subspaces.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:thm-lojasiewicz}]
By \eqref{eq:ell-identification}, the integer $\ell(\KK)$ is the
integer $\ell$ of Corollary~\ref{cor:lojasiewicz-infinity}. The
inequality is \eqref{eq:lojasiewicz-infinity}, and the optimality of
the power is Proposition~\ref{prop:lojasiewicz-sharp}.
\end{proof}

Theorem~\ref{intro:thm-loewy} is proved in Section~\ref{sec:loewy}.

%===================================
\subsection{Special values and examples}%S7.4
\label{sec:examples}
%===================================

Theorem~\ref{thm:tight-lattice-exponent} gives the exponent at
once when the tight subspaces form a single chain.

\begin{coro}[Special values]
\label{ms:coro-special}
Let $\mathcal K\subseteq\operatorname{Herm}_n(\mathbb C)$
be full, and suppose that all tight subspaces of $\mathcal K$ are
linearly ordered by inclusion, with exactly $p$ nonzero
proper members. Then
\begin{equation*}
   \ell(\mathcal K)=p,
   \qquad
   T_{\max}(\mathcal K)=\frac{2}{p+2},
   \qquad
   \gamma(\mathcal K)=\frac{p}{p+2}.
\end{equation*}
In particular, if $\mathcal K$ has a unique nonzero proper tight
subspace, then $\gamma(\mathcal K)=1/3$.
\end{coro}

\begin{proof}
Let
\begin{equation*}
   0=V_0\subsetneq V_1\subsetneq\cdots\subsetneq V_{p+1}
     =\mathbb C^n
\end{equation*}
be the list of all tight subspaces; the subspaces $0$ and
$\mathbb C^n$ are tight because $\mathcal K$ is full. An interval
$[V_i,V_j]$ of the tight lattice consists of the subspaces $V_k$
with $i\le k\le j$. If $j=i+1$, it has two elements and is
complemented. If $j\ge i+2$, the subspace $V_{i+1}$ has no
complement in it: a complement $Y$ is one of the $V_k$ and is
therefore comparable with $V_{i+1}$, so that either
$V_{i+1}+Y=V_{i+1}\ne V_j$ or $V_{i+1}\cap Y=V_{i+1}\ne V_i$.

Consequently a tight filtration with complemented successive
intervals contains every $V_k$, and the filtration displayed above
is the only one. In the notation of
Theorem~\ref{thm:tight-lattice-exponent}, $m(\mathcal K)=p+1$,
and that theorem gives
\begin{equation*}
   \ell(\mathcal K)=m(\mathcal K)-1=p,
   \qquad
   T_{\max}(\mathcal K)=\frac{2}{p+2}.
\end{equation*}
The value of $\gamma(\mathcal K)$ follows from \eqref{eq:ell-identification}.
\end{proof}

\begin{example}[The pencil of the introduction]
\label{ex:intro-pencil}
Let $n\ge2$, and let
$\KK=\operatorname{span}_{\bR}\{F_n,H_n\}$ with
\begin{equation*}
   (F_n)_{ij}=\delta_{i+j,n+1},
   \qquad
   (H_n)_{ij}=\delta_{i+j,n+2}.
\end{equation*}
Since $F_n$ is invertible, $\KK$ is full, and a subspace $V$ is
tight if and only if $H_nV\subseteq F_nV$, that is, if and only
if $V$ is invariant under $F_n^{-1}H_n=F_nH_n$. This matrix sends
$e_{k+1}$ to $e_k$ for $1\le k<n$ and $e_1$ to zero. It is a
single nilpotent Jordan block, so its invariant subspaces are
$\operatorname{span}\{e_1,\ldots,e_k\}$, $0\le k\le n$.
The tight subspaces are therefore linearly ordered, with $n-1$
nonzero proper members, and Corollary~\ref{ms:coro-special} gives
\begin{equation*}
   T_{\max}(\KK)=\frac{2}{n+1},
   \qquad
   \gamma=\frac{n-1}{n+1}.
\end{equation*}
By Theorem~\ref{ms:conj-main}, the density of $S_{\cA,Q}$ is
asymptotic to $a_{\cA,Q}|x|^{-(n-1)/(n+1)}$ at zero for every
basis $\cA$ of $\KK$ and every covariance $Q$; the matrix
semicircle of the introduction is the case
$\cA=(\sigma_1F_n,\sigma_2H_n)$, $Q=I$.
Thus the largest value $\ell=n-1$ allowed by
Theorem~\ref{ms:conj-main}\ref{ms:main-iii} occurs in every
dimension $n\ge2$, and
Corollary~\ref{cor:lojasiewicz-infinity} holds for this pencil
with the power $2/(n-1)$.

An explicit family of congruences attains this power. Take the
pencil $\cA=(\sigma_1F_n,\sigma_2H_n)$ and put, for $0<t<1$,
\begin{equation*}
   g_t=\operatorname{diag}(t^{a_1},\ldots,t^{a_n}),
   \qquad
   a_i=i-\frac{n+1}{2}.
\end{equation*}
Then $\det g_t=1$. Since $a_i+a_j$ equals $0$ when $i+j=n+1$ and
$1$ when $i+j=n+2$,
\begin{equation*}
   g_tF_ng_t=F_n,
   \qquad
   g_tH_ng_t=tH_n.
\end{equation*}
The coordinate flag $(\operatorname{span}\{e_1,\ldots,e_j\})_{j=0}^n$
is an admissible chain with graded pencil $(\sigma_1F_n,0)$, and
$\sigma_1^{-1}I$ is a symmetric DS normalizer of this graded pencil.
Hence $\nu=n\sigma_1^2$ by Lemma~\ref{co:lem-capacity}, and
\begin{equation*}
   N(g_t\cdot\cA)-\nu=(n-1)\sigma_2^2\,t^2,
   \qquad
   \Tr(g_tg_t^*)=\sum_{i=1}^nt^{2a_i}\sim t^{-(n-1)}
   \quad(t\downarrow0).
\end{equation*}
Consequently,
\begin{equation*}
   \lim_{t\downarrow0}
   \bigl(N(g_t\cdot\cA)-\nu\bigr)
   \bigl(\Tr(g_tg_t^*)\bigr)^{2/(n-1)}
   =(n-1)\sigma_2^2 ,
\end{equation*}
while for every $q<2/(n-1)$ the same product with the power $q$
tends to zero. The two terms $t^2$ and $ut^{-(n-1)}$ of the
regularized energy balance at $t\asymp u^{1/(n+1)}$, which gives the
rate $u^{2/(n+1)}$ of Theorem~\ref{thm:main}.
\end{example}

\subsubsection*{Coefficient spaces defined by prescribed zeros}

Fix a symmetric set $Z\subseteq\{1,\ldots,n\}^2$. We allow a
Hermitian matrix to have nonzero entries only in the positions
$(i,j)\in Z$. For example, when $n=2$ and
$Z=\{(1,2),(2,1),(2,2)\}$, the resulting space consists of
all matrices of the form
\[
   \begin{pmatrix}
      0 & z\\
      \overline z & t
   \end{pmatrix},
   \qquad z\in\mathbb C,\quad t\in\mathbb R.
\]
Here only the $(1,1)$ entry is required to vanish.

We call $Z$ the \emph{support pattern} and write
\[
   \mathcal K_Z
   =\{A\in\operatorname{Herm}_n(\mathbb C):
                        A_{ij}=0 \text{ whenever } (i,j)\notin Z\}.
\]
Thus $\mathcal K_Z$ contains every Hermitian matrix allowed by
the pattern. When $\mathcal K_Z$ is full, its singularity exponent
can be read from a graph constructed directly from $Z$.

To construct the graph, take one vertex for each column and one
for each row. Join column $j$ to row $i$ whenever $(i,j)\in Z$.
For a set $J$ of columns, let $N(J)$ denote the set of adjacent
rows and write $\mathbb C^J=\operatorname{span}\{e_j:j\in J\}$.

Suppose the bipartite graph of $Z$ has a perfect matching.
Write $\pi(k)$ for the row matched to column $k$, and label this
pair by $k$. Orient every edge from its column to its row, then
contract each matched pair to a single vertex. In the resulting
directed graph $D_\pi$, the entry in row $\pi(k)$ and column $j$
gives the arrow
\[
   j\longrightarrow k
   \qquad\Longleftrightarrow\qquad
   (\pi(k),j)\in Z.
\]
Each matching edge becomes a loop. We omit these loops in the
drawing, since they do not affect reachability.

For the $2\times2$ example above, column $1$ can only be matched
to row $2$, so column $2$ is matched to row $1$. The remaining
edge, from column $2$ to row $2$, therefore goes from pair $2$
to pair $1$.

\begin{center}
\begin{tikzpicture}[
   vertex/.style={circle,draw,minimum size=6mm,inner sep=0pt},
   matching/.style={double,double distance=1pt},
   >=stealth
]
   \node at (0,1.65) {column};
   \node at (2,1.65) {row};
   \node[vertex] (c1) at (0,1) {1};
   \node[vertex] (c2) at (0,0) {2};
   \node[vertex] (r2) at (2,1) {2};
   \node[vertex] (r1) at (2,0) {1};

   \draw[matching] (c1) -- (r2);
   \draw[matching] (c2) -- (r1);
   \draw[->] (c2) -- (r2);

   \node at (3.5,0.5) {$\Longrightarrow$};

   \node at (5.5,1.65) {matched pairs};
   \node[vertex] (p2) at (4.8,0.5) {2};
   \node[vertex] (p1) at (6.2,0.5) {1};
   \draw[->] (p2) -- (p1);
\end{tikzpicture}

\small The double lines mark the matching.
\end{center}

Thus $\{1\}$ is closed under the arrows, whereas $\{2\}$ is not.
This agrees with the matrix picture: the first column reaches
only row $2$, while the second column reaches both rows.

\begin{propo}[Support patterns]
\label{prop:support-pattern}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=3pt]
\item\label{sp:full}
   The space $\KK_Z$ is full if and only if the support graph has
   a perfect matching. Equivalently, $|N(J)|\geq |J|$ for every
   set $J$ of columns.

\item\label{sp:tight}
   Suppose $\KK_Z$ is full. Its tight subspaces are precisely
   the coordinate subspaces $\bC^J$ with $|N(J)|=|J|$.
   For any perfect matching $\pi$, these are exactly the sets $J$
   for which every arrow of $D_\pi$ starting in $J$ also ends in $J$.

\item\label{sp:ell}
   Contract each strongly connected component of $D_\pi$ to a
   single vertex and discard the loops. In the resulting acyclic
   graph, choose a directed path with as many vertices as possible.
   If this path has $h$ vertices, then
   \[
      m(\KK_Z)=h,\qquad \ell(\KK_Z)=h-1.
   \]
   Thus $m(\KK_Z)$ counts the components visited by a longest
   directed path, and $\ell(\KK_Z)$ counts its edges.
   A single vertex is allowed as a path with zero edges.
\end{enumerate}
\end{propo}

\begin{proof}
\emph{Images and tight subspaces.}
For a subspace $V\subseteq\bC^n$, let $J=\operatorname{supp}V$
be the set of coordinates that occur with a nonzero entry in
some vector of $V$. We claim that
\begin{equation}\label{eq:support-image}
   \KK_Z V=\bC^{N(J)}.
\end{equation}
The inclusion from left to right follows from the support
restriction. For the reverse inclusion, take $i\in N(J)$.
Choose $j\in J$ with $(i,j)\in Z$, and choose $v\in V$ with
$v_j\neq0$. Since $Z$ is symmetric, the matrix unit $E_{ij}$
belongs to the complex span of $\KK_Z$. 
Hence
$E_{ij}v=v_j e_i$ belongs to $\KK_Z V$, giving the claim.
(Indeed
$
(\operatorname{span}_{\mathbb C}\KK_Z)V=\mathcal K_ZV,
$
as complex scalars can be absorbed into the vectors of $V$, since $\lambda Av=A(\lambda v)$.)

Applying \eqref{eq:support-image} to $V=\bC^J$ shows that
fullness requires $|N(J)|\geq|J|$ for every $J$. Conversely,
under these inequalities every subspace $V$ satisfies
\[
   \dim V\leq |J|\leq |N(J)|=\dim\KK_Z V,
   \qquad J=\operatorname{supp}V.
\]
This proves fullness, and Hall's marriage theorem gives the
perfect matching criterion in~\ref{sp:full}.

The same display identifies the tight subspaces. Equality at the
two ends forces equality at both steps. Since $V\subseteq\bC^J$,
the first equality says $V=\bC^J$, and the second says
$|N(J)|=|J|$.

\smallskip
\noindent\emph{What the matching records.}
For each $j\in J$, its matched row $\pi(j)$ already lies in
$N(J)$. Thus $J$ reaches at least the $|J|$ rows in $\pi(J)$.
It is tight precisely when it reaches no further row. In the
directed graph, reaching a row outside $\pi(J)$ means following
an arrow from $J$ to a vertex outside $J$. This proves~\ref{sp:tight}.

\smallskip
\noindent\emph{Counting the layers.}
A set closed under outgoing arrows contains every vertex
reachable from any of its members. In particular, it contains
either all or none of each strongly connected component.
Order the components by reachability: $C\leq C'$ if there is a
directed path from $C$ to $C'$. This is a partial order, since the
contracted graph is acyclic.
Thus the tight lattice is the lattice of \emph{up-sets} of the
component poset $\mathcal P$: a set containing $C$ must also
contain every $C'\geq C$.

Consider two up-sets $I\subseteq J$. Removing $I$ identifies
the interval $[I,J]$ with the up-sets of the induced poset
$J\setminus I$. This interval is complemented precisely when
$J\setminus I$ is an antichain. Indeed, in an antichain every
subset and its complement are up-sets. Conversely, if
$C<C'$ in $J\setminus I$, the up-set generated by $C'$ contains
$C'$ but omits $C$. Its set-theoretic complement, the only
possible lattice complement, contains $C$ but omits $C'$,
so it is not an up-set.

We seek the shortest filtration by up-sets
\[
   \varnothing=J_0\subsetneq J_1\subsetneq\cdots
   \subsetneq J_m=\mathcal P
\]
with complemented successive intervals. Call
$L_k=J_k\setminus J_{k-1}$ the $k$th layer: it consists of the
components added at step $k$. By the preceding paragraph,
$[J_{k-1},J_k]$ is complemented exactly when $L_k$ is an
antichain.

Let $h$ be the maximum number of vertices visited by a single
directed path in the graph obtained by contracting the strongly
connected components. The vertices along such a path are pairwise
comparable in the reachability order. Since each layer
$J_k\setminus J_{k-1}$ is an antichain, these $h$ vertices must
belong to $h$ distinct layers. Hence $m\geq h$.

To construct a filtration with $h$ layers, let $d(C)$ be the
largest number of components in a chain starting at $C$.
A chain lies on a directed path: concatenate paths between
consecutive members; acyclicity prevents repeated vertices.
Hence $d(C)\leq h$ for every $C$.
A maximal component has $d(C)=1$. More generally, if $C<C'$,
then $d(C)\geq 1+d(C')$, since we can prepend $C$ to any chain
starting at $C'$. Thus
\begin{align*}
   J_k&=\{C:d(C)\leq k\}
   \qquad\text{is an up-set, and}\\
   L_k&=\{C:d(C)=k\}
   \qquad\text{is an antichain.}
\end{align*}
Along the $h$ components of a longest path the values of $d$
decrease strictly from $h$ to $1$, so every layer occurs. This gives
the required filtration and proves $m(\mathcal K_Z)=h$.
Consequently $\ell(\KK_Z)=m(\KK_Z)-1=h-1$, which is the number of
edges of a longest path, as asserted in~\ref{sp:ell}.
\end{proof}

\begin{remark}[Variance profiles]
\label{rem:variance-profiles}
Let $(s_{ij})$ be a symmetric nonnegative variance profile with
$Z=\{(i,j):s_{ij}>0\}$. The vector Dyson equation for this profile arises
from the following Hermitian basis of $\KK_Z$ with identity
covariance. For each $s_{ii}>0$ take $\sqrt{s_{ii}}E_{ii}$, and
for each $i<j$ with $s_{ij}>0$ take the two matrices
\[
   \sqrt{s_{ij}/2}\,(E_{ij}+E_{ji}),
   \qquad
   \mathrm{i}\sqrt{s_{ij}/2}\,(E_{ij}-E_{ji}).
\]
Their covariance map is diagonal-valued:
\[
   \eta(W)=\sum_{i,j}s_{ij}W_{jj}E_{ii}.
\]
Hence the Dyson solution $G(z)$ is diagonal, and
$m_i(z)=-G_{ii}(z)$ satisfies the vector Dyson equation
\[
   -\frac{1}{m_i(z)}=z+\sum_j s_{ij}m_j(z).
\]
The real symmetric model in \cite{kruger_renfrew2025} has the
same covariance map on diagonal matrices, so uniqueness of the
Dyson solution gives the same spectral law.

The profile \emph{has support} in the sense of
\cite{kruger_renfrew2025} precisely when its bipartite graph
has a perfect matching, equivalently when $\KK_Z$ is full
(Proposition~\ref{prop:support-pattern}\ref{sp:full}).
In this case let $k$ be the maximum number of edges on a directed
path after contracting the strongly connected components of
$D_\pi$. By Proposition~\ref{prop:support-pattern}\ref{sp:ell},
$\ell(\KK_Z)=k$. This recovers the exponent $k/(k+2)$ of
\cite[Theorem~2.8]{kruger_renfrew2025}: choosing the matching
within the fully indecomposable blocks of their normal form
identifies those blocks with our components and their relation
$\lhd$ with the arrows between components.
The two integers agree in any case, because both theorems give the
exponent of the same density; the identification of the blocks
explains why.
Theorem~\ref{intro:thm-classification} gives the same exponent
for every basis of $\KK_Z$ and every positive definite covariance.

For the staircase pattern $i+j\in\{n+1,n+2\}$, the matching
$\pi(j)=n+1-j$ gives the directed path
$n\to n-1\to\cdots\to1$ after loops are removed. Thus $k=n-1$
and the density exponent is $(n-1)/(n+1)$
\citep{kolupaiev2021}. Example~\ref{ex:intro-pencil} attains the
same exponent on the two-dimensional coefficient space
$\operatorname{span}_{\mathbb R}\{F_n,H_n\}\subseteq\KK_Z$.
\end{remark}

%==============================================================
\section{Amplification and computation}
\label{sec:amplification}
%==============================================================

Amplification introduces new matrix coefficients and new semicircular
variables. For the standard amplified covariance, its effect on the
scalar distribution is an explicit dilation. For an arbitrary positive
definite covariance, its singularity exponent remains unchanged. %

Throughout, scalar distributions use the normalized matrix trace
$\operatorname{tr}_d=d^{-1}\operatorname{Tr}$, whereas
$\operatorname{Tr}$ and partial traces below are unnormalized.

%--------------------------------------------------------------
\subsection{The amplified coefficient space}
%--------------------------------------------------------------

\begin{defi}[Amplified Kraus space]
\label{ai:def-amp}
Let $\mathcal K\subseteq\operatorname{Herm}_n(\mathbb C)$ be a real
coefficient space and write
$\mathcal K_{\mathbb C}=\mathcal K+i\mathcal K$.
For $m\ge1$, define
\begin{equation*}
\begin{aligned}
   M_m(\mathcal K)
   &:=\operatorname{Herm}_{mn}(\mathbb C)
       \cap\bigl(M_m(\mathbb C)\otimes\mathcal K_{\mathbb C}\bigr)\\
   &=\operatorname{Herm}_m(\mathbb C)
       \otimes_{\mathbb R}\mathcal K.
\end{aligned}
\end{equation*}
If $\mathcal A=(A_1,\ldots,A_r)$ is a basis of $\mathcal K$ and
$(X_\alpha)_{\alpha=1}^{m^2}$ is a basis of
$\operatorname{Herm}_m(\mathbb C)$, then
$(X_\alpha\otimes A_i)_{\alpha,i}$ is a basis of
$M_m(\mathcal K)$.
\end{defi}

This is different from the repeated-copy space
$I_m\otimes\mathcal K$.
The latter gives $I_m\otimes S$, with the same scalar law as $S$;
the full space $M_m(\mathcal K)$ also includes off-diagonal matrix
coefficients and has real dimension $m^2r$.

\begin{lemma}[Amplification preserves fullness]
\label{ai:lem-amp-full}
If $\mathcal K$ is full, then $M_m(\mathcal K)$ is full.
\end{lemma}

\begin{proof}
For a complex subspace
$V\subseteq\mathbb C^m\otimes\mathbb C^n$, put
\begin{equation}\label{ai:eq-shadow}
   \widehat V
   :=\sum_{p=1}^m(e_p^*\otimes I_n)V
   \subseteq\mathbb C^n.
\end{equation}
Then $V\subseteq\mathbb C^m\otimes\widehat V$.
Allowing coefficient matrices to range over their complex span does
not change the complex span of their images of $V$.
Since the complex span of $M_m(\mathcal K)$ is generated by
$e_{pq}\otimes A$, with $A\in\mathcal K$, we have
\begin{equation}\label{ai:eq-KmV}
   M_m(\mathcal K)V
   =\mathbb C^m\otimes\mathcal K\widehat V.
\end{equation}
Indeed,
$(e_{pq}\otimes A)v=e_p\otimes A(e_q^*\otimes I_n)v$.
Fullness of $\mathcal K$ now gives
\begin{equation*}
   \dim M_m(\mathcal K)V
   =m\dim\mathcal K\widehat V
   \ge m\dim\widehat V
   \ge\dim V.
\end{equation*}
\end{proof}

%--------------------------------------------------------------
\subsection{Standard amplification: an exact dilation}
%--------------------------------------------------------------

Fix the following orthonormal basis for the unnormalized trace form
$\operatorname{Tr}(XY)$ on $\operatorname{Herm}_m(\mathbb C)$:
\begin{equation}\label{ai:eq-std-basis}
   e_{pp}\quad(1\le p\le m),\qquad
   \frac{e_{pq}+e_{qp}}{\sqrt2},\quad
   \frac{i(e_{pq}-e_{qp})}{\sqrt2}
   \quad(1\le p<q\le m).
\end{equation}
Denote these matrices by $(X_\alpha)_{\alpha=1}^{m^2}$.
For free standard semicircular families $(s_i)$ and
$(s_{\alpha i})$, let
\begin{equation*}
   S=\sum_{i=1}^r A_i\otimes s_i,
   \qquad
   S^{(m)}
   =\sum_{\alpha=1}^{m^2}\sum_{i=1}^r
       X_\alpha\otimes A_i\otimes s_{\alpha i}.
\end{equation*}
We call $S^{(m)}$ the \emph{standard amplification} associated with
$\mathcal A$. The variables within each displayed family are free;
no relation between the two families is needed.

\begin{propo}[Law of the standard amplification]
\label{ai:prop-amp-law}
For every Hermitian tuple $\mathcal A$, not necessarily full,
\begin{equation}\label{ai:eq-amp-law}
   G_{S^{(m)}}(z)
   =I_m\otimes m^{-1/2}G_S(z/\sqrt m),
   \qquad \operatorname{Im}z>0.
\end{equation}
Consequently $S^{(m)}$ has the same scalar law as $\sqrt m\,S$.
Whenever $\mu_S$ has a density on a neighborhood of zero,
\begin{equation}\label{ai:eq-amp-density}
   f_{S^{(m)}}(x)=m^{-1/2}f_S(x/\sqrt m)
\end{equation}
on a correspondingly scaled neighborhood, for compatible
representatives of the densities.
\end{propo}

\begin{proof}
Write $\eta_{\mathcal A}(W)=\sum_iA_iWA_i$.
The basis \eqref{ai:eq-std-basis} satisfies, for every
$Y\in M_m(\mathbb C)$,
\begin{equation*}
\begin{aligned}
   \sum_\alpha X_\alpha YX_\alpha
   &=\sum_p e_{pp}Ye_{pp}
      +\sum_{p<q}(e_{pq}Ye_{qp}+e_{qp}Ye_{pq})\\
   &=\operatorname{Tr}(Y)I_m.
\end{aligned}
\end{equation*}
For a block matrix $W=(W_{pq})_{p,q=1}^m$, it follows that
\begin{equation}\label{ai:eq-eta-amp}
\begin{gathered}
   \eta^{(m)}(W)
   :=\sum_{\alpha,i}
       (X_\alpha\otimes A_i)W(X_\alpha\otimes A_i)
   =I_m\otimes\eta_{\mathcal A}(\operatorname{Tr}_mW),\\
   \operatorname{Tr}_mW:=\sum_{p=1}^mW_{pp}.
\end{gathered}
\end{equation}

Put $g(z)=m^{-1/2}G_S(z/\sqrt m)$.
The Dyson equation for $G_S$ gives
\begin{equation*}
   g(z)^{-1}=zI_n-m\eta_{\mathcal A}(g(z)).
\end{equation*}
Since $\operatorname{Tr}_m(I_m\otimes g)=mg$,
identity \eqref{ai:eq-eta-amp} shows that
$I_m\otimes g(z)$ solves the Dyson equation for $S^{(m)}$.
It is analytic for $\operatorname{Im}z>0$, has strictly negative
imaginary part, and satisfies
$z(I_m\otimes g(z))\to I_{mn}$ at infinity.
Uniqueness of the Cauchy-transform solution proves
\eqref{ai:eq-amp-law}.

Applying
$\operatorname{tr}_{mn}
 =\operatorname{tr}_m\otimes\operatorname{tr}_n$
identifies the scalar Cauchy transform with that of
$\sqrt m\,S$. This proves the equality of laws and the
density formula.
\end{proof}

In particular, if $f_S(x)\sim a|x|^{-\gamma}$ at zero, then
\begin{equation*}
   f_{S^{(m)}}(x)
   \sim a\,m^{(\gamma-1)/2}|x|^{-\gamma}.
\end{equation*}
Thus standard amplification preserves the exponent without using
the main theorem. Dividing $S^{(m)}$ by $\sqrt m$ preserves the
entire scalar law.

%--------------------------------------------------------------
\subsection{Arbitrary amplified covariances}
%--------------------------------------------------------------

For a general positive definite covariance on $M_m(\mathcal K)$,
formula \eqref{ai:eq-eta-amp} need not hold, and the resulting law
need not be a dilation of the original law.
The exponent nevertheless remains unchanged.

\begin{coro}[Amplification invariance]
\label{ai:cor-amp}
Let $\mathcal K\subseteq\operatorname{Herm}_n(\mathbb C)$ be full,
with $r=\dim_{\mathbb R}\mathcal K$, and let $m\ge1$.
Then
\begin{equation}\label{ai:eq-Tmax-amp}
   T_{\max}(M_m(\mathcal K))=T_{\max}(\mathcal K).
\end{equation}
More explicitly, let $\mathcal A$ be any basis of $\mathcal K$,
$\mathcal C$ any basis of $M_m(\mathcal K)$, and
\begin{equation*}
   Q\in\operatorname{Sym}_{++}(r),\qquad
   \widetilde Q\in\operatorname{Sym}_{++}(m^2r).
\end{equation*}
The scalar distributions of $S_{\mathcal A,Q}$ and
$S_{\mathcal C,\widetilde Q}$ have the same singularity exponent
\begin{equation*}
   \gamma=1-T_{\max}(\mathcal K).
\end{equation*}
Their leading density coefficients need not agree.
\end{coro}

\begin{proof}
By Lemma~\ref{ai:lem-amp-full}, the amplified space is full.
Choose any basis $\mathcal A$ of $\mathcal K$ and first use
identity covariances for $\mathcal A$ and its standard
amplification.
By Proposition~\ref{ai:prop-amp-law}, their laws differ only by
dilation by $\sqrt m$, so their singularity exponents are equal.
Theorem~\ref{ms:conj-main}, applied to these two full coefficient
spaces, identifies those exponents with
$1-T_{\max}(\mathcal K)$ and
$1-T_{\max}(M_m(\mathcal K))$, respectively.
This proves \eqref{ai:eq-Tmax-amp}.

The basis and covariance independence in the same theorem
then proves the assertion for arbitrary
$\mathcal A,Q,\mathcal C$, and $\widetilde Q$.
\end{proof}

The positive definiteness of $\widetilde Q$ ensures that no
coefficient direction is lost.
The conclusion does not extend automatically to singular
covariances, which may restrict the effective coefficient space
to a proper subspace of $M_m(\mathcal K)$.

%===============================================
\subsection{The exponent as a Loewy length}
\label{sec:loewy}
%====================================================

Let $E$ be a finite-dimensional algebra over $\mathbb C$ with
Jacobson radical $J=\operatorname{rad}E$, and let $M$ be a
finite-dimensional $E$-module. Recall that $J$ is a nilpotent ideal
and that $M$ is semisimple if and only if $JM=0$; see, for example,
\cite[Chapter~I]{assem_simson_skowronski2006}. The \emph{Loewy
length} of $M$ is the least integer $q\geq 0$ such that $J^qM=0$
\cite[Section~V.1]{assem_simson_skowronski2006}.
Since $J$ is nilpotent, $J^{k+1}M=J^kM$ forces $J^kM=0$, so the
radical filtration
\[
   M\supsetneq JM\supsetneq\cdots\supsetneq J^qM=0
\]
has exactly $q$ steps, and each of its successive quotients is
semisimple.

\begin{propo}[The exponent as a Loewy length]
\label{prop:loewy-length}
Let $\mathcal K\subseteq\operatorname{Herm}_n(\mathbb C)$ be a full
coefficient space with basis $A_1,\ldots,A_r$, and suppose that its
complex span $S=\operatorname{span}_{\mathbb C}\{A_1,\ldots,A_r\}$
contains an invertible matrix $B$. Put $V=\mathbb C^n$ and
\[
   E=\operatorname{alg}_{\mathbb C}
      (I,B^{-1}A_1,\ldots,B^{-1}A_r)
      \subseteq \operatorname{End}_{\mathbb C}(V),
   \qquad J=\operatorname{rad}E.
\]
Then the tight subspaces of $\mathcal K$ are precisely the
$E$-submodules of $V$, and
\begin{equation}\label{eq:exponent-loewy-length}
   \ell(\mathcal K)+1=\min\{q\geq 1:J^qV=0\}.
\end{equation}
That is, $\ell(\mathcal K)+1$ is the Loewy length of the $E$-module
$V$.
\end{propo}

\begin{proof}
For a complex subspace $U\subseteq V$, write
$SU=\sum_{i=1}^r A_iU$; this is the space $\mathcal K U$.
Since $BU\subseteq SU$ and $\dim BU=\dim U$, a subspace $U$ is
tight if and only if $SU=BU$. This is equivalent to
$B^{-1}A_iU\subseteq U$ for every $i$. Thus the tight subspaces
are precisely the $E$-submodules of $V$.

For $E$-submodules $U\subseteq W$, the interval $[U,W]$ is
isomorphic to the submodule lattice of $W/U$. It is complemented
if and only if $W/U$ is semisimple, or equivalently if
$JW\subseteq U$.
By the definition of $\ell(\mathcal K)$ in
Theorem~\ref{thm:tight-lattice-exponent}, $\ell(\mathcal K)+1$
is the least number of successive quotients in a tight filtration
with complemented intervals. For any such filtration
$0=V_0\subsetneq\cdots\subsetneq V_m=V$, we have
$JV_j\subseteq V_{j-1}$ for every $j$, whence $J^mV=0$.
Conversely, if $q$ is the least integer with $J^qV=0$, the
radical filtration
\[
   V\supsetneq JV\supsetneq\cdots\supsetneq J^qV=0
\]
has $q$ semisimple successive quotients. This proves
\eqref{eq:exponent-loewy-length}.
\end{proof}

\begin{example}[Binary pencils]
\label{ex:loewy-binary}
Let $\mathcal K=\operatorname{span}_{\mathbb R}\{A_1,A_2\}$ be
full, and suppose that $B=b_1A_1+b_2A_2$ is invertible for some
$b_1,b_2\in\mathbb C$. Exchanging $A_1$ and $A_2$ if necessary, we
may assume that $b_1\ne0$. Put $M=B^{-1}A_2$. Since
$b_1B^{-1}A_1+b_2M=I$, the algebra of
Proposition~\ref{prop:loewy-length} is $E=\mathbb C[M]$. Its
radical is generated by $p(M)$, where $p(x)=\prod_\lambda(x-\lambda)$
is the product over the distinct eigenvalues of $M$, and
$p(M)^q=0$ if and only if $q$ is at least the size $k$ of the
largest Jordan block of $M$. Hence the Loewy length of
$\mathbb C^n$ is $k$, and
\[
   \ell(\mathcal K)=k-1,
   \qquad
   \gamma=\frac{k-1}{k+1}.
\]
For the pencil of the introduction, $B=F_n$ and $M=F_nH_n$ is a
single nilpotent Jordan block of size $n$, which gives
$\ell(\mathcal K)=n-1$ again; see Example~\ref{ex:intro-pencil}.
Compare \cite[Theorem~A and Remark~6.3]{kargin2026binary}.
\end{example}

\subsubsection*{Matrix evaluations}
When the complex span of $\mathcal K$ contains no invertible matrix,
Proposition~\ref{prop:loewy-length} is applied to an amplification of
$\mathcal K$. Let $A_1,\ldots,A_r\in M_n(\mathbb C)$, and write
\[
   A(x)=\sum_{i=1}^r x_i A_i,
   \qquad
   S=\operatorname{span}_{\mathbb C}\{A_1,\ldots,A_r\}.
\]
For $d\geq 1$, a \emph{matrix evaluation of size $d$} means choosing
matrices $T_1,\ldots,T_r\in M_d(\mathbb C)$ and forming
\[
   A(T)=\sum_{i=1}^r T_i\otimes A_i\in M_{dn}(\mathbb C).
\]
In block form, its $(p,q)$ block is $\sum_i (T_i)_{pq}A_i$.
Thus the set of all size-$d$ evaluations is the space of $d\times d$
block matrices with blocks in $S$, namely $M_d(\mathbb C)\otimes S$.
This space is called the \emph{$d$-fold blow-up} of $S$. For a
Hermitian coefficient space $\mathcal K$ with complex span $S$, it is
the complex span of the amplified space $M_d(\mathcal K)$ of
Definition~\ref{ai:def-amp}.
An evaluation is \emph{invertible} if the matrix $A(T)$ is
invertible. When $d=1$, an invertible evaluation is an invertible
linear combination of the $A_i$.

\begin{lemma}[Invertible evaluations]
\label{lem:invertible-evaluation}
For $A_1,\ldots,A_r\in M_n(\mathbb C)$ with complex span $S$, the
following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\dim SU\ge\dim U$ for every subspace $U\subseteq\mathbb C^n$;
\item the pencil $A(x)$ has an invertible matrix evaluation of some
  size $d\ge1$.
\end{enumerate}
In particular, a Hermitian pencil is full if and only if it has an
invertible matrix evaluation.
\end{lemma}

\begin{proof}
Every evaluation of size $d$ maps $\mathbb C^d\otimes U$ into
$\mathbb C^d\otimes SU$, because
$(T_i\otimes A_i)(x\otimes u)=T_ix\otimes A_iu$. If
$\dim SU<\dim U$ for some $U$, no evaluation is injective. Thus
(ii) implies (i).

Conversely, by \cite[Theorem~1]{FR2004}, for $s<n$ the linear matrix
$A(x)$ has rank at most $s$ over the free skew field if and only if,
after invertible row and column operations over $\mathbb C$, the
matrices $A_1,\ldots,A_r$ have a common zero block of size
$(n-i)\times(n-j)$ with $i+j=s$. If $U$ is the subspace spanned by
the $n-j$ basis vectors that index the columns of such a block, then
$\dim SU\le i$; conversely, a subspace $U$ with
$\dim U-\dim SU\ge n-s$ gives such a block.
Hence the noncommutative rank of $A(x)$, that is, its rank over the
free skew field, equals
\[
   n-\max_{U\subseteq\mathbb C^n}\bigl(\dim U-\dim SU\bigr).
\]
Under (i) the maximum is zero,
so $A(x)$ is invertible over the free skew field. By
\cite[Proposition~7.3]{hrubes_wigderson2015}, this holds if and only
if $A(T)$ is invertible for some $d$ and some
$T_1,\ldots,T_r\in M_d(\mathbb C)$.

For a Hermitian pencil with coefficient space $\mathcal K$ we have
$\mathcal K U=SU$ for every subspace $U$, so (i) is fullness.
\end{proof}

If $n\ge2$ and the pencil has an invertible matrix evaluation, then
it has one of every size $d\ge n-1$
\citep[Theorem~1.8]{DM2017}.

\begin{coro}[The Loewy length for a general full pencil]
\label{cor:loewy-evaluation}
Let $A_1,\ldots,A_r$ be a basis of a full coefficient space
$\mathcal K\subseteq\operatorname{Herm}_n(\mathbb C)$, and let
$B=\sum_{i=1}^rT_i\otimes A_i$ be an invertible matrix evaluation of
size $d$. Put
\[
   E_B=\operatorname{alg}_{\mathbb C}
      \bigl(I,\ B^{-1}(X\otimes A_i):
            X\in M_d(\mathbb C),\ 1\le i\le r\bigr)
      \subseteq\operatorname{End}_{\mathbb C}(\mathbb C^{dn}).
\]
Then $\ell(\mathcal K)+1$ is the Loewy length of the $E_B$-module
$\mathbb C^{dn}$.
\end{coro}

\begin{proof}
The amplified space $M_d(\mathcal K)$ is a full Hermitian coefficient
space in $\operatorname{Herm}_{dn}(\mathbb C)$ by
Lemma~\ref{ai:lem-amp-full}. If $(X_\alpha)$ is a basis of
$\operatorname{Herm}_d(\mathbb C)$, then
$(X_\alpha\otimes A_i)_{\alpha,i}$ is a basis of $M_d(\mathcal K)$,
and its complex span $M_d(\mathbb C)\otimes S$ contains the invertible
matrix $B$. The matrices $X_\alpha$ span $M_d(\mathbb C)$ over
$\mathbb C$, so the algebra generated by $I$ and the matrices
$B^{-1}(X_\alpha\otimes A_i)$ is $E_B$.
Proposition~\ref{prop:loewy-length}, applied to $M_d(\mathcal K)$ and
$B$, therefore shows that $\ell(M_d(\mathcal K))+1$ is the Loewy
length of the $E_B$-module $\mathbb C^{dn}$. Finally,
$T_{\max}(M_d(\mathcal K))=T_{\max}(\mathcal K)$ by
Corollary~\ref{ai:cor-amp}. Since $T_{\max}=2/(\ell+2)$ for both
spaces (Theorem~\ref{thm:tight-lattice-exponent}), this gives
$\ell(M_d(\mathcal K))=\ell(\mathcal K)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:thm-loewy}]
The statement is Corollary~\ref{cor:loewy-evaluation}. An invertible
matrix evaluation exists by Lemma~\ref{lem:invertible-evaluation}.
\end{proof}

%===============================================
\subsection{Polynomial-time computation of the exponent}
\label{sec:polynomial-time}
%====================================================

\begin{theo}
\label{theo:polynomial-time-exponent}
Let $A_1,\ldots,A_r\in M_n(\mathbb Q(i))$ be Hermitian matrices
defining a full pencil, and let
$\mathcal K=\operatorname{span}_{\mathbb R}\{A_1,\ldots,A_r\}$.
There is a deterministic algorithm that computes $\ell(\mathcal K)$
in time polynomial in the total bit length of the input.
\end{theo}

\begin{proof}
Write $S=\operatorname{span}_{\mathbb C}\{A_1,\ldots,A_r\}$.
By Corollary~\ref{cor:loewy-evaluation}, it suffices to construct an
invertible matrix evaluation $B$ of the pencil and to compute the
Loewy length of the $E_B$-module $\mathbb C^{dn}$, both in polynomial
time.

We use the deterministic algorithm of
\cite{ivanyos_qiao_subrahmanyam2018} to find such an evaluation. To apply their bit-complexity bound over
$\mathbb Q$, we explain how to pass from the given matrices over
$\mathbb Q(i)$ to a rational input and recover an evaluation of the
original pencil.

First, the evaluating matrices $T_i$ can be chosen over $\mathbb Q$.
Indeed, fix a size $d$ at which an invertible complex evaluation
exists (Lemma~\ref{lem:invertible-evaluation}). For $d\times d$ matrices $X_i$ of independent commuting
indeterminates, the polynomial
\[
   p(X_1,\ldots,X_r)
      =\det\!\left(\sum_{i=1}^r X_i\otimes A_i\right)
\]
is nonzero, since it is nonzero at the given complex evaluation.
A nonzero polynomial with complex coefficients cannot vanish on all
of $\mathbb Q^{rd^2}$, as follows by induction on the number of
variables from the univariate root bound. Hence $p(T_1,\ldots,T_r)
\ne 0$ for some rational matrices $T_i$.

Next, let $\rho$ replace each entry $a+ib$ by the rational block
\[
   \rho(a+ib)=
   \begin{pmatrix}a&-b\\ b&a\end{pmatrix}.
\]
This is the matrix of multiplication by $a+ib$ in the
$\mathbb Q$-basis $(1,i)$ of $\mathbb Q(i)$. In particular,
$\det\rho(C)=|\det C|^2$ for every square matrix $C$ over
$\mathbb Q(i)$. For rational $T_i$ we have the blockwise identity
\[
   \sum_{i=1}^r T_i\otimes\rho(A_i)
   =\rho\!\left(\sum_{i=1}^r T_i\otimes A_i\right).
\]
Consequently, the same rational tuple $T$ gives an invertible
evaluation on either side whenever it does so on the other.

Thus the rational pencil with coefficients
$\rho(A_1),\ldots,\rho(A_r)$ has an invertible matrix evaluation, and
it is full by Lemma~\ref{lem:invertible-evaluation}.
Applied to this pencil, the algorithm constructs, in polynomial
bit time, a polynomially bounded size $d$ and rational matrices
$T_1,\ldots,T_r$ giving an invertible evaluation
\cite[Theorem~1.5]{ivanyos_qiao_subrahmanyam2018}. Using these
returned matrices with the original coefficients gives the
invertible matrix evaluation
\[
   B=\sum_{i=1}^r T_i\otimes A_i
     \in M_d(\mathbb C)\otimes S
\]
required in Corollary~\ref{cor:loewy-evaluation}.

Write $N=dn$ and $e_{ab}$ for the $d\times d$ matrix units. The
algebra $E_B$ of Corollary~\ref{cor:loewy-evaluation} is generated by
$I_N$ and
\[
   B^{-1}(e_{ab}\otimes A_i),
   \qquad 1\leq a,b\leq d,\quad 1\leq i\leq r.
\]

All remaining steps use exact linear algebra over $\mathbb Q(i)$.
A basis of the generated algebra can be selected from words of
length at most $N^2$ by successively multiplying the current basis
by the generators and retaining linearly independent words.
In characteristic zero the Jacobson radical is the kernel of
the regular trace form
\[
   (x,y)\longmapsto\operatorname{Tr}(L_xL_y),
   \qquad L_x(z)=xz.
\]
This is Dickson's theorem \cite[\S65]{dickson1923}; see also
\cite[p.~156]{friedl_ronyai1985}, where it is used to compute the
radical in polynomial time.
The matrix of this form has entries in $\mathbb Q(i)$, so a basis
of its kernel over $\mathbb Q(i)$ also spans the complex radical.
Starting with $W=\mathbb C^N$, repeatedly replace $W$ by $JW$
until $W=0$. If this takes $q$ steps, the algorithm returns $q-1$.

For the bit bound, the algebra basis consists of products of at
most $N^2$ input generators. After clearing a common denominator,
these products have polynomial bit length. Fraction-free Gaussian
elimination therefore gives a radical basis of polynomial bit
length. At each subsequent step, a basis of $JW$ can be selected
from the products of radical basis matrices with the current basis
vectors. Starting from the standard basis, each retained vector
is consequently a product of at most $N$ radical basis matrices
applied to a standard basis vector, since each nonzero step strictly
decreases dimension. These vectors likewise have polynomial bit
length. The number and size of all linear algebra computations
are polynomial in the input size.
\end{proof}

\appendix
\section{Results from geometric invariant theory}
\label{app:git}

%==============================================================
\subsection{Minimal vectors and closed-orbit degenerations}
\label{app:rs}
%==============================================================

We record the results of Richardson--Slodowy in the form needed
for Hermitian matrix pencils. Throughout this appendix,
\begin{equation*}
   G=\operatorname{SL}_n(\bC),\qquad
   K=\operatorname{SU}(n),\qquad
   V=\operatorname{Herm}_n(\bC)^r,
\end{equation*}
where $G$ is regarded as a real algebraic group, acting by
$\rho(g)v=(gv_i g^*)_{i=1}^r$. We use the real inner product
\begin{equation*}
   \langle v,w\rangle
      =\sum_{i=1}^r\Tr(v_iw_i),
   \qquad
   N(v)=\langle v,v\rangle,
\end{equation*}
and put
\begin{equation*}
   \fp
   =\{a\in M_n(\bC):a=a^*,\ \Tr a=0\}.
\end{equation*}
All orbit closures below are taken in the ordinary Euclidean
topology. A tuple $v\in V$ is \emph{minimal} if
$N(g\cdot v)\ge N(v)$ for every $g\in G$.

These data satisfy the hypotheses used in
\cite[\S3]{richardson_slodowy1990}.
Indeed, congruence is a rational real representation, the inner
product is $K$-invariant, and, for $a\in\fp$,
\begin{equation*}
   d\rho(a)v=(av_i+v_i a)_{i=1}^r,
   \qquad
   \langle d\rho(a)v,w\rangle
      =\langle v,d\rho(a)w\rangle.
\end{equation*}
Thus elements of $\fp$ act by self-adjoint operators, as required.

\begin{theo}[Minimal vectors and closed orbits]
\label{app:rs-minimal}
A tuple $v\in V$ is minimal if and only if the function
$g\mapsto N(g\cdot v)$ is critical at the identity.
Moreover, $G\cdot v$ is closed if and only if it contains a
minimal vector.
If $v$ is minimal, then the minimal vectors in $G\cdot v$ form the
single orbit $K\cdot v$.
\end{theo}

This is the specialization of
\cite[Theorems~4.3 and~4.4, p.~414]{richardson_slodowy1990}
to the representation above.

\begin{theo}[Hermitian degeneration to the closed orbit]
\label{app:rs-degeneration}
For every $v\in V$, the closure $\overline{G\cdot v}$ contains
a unique closed $G$-orbit, denoted by $\cO(v)$.
If $G\cdot v$ is not closed, there exist
$a\in\fp\setminus\{0\}$ and $v_0\in\cO(v)$ such that
\begin{equation*}
   \lim_{t\to+\infty}e^{-ta}\cdot v=v_0.
\end{equation*}
\end{theo}

\begin{proof}[Derivation from Richardson--Slodowy]
The uniqueness of the closed orbit is established in
\cite[\S9.3, p.~425]{richardson_slodowy1990}.
If $G\cdot v$ is not closed,
\cite[Lemma~3.3, pp.~412--413]{richardson_slodowy1990}
provides $a\in\fp$ such that
\begin{equation*}
   v_0=\lim_{s\to-\infty}e^{sa}\cdot v
\end{equation*}
exists and $G\cdot v_0$ is closed.
By uniqueness, $G\cdot v_0=\cO(v)$.
Setting $s=-t$ gives the displayed limit.
Finally $a\ne0$, since otherwise $v_0=v$ and $G\cdot v$
would be closed.
\end{proof}

\begin{remark}
The limiting tuple $v_0$ need not itself be minimal; only its
orbit is asserted to be closed. Also, the theorem supplies
the Hermitian generator for $v$ itself, without a preliminary
change of coordinates. No fullness assumption is part of
this external result.
\end{remark}

\begin{remark}[The left--right action]
\label{app:rs-LR}
Theorems~\ref{app:rs-minimal} and~\ref{app:rs-degeneration} also
hold for the left--right action
\begin{equation*}
   (L,R)\cdot v=(Lv_iR^*)_{i=1}^r,
   \qquad
   (L,R)\in G_{\mathrm{LR}}
     :=\operatorname{SL}_n(\bC)\times\operatorname{SL}_n(\bC),
\end{equation*}
on $M_n(\bC)^r$, with the real inner product
$\langle v,w\rangle=\operatorname{Re}\sum_i\Tr(v_iw_i^*)$, the group
$\operatorname{SU}(n)\times\operatorname{SU}(n)$ in place of $K$,
and the pairs $(a,b)$ of traceless Hermitian matrices in place of
$\fp$. The hypotheses of \cite[\S3]{richardson_slodowy1990} are
verified as above: the group is stable under
$(L,R)\mapsto(L^*,R^*)$, the inner product is invariant under
$\operatorname{SU}(n)\times\operatorname{SU}(n)$, and a pair $(a,b)$
acts by the self-adjoint operator $v\mapsto(av_i+v_ib)_{i=1}^r$.

For this action, the differential of $g\mapsto N(g\cdot v)$ at the
identity, in the direction of a pair $(a,b)$ of traceless matrices,
is
\begin{equation*}
   2\operatorname{Re}\Tr\Bigl(a\sum_iv_iv_i^*\Bigr)
   +2\operatorname{Re}\Tr\Bigl(b^*\sum_iv_i^*v_i\Bigr).
\end{equation*}
Hence $v$ is minimal if and only if $\sum_iv_iv_i^*$ and
$\sum_iv_i^*v_i$ are scalar matrices.
\end{remark}

\begin{propo}[Stabilizer of a minimal vector]
\label{app:rs-stabilizer}
In the congruence representation considered above, let $b$
be minimal and put
\begin{equation*}
\begin{gathered}
   H=\operatorname{Stab}_G(b),
   \qquad
   \mathfrak h=\operatorname{Lie}(H),\\
   K=\operatorname{SU}(n),
   \qquad
   \mathfrak p=\{X=X^*:\operatorname{Tr}X=0\}.
\end{gathered}
\end{equation*}
Then
\begin{equation*}
   H=(H\cap K)\exp(\mathfrak h\cap\mathfrak p).
\end{equation*}
In particular, $H$ is stable under
$h\mapsto(h^*)^{-1}$, and $H^*=H$.
\end{propo}

\noindent\emph{Source.}
The stabilizer formula is the last assertion of
\cite[Theorem~4.3, p.~414]{richardson_slodowy1990}.
Adjoint stability follows immediately from this formula.

%==============================================================
\subsection{Real quotients and slice theorems}
\label{app:real-slices}
%==============================================================

Let $\mathbf G$ be a reductive algebraic group over $\mathbb R$,
and let $\mathbf V$ be a finite-dimensional rational
$\mathbf G$-module over $\mathbb R$. Write
\begin{equation*}
   G=\mathbf G(\mathbb R),
   \qquad
   V=\mathbf V(\mathbb R).
\end{equation*}
Bold letters denote algebraic objects; their groups and spaces
of real points carry the ordinary real topology.
Here $G$ is the full group of real points.

\begin{propo}[Real closed orbits]
\label{app:bremigan-real-orbits}
For every $v\in V$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item
   The orbit $G\cdot v$ is closed in $V$ if and only if
   $\mathbf G(\mathbb C)\cdot v$ is Zariski-closed in
   $\mathbf V(\mathbb C)$.
   In this case each $G$-orbit in the real points of the
   algebraic orbit is both open and closed there.
\item
   The Euclidean closure $\overline{G\cdot v}$ contains
   a unique closed $G$-orbit.
\end{enumerate}
\end{propo}

\noindent\emph{Source.}
\cite[Propositions~5.3--5.4, p.~38]{bremigan1994},
specialized to $k=\mathbb R$.

\begin{definition}[Real topological quotient and saturation]
\label{app:def-real-quotient}
Let $V/\!/_{\mathrm{top}}G$ be the set of closed $G$-orbits
in $V$, and let
\begin{equation*}
   q_G:V\longrightarrow V/\!/_{\mathrm{top}}G
\end{equation*}
assign to $v$ the unique closed orbit in
$\overline{G\cdot v}$.
Give this set the quotient topology for $q_G$.
A subset $U\subseteq V$ is \emph{$G$-saturated} if
\begin{equation*}
   U=q_G^{-1}(q_G(U)).
\end{equation*}
\end{definition}

This is \cite[Definition~5.5, p.~38]{bremigan1994}
in our notation. It is not a definition using the real points
of the algebraic quotient $\mathbf V/\!/\mathbf G$.

\begin{theo}[Algebraic slices in an affine normal space]
\label{app:bremigan-linear-slice}
Let $b\in V$ have Zariski-closed algebraic orbit, and put
$\mathbf H=\operatorname{Stab}_{\mathbf G}(b)$.
The orbit tangent space admits a $\mathbf H$-invariant
linear complement $\mathbf S\subseteq\mathbf V$
defined over $\mathbb R$:
\begin{equation*}
   \mathbf V
   =T_b(\mathbf G\cdot b)\oplus\mathbf S.
\end{equation*}

For any such complement, there exists an affine,
$\mathbf H$-invariant, Zariski-open neighborhood
$\mathbf W\subseteq b+\mathbf S$ of $b$, defined over
$\mathbb R$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item
   The action morphism
   \begin{equation*}
      \alpha:
      \mathbf G\times^{\mathbf H}\mathbf W
      \longrightarrow\mathbf V,
      \qquad
      [g,w]\longmapsto g\cdot w,
   \end{equation*}
   is \'etale, with affine, Zariski-open image
   $\mathbf U$ defined over $\mathbb R$.
   This image is saturated for the algebraic quotient
   $\pi_{\mathbf G}:\mathbf V\to\mathbf V/\!/\mathbf G$.

\item
   The induced morphism
   \begin{equation*}
      \overline\alpha:
      \mathbf W/\!/\mathbf H
      \longrightarrow\mathbf U/\!/\mathbf G
   \end{equation*}
   is \'etale, and the natural morphism
   \begin{equation*}
   \begin{aligned}
      \mathbf G\times^{\mathbf H}\mathbf W
      &\longrightarrow
      (\mathbf W/\!/\mathbf H)
      \times_{\mathbf U/\!/\mathbf G}\mathbf U,\\
      [g,w]&\longmapsto
      \bigl(\pi_{\mathbf H}(w),g\cdot w\bigr)
   \end{aligned}
   \end{equation*}
   is an isomorphism.
   All these morphisms are defined over $\mathbb R$.
\end{enumerate}
\end{theo}

\noindent\emph{Sources.}
This is the representation case of
\cite[Theorem~3.1\textup{(1)--(6)}, Theorem~3.2,
and Remark~3.5, pp.~29--32]{bremigan1994}
at a real point.
Existence of a complement defined over $\mathbb R$ is the
trivial-cocycle case of
\cite[Lemma~3.3]{bremigan1994}.
The freedom to use a prescribed invariant complement is
Theorem~3.1\textup{(6)}; its compatibility with the real
structure is also explicit in Step~3 of the proof of
Theorem~3.2.

\begin{theo}[Real-analytic neighborhood supplied by a slice]
\label{app:bremigan-analytic-slice}
Let $b,\mathbf H,\mathbf W$ be as in
Theorem~\ref{app:bremigan-linear-slice}, and put
\begin{equation*}
   H=\mathbf H(\mathbb R),
   \qquad
   W=\mathbf W(\mathbb R).
\end{equation*}
There exist a $G$-invariant open neighborhood $\Omega$
of $[e,b]$ in $G\times_H W$ and an open $G$-saturated
neighborhood $\mathcal U$ of $b$ in $V$ such that the
natural action map restricts to a $G$-equivariant
real-analytic diffeomorphism
\begin{equation*}
   \alpha_{\mathbb R}|_{\Omega}:
   \Omega\longrightarrow\mathcal U,
   \qquad
   [g,w]\longmapsto g\cdot w.
\end{equation*}
Here saturation is understood in the sense of
Definition~\ref{app:def-real-quotient}, and the real
associated bundle is formed using
\begin{equation*}
   (g,w)\sim(gh^{-1},h\cdot w),
   \qquad h\in H.
\end{equation*}
\end{theo}

\noindent\emph{Source.}
\cite[Theorem~5.9 and its proof, p.~39]{bremigan1994},
specialized to $k=\mathbb R$.
That theorem also gives saturation of the source
neighborhood; only its $G$-invariance is used here.
The proof identifies the isomorphism with the restriction
of the natural action morphism.

\begin{remark}
The space $G\times_H W$ is not being identified with the
entire real locus of
$\mathbf G\times^{\mathbf H}\mathbf W$.
Bremigan's proof of Theorem~5.9 selects the part containing
$[e,b]$, using the decomposition of real points in
Remark~3.6.
Thus the stated real-analytic conclusion should be obtained
from the real-point slice theorem, not from \'etaleness alone.
\end{remark}

%==================================================
\section{Auxiliary facts and technical proofs}
\label{app:technical}
%==================================================

%==================================================
\subsection{The congruence action}
\label{sec:congruence-action}
%=================================================
%------------------------------------------------
\subsubsection*{Minimal pencils and balance}
%------------------------------------------------
A pencil $\cB\in V$ is \emph{minimal} if
$N(g\cdot\cB)\ge N(\cB)$ for every $g\in G$, i.e.\ if it realizes the
minimum of $N$ on its own orbit.

\begin{lemma}[Balance]\label{lem:balance}
A vector $\cB=(B_1,\dots,B_r)\in V$ is a critical point of
$g\mapsto N(g\cdot\cB)$ at $g=e$ if and only if
\begin{equation}\label{eq:balance}
   \sum_{i=1}^{r}B_i^{2}=\lambda I,\qquad \lambda=\frac{N(\cB)}{n}.
\end{equation}
In particular every minimal vector satisfies \eqref{eq:balance}.
\end{lemma}

\begin{proof}
For $Y\in\fg$,
\[
\begin{aligned}
   \frac{d}{dt}\Big|_{t=0}N(e^{tY}\cdot\cB)
   &=2\ip{\cB}{Y\cB+\cB Y^{*}}
   =2\sum_i\bigl(\Tr(B_i^{2}Y)+\Tr(B_i^{2}Y^{*})\bigr)\\
   &=4\Re\Tr(MY),\qquad M:=\sum_iB_i^{2}.
\end{aligned}
\]
This vanishes for all traceless $Y$ and all $iY$ if and only if
$\Tr(MY)=0$ for every traceless $Y$, i.e.\ iff $M$ is scalar.
Taking traces gives $n\lambda=\Tr M=\|\cB\|^{2}$.
\end{proof}

In other words, \eqref{eq:balance} says that
$\lambda^{-1/2}I$ is a doubly stochastic point of the pencil $\cB$:
$\eta_{\cB}(\lambda^{-1/2}I)=(\lambda^{-1/2}I)^{-1}$.
Conversely, if $\hat W\succ0$ is a doubly stochastic point of a pencil
$\cC$, $\eta_{\cC}(\hat W)=\hat W^{-1}$, then
\begin{equation}\label{co:eq-DS-to-balanced}
   b:=(\det\hat W)^{-1/(2n)}\hat W^{1/2}\in G,
   \qquad
   \sum_i(bC_ib)^{2}=(\det\hat W)^{-2/n}\,I,
\end{equation}
so $b\cdot\cC$ is balanced with $\lambda=(\det\hat W)^{-2/n}$.

\subsubsection*{Two identities for the congruence action}
By cyclicity of the trace, the adjoint of $g$ for the inner product
\eqref{eq:HS} is $g^{*}$:
\begin{equation}\label{co:eq-adjoint}
   \ip{g\cdot v}{w}=\ip{v}{g^{*}\cdot w}\qquad(g\in G,\ v,w\in V).
\end{equation}
In particular, $K=\SU(n)$ acts by isometries, and every traceless
Hermitian $a$ acts through the self-adjoint operator
$L_a(v)=(av_i+v_ia)_{i=1}^r$, $e^{ta}\cdot v=e^{tL_a}v$.
Moreover, a congruence by an arbitrary $\Theta\in\GL_n(\bC)$ shifts the
functional $F_0$ by a constant:
\begin{equation}\label{co:eq-covariance}
   F_0^{\Theta^{*}\cA\Theta}(W)
     =F_0^{\cA}(\Theta W\Theta^{*})+2\log|\det\Theta| .
\end{equation}

%==================================================
\subsection{A destabilizing one-parameter subgroup for non-full Hermitian pencils}
 \label{sec:not_full_lemma}

Let $G=\SL_n(\bC)$ act on tuples of Hermitian matrices by
$g\cdot(A_1,\ldots,A_r)=(gA_1g^*,\ldots,gA_rg^*)$.
\medskip
\begin{lemma}\label{co:lem-destab}
Let $\cA=(A_1,\ldots,A_r)$ be a Hermitian pencil whose Kraus
space $\KK$ is not full. Then there exist $g\in\SL_n(\bC)$ and a traceless Hermitian
matrix $a$ such that
\[
   e^{ta}\cdot(g\cdot\cA)\longrightarrow0
   \qquad(t\to+\infty).
\]
In particular, $0\in\overline{G\cdot\cA}$.
\end{lemma}

\begin{proof}
Since $\KK$ is not full, there are subspaces
$V_0,W_0\subseteq\bC^n$ such that
\[
   \KK V_0\subseteq W_0,
   \qquad \dim V_0>\dim W_0.
\]
Set $V=V_0$ and $X=W_0^\perp$. The inclusion
$\KK V\subseteq W_0$ is equivalent to
\begin{equation}\label{co:eq-pairing}
   \langle Av,x\rangle=0
   \qquad(A\in\KK,\ v\in V,\ x\in X).
\end{equation}
A congruence $A\mapsto gAg^*$ transports this condition to the
pair $(g^{-*}V,g^{-*}X)$, where $g^{-*}=(g^{-1})^*$.
Indeed,
\[
 \langle (gAg^*)g^{-*}v,g^{-*}x\rangle
   =\langle Av,x\rangle.
\]

\emph{Step 1: Put the two subspaces in standard position.}
Choose a basis of $V\cap X$, extend it separately to bases of
$V$ and $X$, and then complete the combined vectors to a basis
of $\bC^n$. By a suitable congruence $g\in\SL_n(\bC)$ we may
therefore arrange an orthogonal decomposition
\[
  \bC^n=E_1\oplus E_2\oplus E_3\oplus E_4,
  \qquad
  g^{-*}V=E_1\oplus E_2,
  \quad g^{-*}X=E_1\oplus E_3.
\]
(The transformation on subspaces is $g^{-*}$, and every invertible
change of basis can be realized this way; a scalar rescaling makes
$g$ special linear without changing the subspaces.)

Write $m=\dim E_1$, $\ell=\dim E_4$, and
$s=\dim E_2+\dim E_3$. The important dimension identity is
\begin{equation}\label{co:eq-dimension-defect}
\begin{aligned}
 m-\ell
 &=\dim(V\cap X)-\bigl(n-\dim(V+X)\bigr)\\
 &=\dim V+\dim X-n\\
 &=\dim V_0-\dim W_0>0.
\end{aligned}
\end{equation}

By \eqref{co:eq-pairing} and Hermitian symmetry, every coefficient
$\widetilde A_i=gA_i g^*$ has the block form
\begin{equation}\label{co:eq-destab-blocks}
 \widetilde A_i=
 \begin{pmatrix}
  0&0&0&B_{14}^{(i)}\\
  0&B_{22}^{(i)}&0&B_{24}^{(i)}\\
  0&0&B_{33}^{(i)}&B_{34}^{(i)}\\
  B_{14}^{(i)*}&B_{24}^{(i)*}&B_{34}^{(i)*}&B_{44}^{(i)}
 \end{pmatrix}.
\end{equation}
Thus $E_1$ can interact only with $E_4$, whose dimension is
strictly smaller by \eqref{co:eq-dimension-defect}.

\emph{Step 2: Choose weights that make every remaining block decay.}
Since $m>\ell$, choose $\varepsilon>0$ so small that
$\ell+s\varepsilon<m$, and put
\[
  x=\frac{\ell+s\varepsilon}{m}<1.
\]
Let $a$ be Hermitian, acting by the scalar $x$ on $E_1$,
by $-\varepsilon$ on $E_2\oplus E_3$, and by $-1$ on $E_4$.
Then
\[
  \Tr a=mx-\varepsilon s-\ell=0,
\]
so $e^{ta}\in\SL_n(\bC)$ for every real $t$.

Under $\widetilde A_i\mapsto e^{ta}\widetilde A_i e^{ta}$,
a block from $E_j$ to $E_k$ is multiplied by
$e^{t(c_j+c_k)}$, where $c_j$ is the weight of $a$ on $E_j$.
By \eqref{co:eq-destab-blocks}, the only possible nonzero
blocks have weight sums
\[
  x-1,\qquad -2\varepsilon,\qquad
  -1-\varepsilon,\qquad -2.
\]
All are strictly negative. Consequently every coefficient
$e^{ta}\widetilde A_i e^{ta}$ tends to zero as $t\to+\infty$,
which proves the lemma.
\end{proof}

%==================================================
\subsection{Proof of the transport lemma}
\label{app:chains-transport}

\begin{proof}[Details for Lemma~\ref{pd:lem-transport}]
Recall the notation $\cV=g^*\cA g$,
$\mathcal G_j=gF_j$,
$E'_j=\mathcal G_j\ominus\mathcal G_{j-1}$,
$D_j=P_jg^{-1}|_{E'_j}$, and $\Theta=gD$.

\smallskip
\noindent\emph{The chain property.}
For any subspace $R$, the coefficient identity
$A_\ell g=g^{-*}V_\ell$ gives
\[
 \cA(gR)=g^{-*}(\cV R),
 \qquad (g^{-*}R)^\perp=gR^\perp.
\]
Hence the self-duality relation for $\cF$ implies
\[
  \cA\mathcal G_j
  =g^{-*}(\cV F_j)
  =g^{-*}F_{d-j}^\perp
  =\mathcal G_{d-j}^\perp.
\]
In particular $\mathcal G$ is a chain of $\cA$.

\smallskip
\noindent\emph{Maps on successive quotients.}
For $x\in E'_j$, the vector $g^{-1}x$ lies in $F_j$.
Its orthogonal decomposition is
\begin{equation}\label{app:eq-chain-decomp}
   g^{-1}x=D_jx+x_-,
   \qquad x_-\in F_{j-1}.
\end{equation}
If $D_jx=0$, then
$x=gx_-\in\mathcal G_{j-1}\cap E'_j=0$.
Thus $D_j$ is injective and hence bijective, since
$\dim E'_j=\dim E_j$.  Moreover,
\[
   \Theta x=gD_jx=x-gx_-,
   \qquad gx_-\in\mathcal G_{j-1}.
\]
It follows that
$(\Theta-I)\mathcal G_j\subseteq\mathcal G_{j-1}$.
Thus $\Theta\in U_{\mathcal G}$ and in particular
$\det\Theta=1$.

\smallskip
\noindent\emph{The individual blocks.}
From $\Theta=gD$ we get
$\Theta^*A_\ell\Theta=D^*V_\ell D$.
Because $D$ sends $E'_j$ isomorphically onto $E_j$
and respects the decompositions into layers,
\[
  P'_iD^*V_\ell DP'_j
   =D_i^*(P_iV_\ell P_j)D_j.
\]
The maps $D_i,D_j$ are invertible, so a block on one
side vanishes if and only if the corresponding block on
the other side does.  This proves \eqref{pd:eq-Theta}.

\smallskip
\noindent\emph{Opposite-layer blocks.}
Let $x\in E'_j$ and $y\in E'_{d+1-j}$.
Since $\Theta\in U_{\mathcal G}$,
\[
  \Theta x-x\in\mathcal G_{j-1},
  \qquad
  \Theta y-y\in\mathcal G_{d-j}.
\]
The chain condition gives
$\cA\mathcal G_{j-1}\perp\mathcal G_{d+1-j}$
and $\cA\mathcal G_j\perp\mathcal G_{d-j}$.
It follows, coefficientwise, that
\[
  \langle A_\ell\Theta x,\Theta y\rangle
       =\langle A_\ell x,y\rangle.
\]
This means that the opposite-layer blocks are unchanged
by the unipotent correction.  Consequently,
\[
  \gr_{\mathcal G}\cA
    =\gr_{\mathcal G}(\Theta^*\cA\Theta)
    =D^*(\gr_{\cF}\cV)D,
\]
which is \eqref{pd:eq-gr-congruent}.

\smallskip
\noindent\emph{Admissibility.}
Let $\cB=\gr_{\cF}\cV$ and suppose
$\eta_{\cB}(W)=W^{-1}$ for some $W\succ0$.
Put $W'=D^{-1}WD^{-*}$; then $W'\succ0$ and
\[
\begin{aligned}
  \eta_{D^*\cB D}(W')
    &=D^*\eta_{\cB}(DW'D^*)D\\
    &=D^*W^{-1}D
     =(W')^{-1}.
\end{aligned}
\]
Thus symmetric DS-scalability passes from
$\gr_{\cF}\cV$ to $\gr_{\mathcal G}\cA$.
The converse follows from the inverse congruence.
By the equivalence between symmetric DS-scalability and
LR-semisimplicity, the two chains are admissible
simultaneously.
\end{proof}

%==================================================
\subsection{The algebraic invariance check}
\label{app:orthogonal-complement}
%========================================================

The main text checked invariance under the real stabilizer $H$.
Here we verify the condition required by the algebraic slice
theorem: invariance after complexification under every element
of the algebraic stabilizer. The key calculation is an elementary
consequence of balance.

\subsubsection*{A balanced tuple reverses intertwining relations}

Minimality of $\mathcal B$ implies the balance condition
$\sum_iB_i^2=\lambda I$, $\lambda=\nu/n$ (Lemma~\ref{lem:balance}).
Balance has a useful consequence. For arbitrary complex matrices
$X,Y$, the total squared errors in the two intertwining relations
are equal:
\begin{equation}\label{sl:eq-intertwining}
   \sum_i\|XB_i-B_iY\|_{\mathrm{HS}}^2
   =
   \sum_i\|YB_i-B_iX\|_{\mathrm{HS}}^2.
\end{equation}
Here $\|Z\|_{\mathrm{HS}}^2=\operatorname{Tr}(ZZ^*)$.
To verify the identity, expand its left-hand side:
\[
   \lambda\bigl(\|X\|_{\mathrm{HS}}^2+
                     \|Y\|_{\mathrm{HS}}^2\bigr)
   -2\operatorname{Re}\sum_i\operatorname{Tr}(XB_iY^*B_i).
\]
Interchanging $X$ and $Y$ conjugates the trace term, so its real
part is unchanged. In particular,
\begin{equation}\label{sl:eq-reverse-intertwining}
   XB_i=B_iY\ \text{for every }i
   \quad\Longrightarrow\quad
   YB_i=B_iX\ \text{for every }i.
\end{equation}

\subsubsection*{The complexified action}

We use bold letters for algebraic groups and vector spaces defined
over $\mathbb R$. Their real points are the groups and spaces in
the main text. Every complex matrix has a unique expression
$x+iy$ with $x,y$ Hermitian. Hence
\[
   \mathbf V(\mathbb C)=V\otimes_{\mathbb R}\mathbb C
      =M_n(\mathbb C)^r.
\]
The real structure is $v\mapsto v^*=(v_i^*)_i$; its fixed points
are precisely $V$.

Complexification makes the two matrix factors in congruence
independent:
\begin{equation}\label{sl:eq-complexified}
\begin{gathered}
   \mathbf G(\mathbb C)
     =\operatorname{SL}_n(\mathbb C)\times
        \operatorname{SL}_n(\mathbb C),\\
   (g_1,g_2)\cdot v=(g_1v_i g_2^T)_{i=1}^r.
\end{gathered}
\end{equation}
The original group is embedded by $g\mapsto(g,\overline g)$.
On these points, \eqref{sl:eq-complexified} is exactly
$g\cdot v=(gv_i g^*)_i$.

The real structure of $\mathbf G$ is the conjugation
\[
   \sigma(g_1,g_2)=(\overline{g_2},\overline{g_1}).
\]
In other words, $\mathbf G$ is the group $\operatorname{SL}_n$ over
$\mathbb C$ regarded as an algebraic group over $\mathbb R$; it is
connected and reductive. A pair is fixed by $\sigma$ if and only if
it has the form $(g,\overline g)$. Hence
$\mathbf G(\mathbb R)=\operatorname{SL}_n(\mathbb C)$ is the full
group of real points, as the theorems of
Appendix~\ref{app:real-slices} require. The action is defined over
$\mathbb R$, because
\[
   \bigl((g_1,g_2)\cdot v\bigr)^*
   =\bigl(\overline{g_2}\,v_i^*\,\overline{g_1}^{\,T}\bigr)_{i=1}^r
   =\sigma(g_1,g_2)\cdot v^*.
\]

The complex-bilinear extension of the real inner product is
\[
   \beta(v,w)=\sum_i\operatorname{Tr}(v_iw_i).
\]
It is a nondegenerate symmetric bilinear form.
Its adjoint identity, obtained by cyclicity of the trace, is
\begin{equation}\label{sl:eq-adjoint-C}
   \beta((g_1,g_2)\cdot v,w)
   =
   \beta(v,(g_2^T,g_1^T)\cdot w).
\end{equation}
Thus the adjoint operation transposes the two matrices and
interchanges them.

The stabilizer and the orbit tangent space are
\begin{equation}\label{sl:eq-HC}
\begin{aligned}
   \mathbf H(\mathbb C)
   &=\{(h_1,h_2):h_1B_i h_2^T=B_i
                         \text{ for every }i\},\\
   \Tang_{\mathbb C}
   &:=\Tang\otimes_{\mathbb R}\mathbb C\\
   &=\{(X_1B_i+B_iX_2^T)_i:
                X_1,X_2\in\mathfrak{sl}_n(\mathbb C)\}.
\end{aligned}
\end{equation}
In the first line $(h_1,h_2)\in\mathbf G(\mathbb C)$.
The second line is the differential of
\eqref{sl:eq-complexified}; equivalently,
$\Tang_{\mathbb C}=T_{\mathcal B}(\mathbf G\cdot\mathcal B)$.
Also $\mathbf H(\mathbb R)=H$.

\subsubsection*{Invariance of the orthogonal complement}

\begin{lemma}[The orthogonal complement is invariant]
\label{lem:perp-complement}
With $H$, $\Tang$, and $\calS$ as in \eqref{sl:eq-HTS}, the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item\label{pc:real}
The real spaces $\Tang$ and $\calS$ are $H$-invariant, and $V=\Tang\oplus \calS$.

\item\label{pc:transpose}
If $(h_1,h_2)\in\mathbf H(\mathbb C)$, then
$(h_2^T,h_1^T)\in\mathbf H(\mathbb C)$.

\item\label{pc:alg}
The complexification $\calS_{\mathbb C}=\calS\otimes_{\mathbb R}\mathbb C$
is the $\beta$-orthogonal complement of $\Tang_{\mathbb C}$ and is
$\mathbf H(\mathbb C)$-invariant.
It is defined over $\mathbb R$, with real points $\calS$, and
\[
   \mathbf V(\mathbb C)=\Tang_{\mathbb C}\oplus \calS_{\mathbb C}.
\]
Thus $\calS$ comes from an invariant algebraic complement
$\mathbf S\subseteq\mathbf V$, defined over $\mathbb R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~\ref{pc:real} was proved in the main text.

For part~\ref{pc:transpose}, fix
$(h_1,h_2)\in\mathbf H(\mathbb C)$ and put
\[
   X=h_1,\qquad Y=(h_2^T)^{-1}.
\]
The stabilizer equations are $XB_i=B_iY$.
By \eqref{sl:eq-reverse-intertwining}, they imply $YB_i=B_iX$.
Multiplying these equations on the left by $h_2^T$ gives
\[
   h_2^T B_i h_1=B_i\qquad\text{for every }i,
\]
which proves part~\ref{pc:transpose}.

For part~\ref{pc:alg}, first complexify the real direct sum
$V=\Tang\oplus \calS$. Bilinearity gives
$\beta(\Tang_{\mathbb C},\calS_{\mathbb C})=0$, and nondegeneracy and
dimension show that $\calS_{\mathbb C}$ is the full
$\beta$-orthogonal complement of $\Tang_{\mathbb C}$.

Every element of $\mathbf H(\mathbb C)$ fixes $\mathcal B$ and
preserves its algebraic orbit, so it preserves $\Tang_{\mathbb C}$.
For $h=(h_1,h_2)\in\mathbf H(\mathbb C)$,
$s\in \calS_{\mathbb C}$, and $t\in \Tang_{\mathbb C}$,
\eqref{sl:eq-adjoint-C} gives
\[
   \beta(h\cdot s,t)
   =\beta(s,(h_2^T,h_1^T)\cdot t)=0.
\]
The last equality uses part~\ref{pc:transpose} and invariance
of $\Tang_{\mathbb C}$. Thus $h\cdot s\in \calS_{\mathbb C}$.

Finally, $\calS_{\mathbb C}$ is the complexification of a real
linear subspace. It is therefore stable under $v\mapsto v^*$,
and its real points are exactly $\calS$. It defines the required
algebraic subspace $\mathbf S$ over $\mathbb R$.
\end{proof}

The argument treats the full algebraic stabilizer directly;
it makes no assumption that its real points are Zariski dense.

%==================================================
\subsection{Proof of the coordinate lemma}
\label{sec:proof_lemma_coord}
%==================================================

Put $E=\fk_0\oplus\fp_\perp\oplus \calS$ and define
\[
   F:E\longrightarrow V,\qquad
   F(\kappa,X,s)
   =e^\kappa\cdot\bigl(e^X\cdot(\cB+s)\bigr).
\]
As explained in the main text, $DF_0$ is an isomorphism.
The inverse function theorem therefore gives open neighborhoods
$D\subset E$ of $0$ and $O\subset V$ of $\cB$ such that
$F:D\to O$ is a real-analytic diffeomorphism.

For $\delta>0$, write
\[
   W_\delta=\{(\kappa,X,s):|\kappa|<\delta,\ |X|<\delta,\ \|s\|<\delta\},
\]
and choose $\delta_0>0$ such that $W_{\delta_0}\subset D$.
Let $0<\delta\le\delta_0$. Then $F(W_\delta)$ is an open
neighborhood of $\cB$ in $V$. Since $K$ acts by homeomorphisms,
the set
\[
   \cU_\delta=K\cdot F(W_\delta)
\]
is open and contains $K\cdot\cB$.
Every point in it has the required representation, because
\[
   k\cdot F(\kappa,X,s)
      =\Xi(ke^\kappa,X,s),\qquad ke^\kappa\in K.
\]
This proves Lemma~\ref{lem:coord}.

%==================================================
\subsection{Uniformity of the Taylor remainder}
\label{sec:mb-remainder}

Fix $|X|,\|s\|\le1$ and write
$L=L_X$ and $u(t)=\cB+t s$.
The scalar function used in the proof is
\[
   f(t)=\langle u(t),e^{2tL}u(t)\rangle.
\]
Because $L$ is self-adjoint, direct differentiation gives
\begin{align*}
   f'''(t)
   ={}&8\langle u(t),L^3e^{2tL}u(t)\rangle\\
     &+24\langle s,L^2e^{2tL}u(t)\rangle
       +12\langle s,Le^{2tL}s\rangle.
\end{align*}
For $0\le t\le1$,
\[
   \|u(t)\|\le\|\cB\|+1,\qquad
   \|L\|_{\mathrm{op}}\le2|X|,\qquad
   \|e^{2tL}\|_{\mathrm{op}}\le e^4.
\]
It follows that
\[
   |f'''(t)|
   \le C_{\cB}
       \bigl(|X|^3+|X|^2\|s\|+|X|\|s\|^2\bigr)
   \le C_{\cB}(|X|+\|s\|)^3.
\]
Taylor's theorem, evaluated at $t=1$, gives
\[
   \left|f(1)-f(0)-f'(0)-\frac12f''(0)\right|
   \le\frac16\sup_{0\le t\le1}|f'''(t)|.
\]
This proves the uniform remainder bound in
\eqref{eq:MB-taylor}.

\section*{Data availability}
Data sharing is not applicable to this article, as no datasets were
generated or analyzed during the current study.

\bibliographystyle{plainnat}
\bibliography{MS_sing-sing_references}

\end{document}